\documentclass[10pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=37pc,textheight=57pc,centering]{geometry}
\usepackage{amssymb,microtype,needspace}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Homotopy four-spheres, projective planes and circle surgery},
  pdfauthor={Anar Akhmedov and B. Doug Park}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{applemma}{Lemma}[section]
\newtheorem{appprop}[applemma]{Proposition}
\theoremstyle{definition}

\newcommand{\CP}{\mathbb{CP}^{2}}
\newcommand{\CPb}{\overline{\mathbb{CP}}{}^{2}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Yam}{\mathcal{Y}}
\newcommand{\csp}{-8\sqrt{2}\,\pi}
\newcommand{\Las}{\mathcal{S}}

\newcommand{\vac}{\mathbf{1}}
\newcommand{\OO}{\mathcal O}
\newcommand{\cat}{\mathcal C}
\newcommand{\HH}{\operatorname{HH}}
\newcommand{\Rh}{\operatorname{RHom}}
\newcommand{\Lot}{\otimes^{\mathbf L}}
\newcommand{\Ev}{\mathcal V}
\newcommand{\Kh}{\operatorname{Kh}}
\newcommand{\leanlines}[3]{\href{https://github.com/openai/math/blob/2c4c41bc28c6b9ea621a8ca587988cfff55c269c/lean/OAI/Geometry/#1.lean\#L#2-L#3}{#2--#3}}

\title[Homotopy four-spheres and circle surgery]{Homotopy four-spheres,\\
projective planes and circle surgery}

\author[A. Akhmedov]{Anar Akhmedov}
\address{School of Mathematics, University of Minnesota, Minneapolis, MN 55455, USA}
\curraddr{Department of Mathematics, Harvard University, Cambridge, MA 02138, USA}
\email{akhmedov@umn.edu}

\author[B. D. Park]{B. Doug Park}
\address{Department of Pure Mathematics, University of Waterloo, Waterloo, ON, N2L 3G1, Canada}
\email{bdpark@uwaterloo.ca}

\date{}

\begin{document}
\raggedbottom

\begin{abstract}
For the capped homotopy four-sphere $\Sigma$ in OpenAI's Lean
formalization, we prove unconditionally that $\CP\#(-\Sigma)$
is an exotic smoothing of $\CP$.

Let $C_0=S^4$ and $C_k=\#^k\CP$ for $k\geq1$. Let $(X_i)$ be
OpenAI's infinite sequence of homotopy four-spheres from pairs
of satellite knots. Assuming the announced gluing, profile
and separation results, we show that for each fixed $k\geq1$
the manifolds $C_k\#(-X_i)$
are pairwise nondiffeomorphic exotic smoothings of $C_k$.
More generally, $C_k\#(-X)$ and $C_k\#(-Y)$ are nondiffeomorphic
when $X,Y$ are sums of the $X_i$ with disjoint index sets and
at least one sum is nonempty. Repetitions are allowed.
A covering argument gives infinitely many exotic smoothings
of $(S^1\times L(p,q))\#\CP$ for coprime $p,q$ with $p\geq2$.

The announced ordinary skein lasagna calculation for $X_i$
alone implies that any sum of $k\geq1$ manifolds $\CP\#(-X_i)$
remains exotic after connected sum with any oriented smoothing
of $C_\ell$, $\ell\geq0$. The resulting
manifold admits no symplectic form in either orientation and
cannot be obtained from $C_{k+\ell}$ by Gluck twists.

Assuming the separation theorem for the spheres, we distinguish
marked fibers in both $S^2$-bundles over $S^2$ summed with $-X_i$.
A single smoothing of $S^2\times S^2$ contains infinitely many
topologically isotopic spheres with pairwise nondiffeomorphic
compact exteriors. We also obtain infinitely many exotic smoothings
of $H_g=\#^g(S^1\times S^3)$ and $S^1\times L(p,q)$ for $g\geq1$,
$p\geq2$. The announced monopole results give infinitely many
smoothings with negative Yamabe invariant on $H_g$ and $B_n\#H_g$,
where $B_n$ is the spin of $L(n,1)$ for odd $n\geq3$.
The two circle surgeries on the real Cartwright--Steger quotient
give manifolds homeomorphic to $\CP$ related by an
orientation-preserving diffeomorphism equal to the identity
on the parametrized surgery caps.
\end{abstract}

\maketitle

\section{Introduction}

Let $\Sigma$ be an oriented smooth homotopy four-sphere and let $W$ be an
oriented compact smooth four-manifold. By Freedman's theorem there is
a homeomorphism $\Sigma\to S^4$, which can be chosen to preserve orientation
by composing with a reflection of $S^4$ \cite[Theorem~1.6]{F}. If
$B\subset\Sigma$ is a smooth coordinate ball, the image of $\partial B$
is bicollared. The generalized Schoenflies theorem then identifies
$\Sigma\setminus\operatorname{int}B$ with a topological four-ball
\cite{Br}. Alexander's trick identifies the punctured sphere with the
ball removed from $W$ using the prescribed boundary gluing. Thus
$W\#\Sigma$ is orientation-preservingly homeomorphic to $W$ relative to
$\partial W$ for an interior connected sum. The fundamental questions are
whether $W\#\Sigma$ is diffeomorphic to $W$ and whether $W\#\Sigma$
determines the diffeomorphism type of $\Sigma$.

In Corollary~\ref{cor:paired-tori} we prove unconditionally that
\[
 \CP\#(-\Sigma)\ \text{is an exotic smoothing of }\CP,
\]
where $\Sigma$ is the capped homotopy four-sphere in OpenAI's
Lean formalization \cite{OL}, oriented as in
Section~\ref{app:lean}. The proof uses the signed skein lasagna
module of \cite{OL} throughout. It requires neither a comparison
with the ordinary rational skein lasagna module nor the announced
results on the satellite family $(X_i)$ of \cite{O,OG,M}.
We make no identification of $\Sigma$ with any $X_i$.

The key distinction concerns two disjoint framed tori.
In $\Sigma$, the marked pair of parallel tori represents a class
different from four times the empty filling. This inequality
is proved in Lean \cite{OL}. In Appendix~\ref{app:signed} we prove
that in $\CPb$ every pair of disjoint framed tori represents
four times the empty filling. We also prove that the empty
filling of $\CPb$ is nonzero. The connected-sum formula then
preserves the inequality for the marked pair in $\CPb\#\Sigma$.
This rules out a diffeomorphism $\CPb\#\Sigma\to\CPb$ and gives
the result upon reversing orientations.

We next consider $W=C_k=\#^k\CP$ with $k\geq1$. For the satellite sequence
$(X_i)$ of \cite{O,M} specified in Section~\ref{sec: connected sums},
the diffeomorphism type of $C_k\#(-X_i)$ determines $i$ under
the hypotheses of Theorem~\ref{thm:unmarked}.
More generally, the theorem distinguishes sums with disjoint
sets of indices, allowing repetitions within each sum.
In particular, for each fixed $k$ the two families
\[
 C_k\#(-X_i),\qquad \#^k(\CP\#(-X_i))
\]
each consist of pairwise nondiffeomorphic exotic smoothings of
$C_k$. No condition is imposed on the images of the projective
lines under a diffeomorphism.

The proof uses the separation argument of \cite[Section~5]{M}
after reversing orientations. A diffeomorphism of the sums
induces an equivalence on the evaluations of their punctures.
On the source we insert the empty filling of each punctured
$\CPb$. On the target we project each such factor to the
coefficient ring. The resulting map between the evaluations of
the punctured homotopy spheres preserves the empty filling
and the collision identities for trace classes. We construct
the projections compatibly with changes of coefficients and
separation of colors. After reduction at a suitable prime the
map also preserves annihilation by a distinguished boundary class.
Appendix~\ref{app:unmarked} gives the construction and the proof.

For $k=1,2,3$, Goel \cite[Theorem~1.1]{Goel} has announced
that nonabelian monopoles distinguish the unmarked manifolds
$C_k\#(-(\#^m E))$ as $m\geq0$ varies, where $E$ is the fixed
homotopy sphere of \cite{EY}, with the empty sum understood
to be $S^4$. Goel also obtains a negative
Yamabe bound for $m=1$ and all sufficiently large $m$.

The ordinary skein lasagna module is generated by fillings
represented by framed surfaces with link-homology labels in
input balls, as described in Appendix~\ref{app:skein-lasagna}.
Write $V(X)$ for the summand in homological degree zero, quantum
degree zero and surface homology class zero. The empty surface
defines the class $e_X\in V(X)$.

A projective line in a summand of $C_k$ has
square $+1$, so $\Las(C_k)=0$ by
\cite[Theorem~1.4 and Example~3.2]{RW}. In the
reversed orientation, the calculation for $\CPb$ and the
connected-sum formula give the nonzero line
$V(-C_k)=\Q e_{-C_k}$. If $W$ is an oriented smoothing of $C_k$ and $W\#(-\Sigma)\cong C_k$,
Theorem~\ref{definite} gives an injection $V(\Sigma)\to V(-C_k)$
by tensoring with the empty filling of $-W$. Thus $\dim V(\Sigma)\geq2$
obstructs the diffeomorphism.

In each sphere $X_i$ of \cite{O}, two oppositely oriented
parallel copies of a framed torus give a filling in the same
tridegree as the empty filling $e_{X_i}$. Each torus has Euler
characteristic zero, and their homology classes cancel.
By Theorem~\ref{definite}, linear independence of these two
filling classes in $V(X_i)$ suffices to show that
$\CP\#(-X_i)$ is an exotic smoothing of $\CP$.
Under the stronger announced result of
\cite[Theorem~1.1(1)]{O} that the filling classes formed by
$j$ parallel pairs, $j\geq0$, are linearly independent,
Corollary~\ref{cor:exotic-definite} gives exotic smoothings
of $C_k$ and proves that they remain exotic after connected
sum with any oriented smoothing of $C_\ell$.

Blowing down one marked projective line in each $\CP$ summand
of $C_k\#\Sigma$ recovers $\Sigma$ (Theorem~\ref{recover}).
Assume the separation theorem \cite[Theorem~1.3]{M} for the
sequence $(X_i)$ of Section~\ref{sec: connected sums}. For each
fixed $k\geq1$, the recovered spheres $-(\#^k X_i)$ are pairwise
nondiffeomorphic as oriented manifolds. Thus the corresponding marked
pairs are pairwise nondiffeomorphic as oriented pairs. This
marked conclusion uses only the separation theorem for sums
of spheres. For either
oriented $S^2$-bundle $M\to S^2$, surgery on a marked fiber in
$M\#\Sigma$ recovers $\Sigma$ (Theorem~\ref{recover}). The surgery
caps the compact exterior $(S^2\times D^2)\#\Sigma$ with
$S^1\times D^3$, and diffeomorphisms of the exteriors extend over
the cap with the same orientation sign (Corollary~\ref{compact}).
Thus the marked pairs $(M\#(-X_i),F_i)$ are distinguished up to
orientation-preserving diffeomorphism, as are the compact
exteriors of the fibers $F_i$ with unparametrized boundary.
On a common infinite subsequence both distinctions persist
after forgetting orientation (Corollary~\ref{cor:marked-rank-two}).
For $M=S^2\times S^2$, we use circle surgery to identify the
ambient smooth manifolds along an infinite subsequence. The
resulting spheres in a single smoothing of $S^2\times S^2$ are
topologically isotopic and have pairwise nondiffeomorphic compact
exteriors. Each sphere has a square-zero geometric dual, but no
two have a common such dual, even after independent smooth isotopies.

Let us write $H_g=\#^g(S^1\times S^3)$ for the connected sum of $g\geq 1$ copies of $S^1\times S^3$. 
For a simply connected closed oriented smooth four-manifold $N$,
the product circles give a free basis of $\pi_1(H_g\#N)$.
Motions of the attaching balls of the product tubes realize the
Nielsen transformations taking a given free basis to the product
basis. General position then identifies the embedded circle
representatives up to isotopy. The framing twist extends over
the product exterior $S^1\times D^3$, so surgery recovers $N$ with either
framing on each circle (Proposition~\ref{cancel}). 
Corollary~\ref{exotic-hg} uses the oriented separation theorem
\cite[Theorem~1.3]{M} to obtain infinitely many exotic smoothings
of each $H_g$.

Let $N$ and $N'$ be closed connected oriented smooth
four-manifolds with $\pi_1(N)\cong\pi_1(N')\cong\Z/n$ for some
$n\geq1$, and let $f:H_g\#N\to H_g\#N'$ be a diffeomorphism.
To form $H_g\#N'$,
remove $g$ pairs of four-balls from $N'$ and join each pair of
boundary three-spheres by a cylinder $S^3\times[0,1]$.
Each cylinder gives one of the product-circle generators.
Sliding a ball at either end of a cylinder around a loop in
$N'$ multiplies the corresponding generator on the left or
right by an element of the cyclic $\pi_1(N')$.

These slides and the free-basis changes above give
orientation-preserving diffeomorphisms of $H_g\#N'$.
Postcomposing $f$ with suitable diffeomorphisms of this form
makes the images of the product circles simultaneously isotopic
to the corresponding product circles in the target. Surgery on
the matched circles recovers $N$ and $N'$, and the resulting
diffeomorphism $N\to N'$ has the same orientation sign as $f$
(Proposition~\ref{cancel}).

For coprime $p,q$ with $p\geq2$, the product $S^1\times L(p,q)$
has a characteristic cover of degree $p^2$ with total space $H_1$.
A diffeomorphism between the connected sums considered in
Corollary~\ref{exotic-lens-products} lifts to the corresponding
covers, where circle surgery removes the $H_1$ summand. The corollary
uses the separation theorem of \cite{M} for $S^1\times L(p,q)$
and Theorem~\ref{thm:unmarked} for $(S^1\times L(p,q))\#\CP$.
In the latter case the cover introduces $p^2$ copies of the
same sphere, which accounts for the repetitions allowed in
Theorem~\ref{thm:unmarked}.

For a closed connected oriented smooth four-manifold $N$ with
$\Yam(N)\leq0$, Petean \cite[Proposition~3]{P} proved that
$\Yam(N\#H_1)=\Yam(N)$. Induction gives the same equality with
$H_g$ in place of $H_1$ (Lemma~\ref{yamabe}). Thus connected
sum with $H_g$ preserves the negative Yamabe invariants of the
examples in \cite{PM,EY}, and Proposition~\ref{cancel}
distinguishes the smoothings within each family.

Section~6 concerns the real Cartwright--Steger quotient $Y$.
Akhmedov and Yeung \cite[Question~9.3]{AY} ask whether surgery
on a circle representing an Albanese generator of
$\pi_1(Y)\cong\Z$ gives the standard $\CP$. Stipsicz and Szab\'o
proved that $Y$ is homeomorphic to $\CP\#H_1$ and announced a
diffeomorphism \cite[Theorem~1.1(b) and Remark~1.3]{SS}. The
announced diffeomorphism would give an affirmative answer, since
surgery on a circle representing a generator of $\pi_1(\CP\#H_1)$
gives $\CP$ for either framing (Proposition~\ref{cancel}).

The two normal framings in $Y$ give manifolds $Z_0$ and $Z_1$
homeomorphic to $\CP$ and related by a Gluck twist along the
belt sphere \cite[Propositions~6.4 and~6.6]{AY}. The diffeomorphism
$Z_0\cong Z_1$ follows from \cite[Theorem~1.1]{AkY}. Since surgery
on the belt sphere recovers $Y$, a finer question is whether a
diffeomorphism $Z_0\to Z_1$ can be chosen to identify the
parametrized tubular neighborhoods of the belt spheres.
Theorem~\ref{framings} gives an orientation-preserving
diffeomorphism restricting to the identity on $D^2\times S^2$.
The proof constructs a loop of embeddings of the surgery circle.
The resulting map $F:T^2\to Y$ satisfies
$\langle w_2(Y),F_*[T^2]\rangle=1$, so transport around the
loop interchanges the two normal framings.

Surgery on the same circle in $Y\#(-X_i)$ with the first
framing gives $Z_0\#(-X_i)$. If
$\dim V(X_i)\geq2$, Theorem~\ref{definite} implies that
$Z_0\#(-X_i)$ is an exotic smoothing of $\CP$, whether or not
$Z_0$ is diffeomorphic to $\CP$. By Proposition~\ref{cancel},
$Y\#(-X_i)$ must then be an exotic smoothing of $\CP\#H_1$.

\section{Connected sums with definite intersection form}
\label{sec: connected sums}

Let us write $C_0=S^4$ and denote the orientation reversal of $X$ by $-X$.
Let $\Las(X)$ be the ordinary rational $\mathfrak{gl}_2$ skein
lasagna module with empty boundary link. Appendix~\ref{app:skein-lasagna}
defines the summand $\Las^{h,q}(X;\alpha)$ in homological degree $h$,
quantum degree $q$, and homology class $\alpha\in H_2(X;\Z)$. Set
\[
 V(X)=\Las^{0,0}(X;0),\qquad
 \Las^{h,*}(X;\alpha)=\bigoplus_q\Las^{h,q}(X;\alpha),
\]
and denote the empty filling by $e_X\in V(X)$. Dimensions of ordinary skein
lasagna modules are taken over $\Q$. Ren and Willis showed that, for a homotopy sphere
$\Sigma$, the diffeomorphism $\Sigma\#(-C_k)\cong -C_k$ implies
that $\Las(\Sigma)$ is one-dimensional and concentrated in
tridegree $(0,0,0)$ \cite[Proposition~6.17]{RW}. We now allow
an arbitrary oriented smoothing $W$ of $C_k$ in the hypothesis
$W\#(-\Sigma)\cong C_k$. In negative homological degrees we
obtain a finiteness statement in place of vanishing.

\begin{theorem}\label{definite}
Let $W$ be an oriented smoothing of $C_k$, $k\ge1$, and\/ $\Sigma$ an oriented
homotopy four-sphere. If there is a diffeomorphism $W\#(-\Sigma)\to C_k$, then
\[
 \Las^{h,*}(\Sigma;0)=0\quad(h>0),\qquad
 \Las^{0,*}(\Sigma;0)=\Q e_\Sigma,\qquad e_\Sigma\ne0.
\]
Moreover, $\bigoplus_{h\ge h_0}\Las^{h,*}(\Sigma;0)$ is finite-dimensional
for every integer $h_0$. In particular, $W\#(-\Sigma)$ is exotic if
$\dim V(\Sigma)\ge2$ or if some homogeneous summand of $\Las(\Sigma)$
is infinite-dimensional.
\end{theorem}

\begin{proof}
As in the introduction, $W\#(-\Sigma)$ is orientation-preservingly
homeomorphic to $C_k$. Since
$\sigma(W\#(-\Sigma))=\sigma(C_k)=k>0$, every diffeomorphism
$W\#(-\Sigma)\to C_k$ preserves orientation and gives
$(-W)\#\Sigma\cong -C_k$ upon reversing both orientations.

Under the direct sum decomposition of $H_2(-C_k;\Z)$, the total
class is zero precisely when the class in every summand is zero.
The connected-sum formula in Appendix~\ref{app:skein-lasagna} gives
\[
 \bigoplus_h\Las^{h,*}(-C_k;0)
 \cong
 \Big(\bigoplus_h\Las^{h,*}(\CPb;0)\Big)^{\otimes k}.
\]
A tensor of homological degrees $h_1,\ldots,h_k$ has total
homological degree $h_1+\cdots+h_k$. The class-zero calculation
for $\CPb$ in Appendix~\ref{app:skein-lasagna} gives $h_i\leq0$
and $\Las^{0,*}(\CPb;0)=\Q e_{\CPb}$ with $e_{\CPb}\ne0$. Total
degree zero therefore requires degree zero in every factor.
The connected-sum map sends $e_{\CPb}^{\otimes k}$ to $e_{-C_k}$,
so
\[
 \Las^{h,*}(-C_k;0)=0\quad(h>0),\qquad
 \Las^{0,*}(-C_k;0)=V(-C_k)=\Q e_{-C_k},\quad e_{-C_k}\ne0.
\]
For total degree at least $h_0$, the inequalities $h_i\leq0$
give $h_i\geq h_0$ for every $i$. Thus the part of $\Las(-C_k)$
in class zero and homological degrees at least $h_0$ is
contained in the finite-dimensional space
\[
 \Big(\bigoplus_{h\geq h_0}\Las^{h,*}(\CPb;0)\Big)^{\otimes k}
\]
under the connected-sum identification.

Let $f:(-W)\#\Sigma\to -C_k$ be the diffeomorphism obtained by
reversing orientations. Under the connected-sum identification,
$f_*(e_{-W}\otimes e_\Sigma)=e_{-C_k}\ne0$. In particular,
$e_{-W}\ne0$ and $e_\Sigma\ne0$. The tensoring argument in
Appendix~\ref{app:skein-lasagna} now gives the injection
\[
 \Las(\Sigma)\longrightarrow\Las(-C_k),\qquad
 a\longmapsto f_*(e_{-W}\otimes a).
\]
The map preserves $h$ and $q$. Since $H_2(\Sigma;\Z)=0$ and
$e_{-W}$ has class zero, the image lies in class zero. The
vanishing in positive degrees, the description of degree zero,
and the finiteness assertion follow from the corresponding
statements for $-C_k$.
\end{proof}

For the next corollary let $\mathcal L(W)$ denote the complex
skein lasagna module defined using the signed Khovanov operations
of \cite{OL}, and let $e_W^{\mathrm s}$ denote its empty filling
class. Appendix~\ref{app:signed} gives the properties of
$\mathcal L(W)$ used below.

\begin{corollary}\label{cor:paired-tori}
Let $\Sigma$ be the capped homotopy four-sphere of \cite{OL},
with the orientation specified in
Section~\ref{app:lean}. Then $\CP\#(-\Sigma)$ is an
exotic smoothing of $\CP$.
\end{corollary}

\begin{proof}
The homeomorphism follows from the argument in the introduction.
Let $\mathcal F$ be the marked pair of oppositely oriented
parallel tori in $\Sigma$, with no input balls. Choose the
connected-sum ball in $\Sigma$ disjoint from $\mathcal F$.
Since both $\CP\#(-\Sigma)$ and $\CP$ have signature $1$,
a diffeomorphism between them would preserve orientation.
Reversing both orientations would then give an
orientation-preserving diffeomorphism
\[
 f:\CPb\#\Sigma\longrightarrow\CPb.
\]
The inequality proved in \cite[\emph{ExoticSphere},
lines~\leanlines{ExoticSphere}{47}{109}]{OL} is
\[
 [\mathcal F]\ne 4e_\Sigma^{\mathrm s}
 \qquad\text{in }\mathcal L(\Sigma).
\]

Proposition~\ref{prop:signed-vacuum} gives $e_{\CPb}^{\mathrm s}\ne0$.
By Lemma~\ref{lem:signed-sum}, tensoring with this class and
applying $\Psi^{\mathrm s}$ gives an injection. Since $f_*$
is an isomorphism with inverse $(f^{-1})_*$, the composite
\[
 \mathcal L(\Sigma)\longrightarrow\mathcal L(\CPb),\qquad
 v\longmapsto f_*\bigl(\Psi^{\mathrm s}
       (e_{\CPb}^{\mathrm s}\otimes v)\bigr)
\]
is injective. It sends $e_\Sigma^{\mathrm s}$ to $e_{\CPb}^{\mathrm s}$
and $[\mathcal F]$ to the class of $f(\mathcal F)$, a pair of
disjoint framed tori in $\CPb$. By Proposition~\ref{prop:signed-tori},
$[f(\mathcal F)]=4e_{\CPb}^{\mathrm s}$. Thus the nonzero class
$[\mathcal F]-4e_\Sigma^{\mathrm s}$ maps to zero, a contradiction.
\end{proof}

\medskip
We now recall the construction of the satellite family $(X_i)$
to identify the torus used in each $X_i$ and to specify the
sequence to which the connected-sum separation theorem applies
\cite[Theorem~1.3]{M}.
The starting bundle in \cite[Section~2.1]{O} admits a braided
multisection description. Let $Q=\Sigma_{0,3}$ be a pair of pants
with based loops $B,C,A$ going positively around the omitted
disks and chosen so that $BCA=1$. Choose
a disk $D\subset S^2$ with distinct points $p,q,y$ in its interior
and a point $z\in S^2\setminus D$.
Write $\operatorname{Conf}_3(\operatorname{int}D)$ for the unordered
configuration space of three points in $\operatorname{int}D$.
Since $Q$ retracts onto a bouquet of two circles, there is a smooth
map $u:Q\to\operatorname{Conf}_3(\operatorname{int}D)$ with braid
monodromy $\rho$ given by
\[
  \rho(B)=\sigma_1,\qquad
  \rho(C)=\sigma_2^2,\qquad
  \rho(A)=(\sigma_1\sigma_2^2)^{-1}.
\]
Here $\sigma_1$ is the positive half-twist exchanging $p$ and $q$,
and $\sigma_2^2$ is the positive full twist on $q$ and $y$.
The associated multisection is
\[
  F_\rho
  =
  \{(b,w)\in Q\times D : w\in u(b)\}
  \sqcup (Q\times\{z\}).
\]
The part of $F_\rho$ in $Q\times D$ is the pullback under $u$
of the tautological three-sheeted cover of
$\operatorname{Conf}_3(\operatorname{int}D)$, as in
\cite[Section~2]{APYbraids}. We adjoin the constant section
$Q\times\{z\}$. The full twist on $q$ and $y$ is a Dehn twist
about a curve enclosing these two points, as in
\cite[Section~5, Lemma~5.1]{AkhStein}.

The action on the four sheets is generated by the transposition $(p\; q)$. Thus $F_\rho$
consists of a connected double multisection and the two sections
corresponding to $y$ and $z$. The double multisection has one boundary
component over each of $A$ and $B$ and two over $C$. Its Euler
characteristic is $2\chi(Q)=-2$, so it is a four-holed sphere. Removing
the normal disks of $F_\rho$ fiberwise gives the bundle with
four-holed-sphere fiber
\[
  U_\rho=(Q\times S^2)\setminus\operatorname{int}\nu F_\rho,
\]
as in the description of multisection complements in
\cite[proof of Theorem~7.1]{AkhQuad}.
We thank Selman Akbulut for pointing out the similarities between the
braid monodromy in \cite[Section~2.1]{O} and the first author's
braided multisection constructions \cite{AkhQuad,AkhStein}.

Represent a knot $K\subset S^3$ by a properly embedded arc in
$B^3$. Joining the endpoints by an arc in $\partial B^3$
recovers $K$ up to isotopy. 
Take two parallel strands in a zero-framed tubular neighborhood
of the knotted arc. Let $H(K)$ be the compact three-manifold
obtained from $B^3$ by removing the interiors of disjoint
tubular neighborhoods of the two strands, with interiors taken
relative to $B^3$.
The part of $\partial H(K)$ coming from $\partial B^3$ is a sphere with
four holes, one for each strand endpoint. The two annuli along
the strands join the four boundary circles in pairs, so
$\partial H(K)$ is a closed surface of genus two. The
\emph{knot bar} associated to $K$ is the four-manifold
$S^1\times H(K)$ with the boundary marking described in
\cite[Section~2.4]{O}.

We use the seam labels and rotating-disk collar coordinates of
\cite[Section~2.1]{O}. Let $x_0$ and $x_7$ denote the classes
of the oriented regular fibers of seams $0$ and $7$ on their
common corner torus at $q$. Filling this corner with meridian
$x_7+2x_0$ gives the four-manifold $O$.
Attach to $O$ the knot bars $S^1\times H(K_0)$ and
$S^1\times H(K_1)$ along seam pairs $03$ and $12$, respectively.
Attach the product bar along seam pair $45$ and the cable bar
along seam pair $67$. Use the peripheral identifications of
\cite[Section~2.2 and Table~2]{O}.
In the boundary of the resulting exterior $W(K_0,K_1)$, the
four circuits of \cite[(2.3)]{O} give four trivial torus bundles
$T_j^2\times S^1$, $0\leq j\leq3$. In the trivializations of
\cite[Section~2.2]{O}, let $m_j=\{*\}\times S^1$.
Attach $T_j^2\times D^2$ to each component with meridian
$m_j$ to obtain $X(K_0,K_1)$.
By \cite[Proposition~2.3]{O}, the meridians can be based so as
to form a free basis of $\pi_1(W(K_0,K_1))$, and $X(K_0,K_1)$
is a homotopy four-sphere.

For a prime $p\geq5$, let $K(p)$ denote the satellite knot of
\cite[Section~3.1]{O} with companion $T(2,p)$.
Let $(p_{i1},p_{i2})$ be the sequence
of prime pairs constructed in \cite[Section~5.1]{M} using
\cite[Proposition~3.3]{O}. Let
\[
 X_i=X(K(p_{i1}),K(p_{i2})).
\]
For $j=1,2$, choose the reference prime $p_j^*$ and the
auxiliary point on the corresponding double-twist knot
character curve as in the proof of \cite[Proposition~3.3]{O}.
Let $a_j$ be the order of an eigenvalue of the matrix representing
the preferred longitude of the crossing circle at this point
\cite[Section~3.2]{O}. By construction, $a_j$ is finite and
coprime to $p_j^*$. Choose a single odd prime $\ell$ of good
reduction outside the finite sets specified in
\cite[Section~5.1]{M}. Require also that $\ell\nmid a_1a_2$ and
that $\ell$ exceed the degree of the normal closure of the fixed
ground number field in that construction. The Chinese remainder
theorem and Dirichlet's theorem on primes in arithmetic
progressions give mutually distinct primes $p_{ij}$ satisfying
\[
 p_{ij}\equiv p_j^*\pmod{a_j},\qquad
 p_{ij}\equiv 1\pmod{\ell^i}.
\]
The first congruence preserves the character equations at the
auxiliary points. The second gives $v_\ell(p_{ij}-1)\geq i$,
where $v_\ell$ denotes the $\ell$-adic valuation.

After discarding a finite initial segment as in
\cite[Section~5.1]{M}, we use two announced results concerning
the same sequence $(X_i)$. The first is the rational linear
independence in $V(X_i)$ of the fillings formed by $j$ parallel
torus pairs, $j\geq0$, including the empty filling for $j=0$
\cite[Theorem~1.1(1)]{O}. The second asserts that two connected
sums of the $X_i$ with disjoint sets of summand indices have
distinct oriented diffeomorphism types whenever at least one sum
is nonempty \cite[Theorem~1.3]{M}. Repetitions within either sum
are allowed. Only the first assertion is used in the proof of
Corollary~\ref{cor:exotic-definite}. For the unmarked comparison
we shall also use the constructions entering the proofs in
\cite{O,OG,M}.

The manifold $X(K_0,K_1)$ can also be obtained by replacing two
torus neighborhoods in the straight-strand sphere $X(U,U)$,
where $U$ denotes the unknot. 
Let $E(K)$ denote the complement in $S^3$ of an open tubular
neighborhood of $K$. Take a thick tube around the knotted arc
containing both strand neighborhoods. A transverse disk of the
thick tube meets $H(K)$ in a disk with two holes. The part of
$H(K)$ outside the thick tube is the exterior of the knotted
arc for $K$ in $B^3$. Closing the arc adds a product collar along the
annulus on $\partial B^3$ between the two end disks of the tube.
After rounding corners, the arc exterior is therefore
diffeomorphic to $E(K)$. Shrinking the arc exterior along a
boundary collar places a copy of $E(K)$ in the interior of $H(K)$.
Since $E(U)$ is a solid torus, each of the bars at $03$ and
$12$ in $X(U,U)$ contains an interior copy of
$S^1\times E(U)\cong T^2\times D^2$. Remove these two copies
and glue in $S^1\times E(K_0)$ at $03$ and $S^1\times E(K_1)$
at $12$. Each gluing uses the identity on the $S^1$ factor
and identifies the meridian $\mu_{K_j}$ and preferred longitude
$\lambda_{K_j}$ with $\mu_U$ and $\lambda_U$, respectively.
In the boundary marking of \cite[Section~2.4]{O}, the two self
circles are meridians of the two strands. The external circle
is determined by a spanning arc whose closure in the zero framing
is the preferred longitude. Thus the peripheral identifications
preserve the genus-two boundary markings used to attach the
bars to $O$. The resulting closed manifold is $X(K_0,K_1)$
\cite[Section~2.4]{O}, \cite[Section~3.2]{M}.

Let $T_i$ be the core torus of the cap on polygon $0$ in the
sphere $X_i$ of \cite[Theorem~1.2]{O}. Use the product normal framing of
$T_i$ from the cap. The framing of $-T_i$ reverses one normal vector.
Let us write $E_i=\CP\#(-X_i)$.

\begin{corollary}\label{cor:exotic-definite}
Assume the closed-module calculation for the spheres $X_i$ in
\cite[Theorems~1.1(1) and~1.2]{O}. For $k\ge1$, choose any indices
$i_1,\ldots,i_k$, with repetitions allowed, and let
$E_{i_1,\ldots,i_k}=E_{i_1}\#\cdots\#E_{i_k}$.
Then $E_{i_1,\ldots,i_k}$ is an exotic smoothing of $C_k=\#^k\CP$. Moreover,
for every $\ell\ge0$ and every oriented smoothing $W$ of $C_\ell$, the sum
$E_{i_1,\ldots,i_k}\#W$ is an exotic smoothing of $C_{k+\ell}$, admits no
symplectic form in either orientation, and cannot be obtained from
$C_{k+\ell}$ by a sequence of Gluck twists. For the standard smoothing
$W=C_\ell$,
\[
 \dim V\bigl(-(E_{i_1,\ldots,i_k}\#C_\ell)\bigr)=\infty.
\]
\end{corollary}

\begin{proof}
For every $j\geq0$, the filling consisting of $j$ oppositely
oriented parallel pairs of $T_i$ has no input balls, Euler
characteristic zero and total homology class zero. 
The grading formula in Appendix~\ref{app:skein-lasagna} gives
tridegree $(h,q,\alpha)=(0,0,0)$ for every $j\geq0$. Thus each
filling represents a class in $V(X_i)=\Las^{0,0}(X_i;0)$.
For $j=0$, the filling is empty and represents $e_{X_i}$.
The assumed rational skein lasagna calculation
\cite[Theorem~1.1(1)]{O} gives linear independence of the
classes indexed by $j\geq0$.
In particular, $\dim V(X_i)=\infty$ and
$e_{X_i}\ne0$. Since
\[
 -(E_{i_1,\ldots,i_k}\#C_\ell)\cong(-C_{k+\ell})\#X_{i_1}\#\cdots\#X_{i_k},
\]
tensoring with the nonzero empty fillings of $-C_{k+\ell}$ and of
the other sphere summands gives an injection
$V(X_{i_1})\to V(-(E_{i_1,\ldots,i_k}\#C_\ell))$
by Appendix~\ref{app:skein-lasagna}.

For an arbitrary oriented smoothing $W$ of $C_\ell$, separate the
summand $-X_{i_1}$ in $E_{i_1,\ldots,i_k}\#W$. The remaining connected
sum is an oriented smoothing of $C_{k+\ell}$ by the connected-sum
argument in the introduction. Since $\dim V(X_{i_1})=\infty$,
Theorem~\ref{definite} shows that $E_{i_1,\ldots,i_k}\#W$ is exotic.

The projective line in the first $\CP$ summand gives a smoothly
embedded sphere of square $+1$ in $E_{i_1,\ldots,i_k}\#W$ and
hence represents a nonzero rational homology class. Suppose
$E_{i_1,\ldots,i_k}\#W$ admits a symplectic form inducing the
indicated orientation. If $b_2^+=k+\ell>1$, Taubes's nonvanishing
theorem \cite[Main Theorem]{Ta} gives a nonzero Seiberg--Witten
invariant. Hamilton's result \cite[Proposition~3.3]{Ham} then
implies that every smoothly embedded sphere representing a
nonzero rational homology class has negative square, contradicting
the existence of the projective line.

If $k+\ell=1$, then $b_2^+=1$ and $b_1=b_2^-=0$. By
\cite[Proposition~3.4]{Ham}, the existence of the sphere of
square $+1$ forces $E_{i_1,\ldots,i_k}\#W$ to be diffeomorphic
to a rational surface. The only rational surface with $b_2=1$
is the standard $\CP$, contradicting exoticity. In the reversed
orientation, $b_2^+=0$ excludes a symplectic form.

For each Gluck twist, take the connected sum with an additional $\CP$
along a ball in the complement of the twisting sphere. The complement
contains a simply connected punctured $\CP$ with odd intersection form.
By \cite[Corollary~1.3]{AkY}, each twist preserves the stabilized
diffeomorphism type. Thus a sequence of Gluck twists on $C_{k+\ell}$
yields a manifold whose connected sum with $\CP$ is diffeomorphic to
$C_{k+\ell+1}$. Since $W\#\CP$ is an oriented smoothing of $C_{\ell+1}$,
the preceding argument proves that $E_{i_1,\ldots,i_k}\#(W\#\CP)$ is
exotic. Hence no sequence of Gluck twists on $C_{k+\ell}$ gives
$E_{i_1,\ldots,i_k}\#W$.
\end{proof}

For any oriented smoothing $W$ of $C_\ell$, $\ell\geq0$, the
exoticity of $E_{i_1,\ldots,i_k}\#W$ already follows from
$\dim V(X_{i_j})\geq2$ for a single $j$. Indeed, after separating
$-X_{i_j}$, the remaining sum is an oriented smoothing of
$C_{k+\ell}$, so Theorem~\ref{definite} applies. If the empty
filling and the single paired filling are linearly independent
in every $V(X_{i_j})$, tensoring their two-dimensional spans
with $\Q e_{-C_{k+\ell}}$ gives
\[
 \dim V\bigl(-(E_{i_1,\ldots,i_k}\#C_\ell)\bigr)
 \geq 2^k > \dim V(-C_{k+\ell})=1.
\]

Fix $k\geq1$. We give a sufficient condition for distinguishing
infinitely many smoothings of $C_k$ by graded dimensions.
Let $H$ be an oriented smooth homotopy four-sphere. Suppose that
\[
 \dim_{\Q}\bigg(\bigoplus_{h\geq h_0}\Las^{h,*}(H;0)\bigg)<\infty
 \qquad\text{for every }h_0\in\Z
\]
and that its homological dimension series satisfies
\[
 F(t)=\sum_{h\in\Z}
 \bigg(\sum_{q\in\Z}\dim_{\Q}\Las^{h,q}(H;0)\bigg)t^h
 \notin\{0,1\}.
\]
For example, $1<\dim\Las(H)<\infty$ suffices. Then the manifolds
$C_k\#(\#^n(-H))$, $n\geq0$, are pairwise nondiffeomorphic,
where $n=0$ gives $C_k$. Indeed, their orientation reversals
$(-C_k)\#(\#^n H)$ have class-zero series
\[
 B_k(t)F(t)^n
\]
by the connected-sum formula in Appendix~\ref{app:skein-lasagna},
where $0\ne B_k(t)\in\Q((t^{-1}))$ is the class-zero series for $-C_k$.

The finiteness of the class-zero series $B_k(t)$ in homological
degrees above any fixed cutoff follows from
\cite[Proposition~6.16]{RW} and the connected-sum formula in
Appendix~\ref{app:skein-lasagna}. For $F(t)$, the corresponding
finiteness is the stated hypothesis on $H$ in the previous paragraph. Hence both series
have finite coefficients and exponents bounded above, so
each coefficient of $B_k(t)F(t)^n$ is a finite sum.

Both series belong to the field $\Q((t^{-1}))$. Since the
signature of $(-C_k)\#(\#^n H)$ is $-k\ne0$, a diffeomorphism
between two such sums preserves orientation. It also preserves
the zero homology class. Equality of their series and cancellation
of $B_k(t)$ therefore give $F(t)^n=F(t)^m$. If the highest
exponent of $F(t)$ is nonzero, comparison of highest exponents
gives $n=m$. If the highest exponent is zero and the constant
coefficient is greater than one, comparison of constant
coefficients gives $n=m$. In the remaining case the leading
term of $F(t)$ is $1$. Let $at^{-d}$ be the leading term of
$F(t)-1$, with $a\ne0$ and $d>0$. The coefficients of $t^{-d}$
in $F(t)^n$ and $F(t)^m$ are $na$ and $ma$, respectively,
so again $n=m$. Under \cite[Theorem~1.1(1)]{O}, each $V(X_i)$
is infinite-dimensional. Thus none of these $X_i$ satisfies
the finiteness hypothesis.

\Needspace{17\baselineskip}
To distinguish sums with disjoint sets of indices, we retain
the action of the boundary of a puncture and use the comparison
with several colors.
For a finite list $I=(i_1,\ldots,i_s)$, set
\[
 X_I=X_{i_1}\#\cdots\#X_{i_s},\qquad
 \operatorname{supp}(I)=\{i_1,\ldots,i_s\}.
\]
Let $X_\varnothing=S^4$ and $\operatorname{supp}(\varnothing)=\varnothing$.
Use the sequence chosen above, after the finite initial omission
of \cite[Section~5.1]{M}.

\begin{theorem}\label{thm:unmarked}
Assume the signed gluing, integral coefficient and simultaneous
comparison results of \cite[Sections~1--3 and~6]{OG}, the
prime selection, solid-torus and profile results of
\cite[Sections~3--6, 8 and~14--15]{O}, and the three inputs,
finite multiplicities lemma and punctured-sum formula of
\cite[Sections~5.1, 5.2 and~6.1]{M}.
Fix $k\geq1$. If $I,J$ have disjoint supports and at least one
list is nonempty, then
\[
 C_k\#(-X_I)\quad\text{and}\quad C_k\#(-X_J)
\]
are nondiffeomorphic, even after
forgetting orientation. Repetitions within each list are allowed.
In particular, for every fixed $s\geq1$ the manifolds
$C_k\#(-(\#^s X_i))$ are pairwise nondiffeomorphic exotic
smoothings of $C_k$.
\end{theorem}

The proof is given in Appendix~\ref{app:unmarked}. The case
$J=\varnothing$ gives the comparison with the standard smoothing. Taking
$s=1$ gives the family $C_k\#(-X_i)$, whereas $s=k$ gives
$\#^k E_i$. The ordinary calculation in
Corollary~\ref{cor:exotic-definite} suffices for exoticity of
both families. Pairwise distinction uses the compatibility of
the projection with changes of coefficients and collisions of
colors, in addition to separation for the spheres.

Under the hypotheses of Theorem~\ref{thm:unmarked}, no finite
sequence of Gluck twists relates the two manifolds in the
theorem. Indeed, a further connected sum with $\CP$ preserves
the diffeomorphism type across each twist by
\cite[Corollary~1.3]{AkY}, as in the proof of
Corollary~\ref{cor:exotic-definite}. The resulting diffeomorphism
would contradict Theorem~\ref{thm:unmarked} with $k+1$ in place
of $k$.

\section{Smoothings with marked spheres}

For $1\le r\le k$, let $D_r$ be the union of $r$ projective lines
in distinct summands of $C_k$. A smoothing of a topological pair
$(X,D)$ is a smooth pair orientation-preservingly homeomorphic to
$(X,D)$. Smoothings of oriented manifolds and pairs are considered
up to orientation-preserving diffeomorphism. The marked spheres
are unordered, unoriented and unparametrized. All
connected-sum balls are disjoint from the marked spheres.

Blowing down a marked projective line caps the exterior of the
line by a four-ball. Surgery on a marked fiber of an $S^2$-bundle
over $S^2$ caps the exterior of the fiber by $S^1\times D^3$.
The product gluing gives
\begin{equation}\label{boundary}
  (S^1\times D^3)\cup_{S^1\times S^2}(D^2\times S^2)
  =\partial(D^2\times D^3)\cong S^4
\end{equation}
after rounding corners.

Let $U$ be a compact connected oriented smooth four-manifold with
$\partial U\cong S^1\times S^2$, $\pi_1(U)=1$ and $\chi(U)=2$.
Let $\widehat U$ be the manifold obtained by capping $U$ with
$S^1\times D^3$. The inclusion of the boundary into the cap
induces an isomorphism on fundamental groups. Hence
$\pi_1(\widehat U)=1$ by the Seifert--van Kampen theorem. The cap and the
common boundary have Euler characteristic zero, so
$\chi(\widehat U)=2$. Simple connectivity and Poincar\'e
duality give $H_1(\widehat U;\Z)=H_3(\widehat U;\Z)=0$.
By duality and the universal coefficient theorem,
$H_2(\widehat U;\Z)$ is free abelian of rank $\chi(\widehat U)-2=0$.
The Hurewicz and Whitehead theorems give a homotopy equivalence $\widehat U\simeq S^4$.

Every orientation-preserving diffeomorphism of $S^1\times S^2$
extends over $S^1\times D^3$ \cite[proof of Theorem~A]{LP}.
Composition with a reflection of the $S^1$ factor reduces the
orientation-reversing case to the orientation-preserving case.
Consequently, a diffeomorphism of exteriors extends to a
diffeomorphism of the capped manifolds with the same orientation sign.

Let $f_t$, $0\le t\le1$, be a free homotopy between two ordered
unions of embedded oriented circles in a smooth four-manifold.
For distinct source points $x,y$, the condition $f_t(x)=f_t(y)$
has codimension four, whereas the space of triples $(x,y,t)$ has
dimension three. Vanishing of the derivative along a source circle
also has codimension four, whereas the space of pairs $(x,t)$ has
dimension two. By transversality, a generic perturbation relative
to $f_0$ and $f_1$ avoids both conditions. The resulting isotopy
extends to an ambient isotopy.

In particular, a nullhomotopic embedded circle $\gamma$ in a
closed four-manifold $H$ is isotopic to a standard circle in a
coordinate ball. By \eqref{boundary}, the compact exterior of
the standard circle in the ball is a punctured $S^2\times D^2$.
Hence the compact exterior of $\gamma$ in $H$ is diffeomorphic
to $(S^2\times D^2)\#H$.

\begin{theorem}\label{recover}
For $1\le r\le k$, blowing down $D_r$ induces a bijection from the
smoothings of $(C_k,D_r)$ to the smoothings of $C_{k-r}$.
For either oriented $S^2$-bundle $M$ over $S^2$ with a marked
fiber $F$, surgery on $F$ induces a bijection from the smoothings
of $(M,F)$ to the smoothings of $S^4$.
\end{theorem}

\begin{proof}
In a smoothing of $(C_k,D_r)$, remove the interiors of the normal
disk bundles of the $r$ marked spheres and cap the resulting
$S^3$ boundary components by four-balls. Denote the capped
manifold by $W$. The disk bundles, the four-balls and the common
boundary components are simply connected. Hence $\pi_1(W)=1$
by the Seifert--van Kampen theorem. The intersection form of $W$ is the
orthogonal complement of the $r$ marked classes of square $+1$
and is therefore isomorphic to $\langle1\rangle^{\oplus(k-r)}$.
Since $W$ is smooth, the Kirby--Siebenmann invariant vanishes.
Freedman's theorem gives a homeomorphism $W\to C_{k-r}$,
including the case $k=r$, with $C_0=S^4$ \cite{F}.

By Cerf's theorem, the smooth type of $W$ is independent of the
boundary identifications, and diffeomorphisms of pairs extend over
the four-ball caps \cite{C}. Conversely, taking the connected sum
of a smoothing $W$ of $C_{k-r}$ with $r$ copies of
$(\CP,\mathbb{CP}^1)$ in disjoint coordinate balls restores the
marked spheres. Uniqueness up to isotopy of finite configurations
of coordinate balls and of tubular neighborhoods makes the inverse
well defined on diffeomorphism classes.

Let $(M',F')$ be a smoothing of $(M,F)$. Since $(F')^2=0$, a
closed tubular neighborhood of $F'$ is diffeomorphic to
$S^2\times D^2$. Radial projection in the punctured normal disks
defines a deformation retraction of $M'\setminus F'$ onto the
compact exterior $U$. A homeomorphism of pairs identifies
$M'\setminus F'$ with $M\setminus F$. The bundle $M\to S^2$ is
trivial over the complement of a point. Hence
$U\simeq S^2$, $\pi_1(U)=1$ and $\chi(U)=2$. Capping $U$ by
$S^1\times D^3$ gives a homotopy four-sphere $H$. The extension
of boundary diffeomorphisms over the cap makes surgery on $F'$
well defined on diffeomorphism classes of pairs.

The core circle of the cap is nullhomotopic in $H$. An ambient
isotopy carries the core to a standard circle in a coordinate ball
and shrinks the cap into the ball. In the local $S^4$
model, the compact exterior of the circle is $D^2\times S^2$ by
\eqref{boundary}. Reverse surgery attaches a second copy of
$D^2\times S^2$ by the map
\[
  (\theta,x)\longmapsto(\theta,R_\theta x),
  \qquad (\theta,x)\in S^1\times S^2,
\]
where the loop $R_\theta$ represents the framing class in
$\pi_1(SO(3))$. The resulting $S^2$-bundle over $S^2$ has the
belt sphere as a fiber. The constant loop gives the product bundle
with a section of square zero. For a full rotation about an axis,
the section at a pole has odd square since the normal clutching
map has degree $\pm1$.
The local surgery therefore expresses $M'$ as the connected sum
of $H$ with an $S^2$-bundle over $S^2$. Since $H_2(H;\Z)=0$,
the bundle has the same intersection form as $M'$, hence as $M$.
The parity of the form distinguishes the two bundles. Thus
$(M',F')\cong(M\#H,F)$.

Conversely, for every smooth homotopy four-sphere $H$, the pair
$(M\#H,F)$ is a smoothing of $(M,F)$. The exterior of a fiber
in $M$ is $D^2\times S^2$, so surgery on $F$ in $M\#H$ recovers
$H$ by \eqref{boundary}.
\end{proof}

Assume the separation theorem \cite[Theorem~1.3]{M} for the
sequence $(X_i)$ of Section~\ref{sec: connected sums}. For each
fixed $k\ge1$, the sums $\#^k X_i$ are pairwise nondiffeomorphic
as oriented manifolds. Blowing down $D_k$ in $(\#^k E_i,D_k)$
recovers $-(\#^k X_i)$. Hence the marked pairs $(\#^k E_i,D_k)$
are pairwise nondiffeomorphic as oriented pairs.
Under the stronger hypotheses of Theorem~\ref{thm:unmarked},
the ambient manifolds $\#^k E_i$ themselves are pairwise
nondiffeomorphic.

For either oriented $S^2$-bundle $M$ over $S^2$, let $(M',F')$
be a smoothing of $(M,F)$. The marked sphere $F'$ has square
zero and represents a nonzero class in $H_2(M';\Q)$ since the
fiber $F$ meets a section transversely in a single point.
Suppose $M'$ admits a symplectic form inducing the bundle
orientation. Since $b_1(M')=0$ and $b_2^+(M')=b_2^-(M')=1$,
the existence of the square-zero sphere $F'$ implies by
\cite[Proposition~3.4]{Ham} that $M'$ is diffeomorphic to a
rational surface. Up to diffeomorphism, the only rational
surfaces with $b_2=2$ are
$S^2\times S^2$ and $\CP\#\CPb$, distinguished by the parity of
the intersection form. Thus $M'$ is diffeomorphic to the
standard bundle $M$.

Both standard bundles contain embedded spheres of positive and
negative square. In $S^2\times S^2$, let $a,b$ denote the factor
classes. The diagonal and the graph of a reflection represent
$a+b$ and $a-b$, respectively. Since $a^2=b^2=0$ and
$a\cdot b=1$, the self-intersection numbers are
$(a+b)^2=2$ and $(a-b)^2=-2$. In the twisted bundle, the pencil
of lines through the blown-up point of $\CP$ gives the ruling.
The exceptional sphere and the proper transform of a line
avoiding the point are disjoint sections of squares $-1$ and
$+1$, respectively.

Choose the connected-sum ball in $M$ disjoint from both spheres.
For the twisted bundle, blowing down the exceptional section in
$M\#(-X_i)$ gives $E_i$. Reversing the ambient
orientation changes the signs of both self-intersection numbers.
Thus $M$ and $M\#(-X_i)$ contain a sphere of positive square in
either orientation. By \cite[Theorem~1.4 and Example~3.2]{RW},
the ordinary skein lasagna modules of both manifolds vanish in
either orientation. Puncturing away from the two spheres preserves
the vanishing for every boundary link.

\begin{corollary}\label{compact}
Capping by $S^1\times D^3$ induces a bijection from the oriented
smoothings of $S^2\times D^2$ with unparametrized boundary to the
oriented smoothings of $S^4$. The inverse sends $\Sigma$ to
$(S^2\times D^2)\#\Sigma$. The same maps induce inverse bijections
on unoriented diffeomorphism classes.
\end{corollary}

\begin{proof}
Let $P=S^2\times D^2$ and let $W$ be an oriented smoothing of $P$.
Then $\pi_1(W)=1$ and $\chi(W)=2$. Moise's theorem \cite{Mo}
and uniqueness of smoothing for PL three-manifolds give
$\partial W\cong S^1\times S^2$.
Capping $W$ by $S^1\times D^3$ gives a homotopy four-sphere $H$.
Diffeomorphisms between smoothings of $P$ extend over the caps
with the same orientation sign.

Let $\gamma$ be the core circle of the cap attached to $W$.
The compact exterior of $\gamma$ in $H$ is $W$, since the cap
is a closed tubular neighborhood of $\gamma$. Form $S^4\#H$
using a ball in the interior of the $D^2\times S^2$ piece of
\eqref{boundary}. The resulting decomposition is
\[
  H\cong S^4\#H
  \cong (S^1\times D^3)\cup_{S^1\times S^2}
  \bigl((D^2\times S^2)\#H\bigr).
\]
Let $\gamma_0$ be the core circle of $S^1\times D^3$ in the
displayed decomposition. Since $\pi_1(H)=1$, the circles
$\gamma$ and $\gamma_0$ are freely homotopic and hence ambiently
isotopic by the general position argument preceding
Theorem~\ref{recover}. By uniqueness of tubular neighborhoods,
a further ambient isotopy carries the image of the original
cap onto the displayed $S^1\times D^3$. Since the boundary is
unparametrized, no matching of framings is required.
Restriction to the compact exteriors gives an
orientation-preserving diffeomorphism
$W\cong (D^2\times S^2)\#H\cong P\#H$.
Conversely, the displayed decomposition shows that capping
$P\#H$ by the product gluing recovers $H$.

Reflection in the $S^2$ factor gives an orientation-preserving
diffeomorphism $-P\cong P$. Consequently,
$-(P\#H)\cong P\#(-H)$ by an orientation-preserving diffeomorphism.
Both capping and connected sum with $P$ therefore descend to
unoriented diffeomorphism classes.
\end{proof}

\begin{corollary}\label{cor:marked-rank-two}
Assume the separation theorem \cite[Theorem~1.3]{M} for the
sequence $(X_i)$ of Section~{\rm \ref{sec: connected sums}}. For either
oriented $S^2$-bundle $M$ over $S^2$, let $F_i$ be a fiber in
the bundle summand of $M\#(-X_i)$ disjoint from the connected-sum
ball. The pairs $(M\#(-X_i),F_i)$ are pairwise nondiffeomorphic
as oriented pairs. The compact exteriors
$(S^2\times D^2)\#(-X_i)$ are pairwise nondiffeomorphic oriented
exotic smoothings of $S^2\times D^2$ with unparametrized boundary.
On a common infinite subsequence, both conclusions hold up to
arbitrary diffeomorphism.

For $M=S^2\times S^2$, the manifolds $M\#(-X_i)$ along a
further infinite subsequence are orientation-preservingly
diffeomorphic to a single smooth manifold $Y$ homeomorphic to
$S^2\times S^2$.
The images of the fibers in $Y$ can be oriented to represent
the same primitive class of square zero. The spheres are
topologically isotopic and have pairwise nondiffeomorphic compact
exteriors even up to orientation reversal. Each sphere
has a square-zero geometric dual. No pair of distinct spheres
admits a common square-zero geometric dual, even after independent
smooth isotopies.
\end{corollary}

\begin{proof}
The compact exterior of $F_i$ is $(S^2\times D^2)\#(-X_i)$.
Capping the exterior by $S^1\times D^3$ recovers $-X_i$
(Theorem~\ref{recover} and Corollary~\ref{compact}).
A diffeomorphism of marked pairs restricts to a diffeomorphism
of exteriors, and extension over the caps preserves the orientation
sign. By \cite[Theorem~1.3]{M}, the spheres $-X_i$ and the standard
sphere $S^4$ are pairwise nondiffeomorphic as oriented manifolds. A reflection of $S^4$
also excludes an orientation-reversing diffeomorphism
$-X_i\to S^4$. Thus the compact exteriors give infinitely many
exotic smoothings of $S^2\times D^2$ up to orientation-preserving
diffeomorphism.

Each unoriented diffeomorphism class contains at most two oriented
diffeomorphism classes. Hence an infinite subsequence of the
spheres $-X_i$ has pairwise distinct unoriented diffeomorphism
types. The corresponding compact exteriors and, for each choice
of bundle, the corresponding marked pairs remain pairwise
nondiffeomorphic without the orientation restriction.

Let $M=S^2\times S^2$. To identify the ambient manifolds
$M\#(-X_i)$, pass to a further infinite subsequence with
$(p_{i1},p_{i2})$ constant modulo $4$. In each knot bar,
the passage from the unknot $K(1)$ to $K(p)$ uses twists of
exponents
\[
  m=\frac{p-1}{2}\qquad\text{and}\qquad -4m
\]
about the two-strand braid axis and a small meridian of the
companion, respectively \cite[Section~3.1]{O}. The residue of
$p$ modulo $4$ determines the parity of $m$, and $-4m$ is even.
Thus corresponding twist coefficients in the two knot bars have
the same parity throughout the subsequence.

The axis and the meridian form a split unlink in $S^3$, since
the meridian lies in a ball disjoint from the unknotted axis.
Both circles have linking number zero with $K(1)$. For each
circle, choose a spanning disk disjoint from the other circle.
Tubing the disk along $K(1)$ removes pairs of intersection
points of opposite sign and gives an oriented surface disjoint
from the knot and the other circle. Similarly, $K(1)$ bounds a
Seifert surface disjoint from both circles. Remove a small ball
meeting $K(1)$ in a trivial arc and disjoint from both circles
and their spanning surfaces. In the complementary ball, choose
the two zero-framed parallel strands sufficiently close to the
remaining arc to miss both surfaces. Thus the surgery circles
and their spanning surfaces lie in the interior of $H(K(1))$.
Each twist is a Dehn surgery of
slope $\mu+n\lambda$ in the meridian--longitude basis of an
unknotted component. Since the unlink is split, any partial
sequence of twists preserves $S^3$. The Seifert surface for
$K(1)$ determines the preferred longitude at every stage,
so the parallel strands retain the zero framing and the
boundary marking is unchanged.
Likewise, the surface bounded by each surgery circle determines
the preferred longitude of that circle after surgery on the other.
Thus every intermediate closed four-manifold is a homotopy
four-sphere by \cite[Proposition~2.3]{O}.

Fix three of the four twist coefficients in the two knot bars.
Let $C$ be the remaining surgery circle, with meridian $\mu$
and preferred longitude $\lambda$. After performing the three
fixed twists, remove $S^1\times\operatorname{int}\nu C$ from
the resulting closed four-manifold. The remaining boundary
is $S^1\times\partial\nu C\cong T^3$.
For a signed twist coefficient $n$, let $s=\mu+n\lambda$.
Let $N_n$ and $Z$ be the closed four-manifolds obtained by
gluing in $S^1\times(S^1\times D^2)$, keeping the first $S^1$
factor fixed and identifying the meridian of the solid torus
with $s$ and $\lambda$, respectively. The manifold $Z$ is
independent of $n$. The stabilized manifolds $N_n\#M$ and
$N_{n'}\#M$ can be compared by surgery on a fixed circle
in $Z$.

In a slice of the knot bar, the slopes $s$ and $\lambda$ have
geometric intersection number one. Choose product coordinates
on the filling solid torus of $N_n$ with meridian $s$ and
longitude $\lambda$. The product of the core circle with a
radius of the meridian disk is an annulus joining the core
to $\lambda$. Attaching the annulus to the surface bounded by
$\lambda$ gives a Seifert surface for the core in the slice.
The normal to the surface in the slice and the $S^1$ direction
of the knot bar frame the normal bundle of the surface in $N_n$.
Along the core, the inward normal in the annulus and the normal
to the annulus in the slice give a constant frame of the
meridian disk. Together with the $S^1$ direction, these vectors
give the product framing of the core. The spin
structure of $N_n$ induces a spin structure on the normally
framed surface. Since the core is the sole boundary component
of the surface, the induced spin structure on the core is bounding.
The spin structure of $N_n$ therefore extends over the surgery
trace. Since $N_n$ is simply connected, the argument in the
proof of Theorem~\ref{recover} identifies the surgered manifold
with the connected sum of $N_n$ and an $S^2$-bundle over $S^2$.
The spin condition excludes the bundle with odd intersection form,
so surgery gives $N_n\#M$.

To express the same surgery in terms of $Z$, decompose the
$S^1$ factor of the knot bar into two arcs $I_+$ and $I_-$ with
common endpoints. Reserve a product collar of the common
boundary $T^3$ in each filling. In the remaining pieces,
let $D_s$ and $D_\lambda$ be disks with boundary
slopes $s$ and $\lambda$, respectively. The filling piece of
$N_n$ is $S^1\times\partial D_\lambda\times D_s$. Surgery on the
core circle over the midpoint of $I_+$ replaces
$I_+\times\partial D_\lambda\times D_s$ by
$\partial(I_+\times D_s)\times D_\lambda$. After reordering
the factors and rounding corners, the resulting piece is
\[
 (I_-\times\partial D_\lambda\times D_s)
 \ \cup\ (\partial I_+\times D_\lambda\times D_s)
 \ \cup\ (I_+\times D_\lambda\times\partial D_s).
\]
Since $\partial I_+=\partial I_-$, the first two terms form
$\partial(I_-\times D_\lambda)\times D_s$ up to reordering
the factors. Thus the same piece results from surgery on the
core circle over the midpoint of $I_-$ in the filling piece
$S^1\times D_\lambda\times\partial D_s$ of $Z$. The slope $s$
and the $S^1$ direction of the knot bar specify the framing.
The two descriptions agree in the product coordinates on the
outer boundary, so the identification extends by the identity
on the common exterior.

In the fixed $\lambda$-filling $Z$, use coordinates
$(z,w)\in D_\lambda\times S^1$ with longitude $s$. For $n'$,
the new longitude is $s'=\mu+n'\lambda=s+(n'-n)\lambda$.
The two parametrizations of the filling solid torus differ
by the map
\[
  (z,w)\longmapsto (w^{\,n'-n}z,w),
\]
which fixes the core pointwise and takes the longitude $s$ to $s'$.
Along the core, the normal disk rotates $n'-n$ times while
the $S^1$ direction of the knot bar remains fixed. The inclusion
$SO(2)\hookrightarrow SO(3)$ induces reduction modulo two on
fundamental groups. Hence $n\equiv n'\pmod2$ gives homotopic
framings and an orientation-preserving diffeomorphism
\[
  N_n\#M\cong N_{n'}\#M.
\]
Applying the comparison successively to the four twist coefficients
gives $X_i\#M\cong X_j\#M$ for all indices in the subsequence.
Reversing orientations and reflecting a factor of $M$ gives
orientation-preserving diffeomorphisms
$M\#(-X_i)\cong Y$, where $Y=M\#(-X_j)$ for a fixed index $j$.
Since $X_j$ is a homotopy four-sphere, $Y$ is homeomorphic to $M$.

In each product summand, a complementary factor sphere disjoint
from the connected-sum ball meets $F_i$ transversely in a single
point. Under the diffeomorphism to $Y$, the complementary sphere
becomes a square-zero geometric dual to the image of $F_i$.

In the factor basis $a,b$ of $H_2(Y;\Z)$, the identity
$(ua+vb)^2=2uv$ implies $uv=0$ for a class of square zero.
Primitivity then gives $ua+vb\in\{\pm a,\pm b\}$. On a further
infinite subsequence, the images of the fibers can therefore be
oriented to represent the same homology class.

Since $Y$ and the compact exteriors $(S^2\times D^2)\#(-X_i)$
are simply connected, the homologous spheres are topologically
isotopic by Sunukjian's theorem \cite[Theorem~7.1]{Su}.
The spheres are also homotopic by the Hurewicz isomorphism
$\pi_2(Y)\cong H_2(Y;\Z)$. If two distinct spheres admitted a
common square-zero geometric dual after independent smooth
isotopies, Gabai's light bulb theorem \cite[Theorem~1.2]{Ga}
would give a smooth ambient isotopy between the resulting
spheres. The original compact exteriors would then be
diffeomorphic, a contradiction.
\end{proof}

\section{Surgery on a free basis}
\label{sec: surgery}

Let $H_0=S^4$ and recall that $H_g=\#^g(S^1\times S^3)$ for
$g\geq1$. The compact exterior of a product circle
$S^1\times\{p\}$ in $H_1$ is $S^1\times D^3$. By \eqref{boundary},
surgery with the product framing gives $S^4$. For simply
connected smooth four-manifolds $N$ and $N'$, Kawauchi
\cite[Section~3, Proposition]{Kaw} used circle surgery to prove
that $H_1\#N\cong H_1\#N'$ implies $N\cong N'$.

For $g>1$, a diffeomorphism can take a product circle to a
circle representing a product of several generators. Sliding the
attaching balls of the tubes in $H_g\#N'$ allows a change of
free basis before surgery.

\begin{proposition}\label{cancel}
Let $g\geq1$ and let $N$ be a closed simply connected oriented
smooth four-manifold. Suppose that disjoint oriented embedded
circles $C'_1,\ldots,C'_g$ in $H_g\#N$ represent the conjugacy
classes of a free basis of $\pi_1(H_g\#N)$. Surgery on
$C'_1,\ldots,C'_g$ with arbitrary oriented normal framings gives
a manifold orientation-preservingly diffeomorphic to $N$.

Let $N$ and $N'$ be closed connected oriented smooth four-manifolds
with $\pi_1(N)\cong\pi_1(N')\cong\Z/n$ for some $n\geq1$.
If $f:H_g\#N\to H_g\#N'$ is a diffeomorphism, then there is a
diffeomorphism $N\to N'$ with the same orientation sign as $f$.
\end{proposition}

\begin{proof}
First let $N$ be any closed connected oriented smooth four-manifold.
Let $C_i$ be a product circle in the $i$th $S^1\times S^3$
summand of $H_g\#N$. Surgery on $C_1,\ldots,C_g$ with the
product framings replaces each
$S^1\times S^3$ summand by $S^4$ and hence gives $N$.

The oriented normal bundle of each $C_i$ is trivial and has two
homotopy classes of framings since $\pi_1(SO(3))=\Z/2$.
Passing to the other framing composes the boundary gluing with
\[
  (t,x)\longmapsto(t,R_t x),\qquad (t,x)\in S^1\times S^2,
\]
where the loop $R_t$ represents the nontrivial class in
$\pi_1(SO(3))$. The same formula for $x\in D^3$ gives an
orientation-preserving diffeomorphism of the product exterior.
Choose the connected-sum balls in the product exteriors over
an interval on which $R_t=\operatorname{id}$. The extension
fixes a neighborhood of each ball. Thus surgery on the product
circles gives $N$ with either framing on each circle.

To realize the Nielsen transformations by ball slides, describe
the same manifold $H_g\#N$ by attaching $g$ tubes to $N$.
Choose disjoint balls $B_1,\ldots,B_g$ in a single coordinate
ball $B\subset N$. In each $B_i$ remove two disjoint open
coordinate balls and join the boundary spheres by a tube
$S^3\times[0,1]$.

Let $\tau_i$ be the arc of the original product circle $C_i$
in the $i$th tube. Write $C_i=\tau_i\delta_i$, where $\delta_i$
is the portion of $C_i$ lying outside the attached tube and
running from the terminal attaching sphere back to the initial
attaching sphere. In $B$ minus the $2g$
open attaching balls, choose paths $\alpha_i,\beta_i$ from a
common base point outside the $B_i$ to the initial and terminal
points of $\tau_i$, respectively. The Seifert--van Kampen theorem
gives $\pi_1(H_g\#N)\cong\pi_1(N)*F_g$ with $F_g$ freely
generated by $x_i=[\alpha_i\tau_i\beta_i^{-1}]$, $1\le i\le g$.
Since the punctured ball is simply connected,
$\delta_i\simeq\beta_i^{-1}\alpha_i$ relative to the endpoints.
Thus $[\alpha_i C_i\alpha_i^{-1}]=x_i$, so $C_i$ represents
the conjugacy class of $x_i$.

Fix $i$ and form $Y=N\#H_{g-1}$ using all the tubes except the
$i$th. Removing the interiors of the two remaining attaching
balls from $Y$ induces an isomorphism on fundamental groups.
Thus $\pi_1(H_g\#N)=\pi_1(Y)*\langle x_i\rangle$.

Slide the initial attaching ball of the $i$th tube around a
loop in $Y$ avoiding the base point and the terminal ball.
Choose an oriented frame along the loop with equal initial
and terminal frames. For a sufficiently small attaching ball,
the frame determines a motion of the ball and a collar back
to the original parametrizations. Isotopy extension gives an
ambient isotopy $\Phi_t$ of $Y$ fixing the base point
and a neighborhood of the terminal ball. The final
diffeomorphism fixes both attaching collars and extends by the
identity over the $i$th tube.

Let $\gamma$ be the loop traced by the endpoint of $\alpha_i$.
The two paths along the boundary of the square
$(s,t)\mapsto\Phi_t(\alpha_i(s))$ from $(0,0)$ to $(1,1)$
give $\Phi_1\circ\alpha_i\simeq\alpha_i\gamma$ in $Y$ relative
to the endpoints. Both endpoints of $\beta_i$ remain fixed,
so $\Phi_1\circ\beta_i\simeq\beta_i$ relative to the endpoints.
The inclusion isomorphism above allows the class of
$(\Phi_1\circ\alpha_i)\alpha_i^{-1}$ to be computed in $Y$.
Since $\Phi_t$ fixes the base point, the induced automorphism
fixes $\pi_1(Y)$ pointwise and sends
\[
  x_i\longmapsto [\alpha_i\gamma\alpha_i^{-1}]\,x_i.
\]
A slide of the terminal ball replaces $\beta_i$ by
$\beta_i\gamma$, where $\gamma$ now denotes the loop traced
by the endpoint of $\beta_i$. Since $x_i$ uses the reverse
path $\beta_i^{-1}$, the resulting automorphism sends
\[
  x_i\longmapsto x_i[\beta_i\gamma\beta_i^{-1}]^{-1}.
\]
A radial segment in the moving ball identifies the class of
$\gamma$ with the class of the loop traced by the center
under change of base point. Every loop based at the center
can be homotoped off the fixed base point and the other ball.
Reversing the loop inverts the multiplier. Hence the slides
realize $x_i\mapsto ax_i$ and $x_i\mapsto x_i a$ for every
$a\in\pi_1(Y)$.

For $j\ne i$, the slides give $x_i\mapsto x_jx_i$ and
$x_i\mapsto x_ix_j$ with all other generators fixed.
Permuting pairs of balls permutes the generators. Interchanging
the ends of the $i$th tube inverts $x_i$. Choose oriented ball coordinates so that the two
attaching maps differ by a reflection $\rho$ of $S^3$.
The interchange extends over the tube by
$(x,t)\mapsto(\rho(x),1-t)$ and preserves orientation since
both factors change orientation. Perform the permutations and interchanges in $B$
fixing the base point. Placing all attaching balls in $B$
keeps the paths $\alpha_i,\beta_i$ in a simply connected
region, so no factors from $\pi_1(N)$ occur in the based loops. Thus each Nielsen generator of
$\operatorname{Aut}(F_g)$ is realized by an orientation-preserving
diffeomorphism inducing the identity on $\pi_1(N)$.

Suppose $\pi_1(N)=1$. Order the given free basis according to
$C'_1,\ldots,C'_g$. By Nielsen's theorem, a composition of
Nielsen transformations takes the given basis to
$x_1,\ldots,x_g$. The corresponding orientation-preserving
diffeomorphism takes each $C'_i$ to a circle freely homotopic
to $C_i$. By the general position argument preceding
Theorem~\ref{recover}, a single ambient isotopy carries the ordered
union of the image circles to the ordered union of the product
circles. Transporting the prescribed framings to the product
circles proves the first assertion.

For the second assertion, let $A=\Z/n$. Use the product circles
in the source and target to identify both fundamental groups
with $A*F_g$. Changing the path from the target base point to
the image of the source base point changes $f_*$ by an inner
automorphism. To match the product circles up to isotopy,
it suffices to preserve the conjugacy class of each $x_i$.
For $n=1$, postcompose $f$ with an orientation-preserving
diffeomorphism realizing the inverse change of basis.

Suppose $n\geq2$. Since $A$ is finite and nontrivial, $A$ is
freely indecomposable. The Fuchs--Rabinovich generating set
for $\operatorname{Out}(A*F_g)$
\cite[Notation~5.1 and Corollary~5.3]{Mar} consists of the Nielsen
transformations of $F_g$, the multiplications
$x_i\mapsto ax_i$ and $x_i\mapsto x_i a$ for $a\in A$,
automorphisms of $A$ extended by the identity on $F_g$, and
partial conjugations of $A$ by $x_i$ fixing $F_g$.
Postcomposing the partial conjugation $a\mapsto x_i a x_i^{-1}$
with conjugation of the whole group by $x_i^{-1}$ gives
\[
  a\longmapsto a\quad(a\in A),\qquad
  x_j\longmapsto x_i^{-1}x_jx_i\quad(1\leq j\leq g).
\]
Thus each partial conjugation represents the same outer
automorphism as a change of basis in $F_g$.

An automorphism $\varphi$ of $A$ extended by the identity on
$F_g$ commutes with the Nielsen transformations. Conjugation
by $\varphi$ replaces the multiplier $a$ in either multiplication
by $\varphi(a)$. Thus all factor automorphisms
can be moved to the right in a product of generators, giving
\[
  [f_*]=u[\varphi]\quad\text{in }\operatorname{Out}(A*F_g),
\]
where $u$ is a product of Nielsen transformations and
multiplications by elements of $A$. The ball motions in
$H_g\#N'$ realize $u^{-1}$ by an orientation-preserving
diffeomorphism. After postcomposition the induced outer
automorphism is $u^{-1}[f_*]=[\varphi]$, so the conjugacy
class of each $x_i$ is preserved.

In both cases the image of each product circle is freely
homotopic to the corresponding product circle in the target.
As in the first part of the proof, an ambient isotopy matches
the ordered parametrized circles. Transport the product tubular
neighborhoods by the resulting diffeomorphism. For an
orientation-preserving $f$, the map of exteriors extends
over the surgery caps by the identity in the transported
coordinates. For an orientation-reversing $f$, precompose each
transported tubular parametrization with a reflection of the
normal $D^3$ to obtain an oriented framing. The resulting
boundary map extends over $D^2\times S^2$ by the identity on
$D^2$ and the corresponding reflection on $S^2$. Surgery on
the product circles recovers $N$ and $N'$ for either choice
of framing. The induced diffeomorphism $N\to N'$ therefore
has the same orientation sign as $f$.
\end{proof}

For relatively prime integers $p,q$ with $p\geq2$, let
\[
  M_{p,q}=S^1\times L(p,q),\qquad N_{p,q}=M_{p,q}\#\CP.
\]
Both manifolds have fundamental group $G=\Z\oplus\Z/p$.
The K\"unneth formula gives $H_2(M_{p,q};\Z)\cong\Z/p$.
The triples $(b_2,\chi,\sigma)$ for $M_{p,q}$ and $N_{p,q}$
are $(0,0,0)$ and $(1,1,1)$, respectively. To apply
Proposition~\ref{cancel}, pass to a characteristic cover of
$M_{p,q}$ diffeomorphic to $H_1$.

\begin{corollary}\label{exotic-lens-products}
Assume the separation theorem \cite[Theorem~1.3]{M}. For each
pair $p,q$ as above, an infinite subsequence of
$M_{p,q}\#(-X_i)$ consists of pairwise nondiffeomorphic exotic
smoothings of $M_{p,q}$, even after forgetting orientation.
Under the closed-module calculation of
\cite[Theorems~1.1(1) and~1.2]{O}, the sum $N_{p,q}\#(-X_i)$
is an exotic smoothing of $N_{p,q}$ for every $i$.
Under the hypotheses of Theorem~\ref{thm:unmarked}, the sums
$N_{p,q}\#(-X_i)$ for the entire sequence of
Section~{\rm\ref{sec: connected sums}} are pairwise
nondiffeomorphic exotic smoothings, even after forgetting
orientation.
\end{corollary}

\begin{proof}
The argument in the introduction gives orientation-preserving
homeomorphisms $M_{p,q}\#(-X_i)\to M_{p,q}$ and
$N_{p,q}\#(-X_i)\to N_{p,q}$. For a manifold $X$ with
fundamental group $G$, let $\widehat X$ be the connected cover
corresponding to $pG=p\Z\oplus 0$. Every automorphism of $G$
commutes with multiplication by $p$, so $pG$ is characteristic.
Since $G/pG\cong(\Z/p)^2$, the covering degree is $d=p^2$.

The product of the degree-$p$ cover of $S^1$ and the universal cover
$S^3\to L(p,q)$ has image $pG$ on fundamental groups. Hence
$\widehat M_{p,q}\cong H_1$. For a simply connected summand $P$,
each of the $d$ lifts of the connected-sum ball is replaced by a
copy of $P\setminus\mathring D^4$. Thus for any oriented
homotopy four-sphere $\Sigma$,
\[
\begin{aligned}
  \widehat{M_{p,q}\#\Sigma}&\cong H_1\#(\#^d\Sigma),\\
  \widehat{N_{p,q}\#\Sigma}&\cong H_1\#C_d\#(\#^d\Sigma).
\end{aligned}
\]
Since $pG$ is characteristic, every diffeomorphism between
the base manifolds lifts to a diffeomorphism of the covers
with the same orientation sign. All summands other than $H_1$ are simply
connected, so Proposition~\ref{cancel} applies with $g=n=1$.

For $i\ne j$, the sums $\#^d X_i$ and $\#^d X_j$ have no
index in common. Hence \cite[Theorem~1.3]{M} excludes an
orientation-preserving diffeomorphism between the two sums.
Comparison with the empty sum excludes an orientation-preserving
diffeomorphism $\#^d X_i\to S^4$. A reflection of $S^4$ also
excludes an orientation-reversing diffeomorphism. Each unoriented
diffeomorphism class contains at most two oriented classes.
Choose an infinite subsequence of the sums $\#^d X_i$ with
pairwise distinct unoriented diffeomorphism types. For
$\Sigma=-X_i$ and $\Sigma=S^4$, cancellation of $H_1$ in the
first formula gives $-(\#^d X_i)$ and $S^4$, respectively.
Hence the corresponding smoothings of $M_{p,q}$ are exotic
and pairwise nondiffeomorphic even after forgetting orientation.

A diffeomorphism $N_{p,q}\#(-X_i)\to N_{p,q}$ would lift to
a diffeomorphism of the corresponding covers. The second
formula and cancellation of $H_1$ would then give
\[
  \#^d E_i\cong C_d\#(\#^d(-X_i))\cong C_d.
\]
Corollary~\ref{cor:exotic-definite} with $k=d$ and
$i_1=\cdots=i_d=i$ excludes such a diffeomorphism under the
closed-module hypothesis.

Finally, a diffeomorphism between $N_{p,q}\#(-X_i)$ and
$N_{p,q}\#(-X_j)$ lifts to the characteristic covers. Applying
Proposition~\ref{cancel} to the second formula gives
\[
 C_d\#(-(\#^d X_i))\cong C_d\#(-(\#^d X_j)).
\]
For $i\ne j$ the two lists have disjoint supports $\{i\}$ and
$\{j\}$. Theorem~\ref{thm:unmarked} with $k=s=d$ excludes this
diffeomorphism. With the second list empty, the same argument
also distinguishes each sum from $N_{p,q}$ under the hypotheses
of Theorem~\ref{thm:unmarked} alone.
\end{proof}

For $p=2$ and $q=1$, the covers in the proof of
Corollary~\ref{exotic-lens-products} have degree four.
Under the separation hypothesis, $S^1\times\mathbb{RP}^3$
admits infinitely many pairwise nondiffeomorphic exotic
smoothings. Under the closed-module hypothesis,
$(S^1\times\mathbb{RP}^3)\#\CP$ admits an exotic smoothing.
Under the hypotheses of Theorem~\ref{thm:unmarked}, the
degree-four cover distinguishes infinitely many smoothings
of $(S^1\times\mathbb{RP}^3)\#\CP$.

\begin{corollary}\label{exotic-hg}
Assume the separation theorem \cite[Theorem~1.3]{M}. There is
an infinite subsequence of $(X_i)$ such that, for every $g\geq1$,
the corresponding sums $H_g\#(-X_i)$ are pairwise nondiffeomorphic
exotic smoothings of $H_g$, even after forgetting orientation.
\end{corollary}

\begin{proof}
Choose an infinite subsequence as in the proof of
Corollary~\ref{cor:marked-rank-two}. The spheres $-X_i$ in the
subsequence and the standard $S^4$ are pairwise nondiffeomorphic
even after forgetting orientation. By Proposition~\ref{cancel},
the corresponding sums $H_g\#(-X_i)$ and $H_g\#S^4\cong H_g$
are pairwise nondiffeomorphic.
The connected-sum argument in the introduction gives
orientation-preserving homeomorphisms $H_g\#(-X_i)\to H_g$.
\end{proof}

The same surgery argument applies with a definite summand.
For fixed $g,k\geq1$, the manifolds $H_g\#C_k\#(-X_i)$ are
pairwise nondiffeomorphic exotic smoothings of $H_g\#C_k$
under the hypotheses of Theorem~\ref{thm:unmarked}. Indeed,
Proposition~\ref{cancel} removes $H_g$ in a comparison between
two such smoothings or with $H_g\#C_k$, and
Theorem~\ref{thm:unmarked} applies to the remaining summands.

\section{Yamabe invariants of the closed examples}
\label{sec: Yamabe}

Let $\Yam(N)$ denote the smooth Yamabe invariant of a closed
manifold $N$.

\begin{lemma}\label{yamabe}
Let $N$ be a closed connected oriented smooth four-manifold with
$\Yam(N)\leq0$. Then $\Yam(N\#H_g)=\Yam(N)$ for every $g\geq0$.
\end{lemma}

\begin{proof}
Petean \cite[Proposition~3]{P} proved the case $g=1$. Since
$H_0=S^4$ and $H_{g+1}\cong H_g\#H_1$, the general case follows
by induction on $g$.
\end{proof}

\begin{theorem}\label{main}
Let $g\geq1$. Suppose $\Sigma_j$ is an infinite sequence of
pairwise nondiffeomorphic smooth homotopy four-spheres with
$\Yam(\Sigma_j)\leq\csp$. Then the sums $H_g\#\Sigma_j$ are
pairwise nondiffeomorphic exotic smoothings of $H_g$ with
\[
  \Yam(H_g\#\Sigma_j)=\Yam(\Sigma_j)\leq\csp.
\]
If $E$ is a smooth homotopy four-sphere with $\Yam(E)=\csp$,
then $H_g\#E$ is an exotic smoothing of $H_g$ with
$\Yam(H_g\#E)=\csp$.
\end{theorem}

\begin{proof}
The connected-sum argument in the introduction gives
homeomorphisms $H_g\#\Sigma_j\to H_g$ and $H_g\#E\to H_g$.
By Proposition~\ref{cancel}, a diffeomorphism
$H_g\#\Sigma_i\to H_g\#\Sigma_j$ would give a diffeomorphism
$\Sigma_i\to\Sigma_j$, forcing $i=j$. Lemma~\ref{yamabe} gives
the stated Yamabe invariants.

For surgery along an embedded $S^0$ (a pair of points) in a
four-manifold, the constant $\Lambda_{4,0}$ in the Yamabe surgery
estimate equals $\Yam(S^4)$
\cite[Theorem~1.3 and Corollary~1.4]{ADH}. The standard $H_g$
is obtained from $S^4$ by $g$ such surgeries, so repeated
application of the estimate gives $\Yam(H_g)\geq\Yam(S^4)$.
The universal upper bound gives
\[
  \Yam(H_g)=\Yam(S^4)=8\sqrt{6}\,\pi>0.
\]
Thus the negative Yamabe invariants distinguish $H_g\#\Sigma_j$
and $H_g\#E$ from the standard $H_g$.
\end{proof}

The cancellation argument in the proof of Theorem~\ref{main}
also applies to connected sums of $H_g$ with spins of lens
spaces, since Proposition~\ref{cancel} allows the other summand
to have finite cyclic fundamental group.

Let $L$ be a closed oriented three-manifold and let
$L^\circ=L\setminus\mathring D^3$, where $D^3$ is a ball
centered at $p\in L$. The \emph{spin} of $L$ is the closed
four-manifold
\[
  \partial(L^\circ\times D^2)
  =(L^\circ\times S^1)\cup_{S^2\times S^1}(S^2\times D^2).
\]
The gluing by the product identification replaces $D^3\times S^1$
in $L\times S^1$ by $S^2\times D^2$. Thus the spin of $L$ is
obtained by surgery on $\{p\}\times S^1$ with the product framing.

\begin{corollary}\label{cor:yamabe}
Assume the results announced by OpenAI in \cite{PM,EY}.
Let $g\geq1$ and let $B_n$ be the spin of $L(n,1)$ for an odd
integer $n\geq3$. Each of the manifolds $H_g$ and $B_n\#H_g$
admits infinitely many pairwise nondiffeomorphic exotic smoothings
with Yamabe invariant at most $\csp$. No such smoothing admits
an Einstein metric. For the homotopy four-sphere $E$ of
\cite[Theorem~1.1]{EY},
\[
  \Yam(H_g\#E)=\Yam((B_n\#E)\#H_g)=\csp.
\]
\end{corollary}

\begin{proof}
The equality $\Yam(E)=\csp$ follows from \cite[Theorem~1.1]{EY}.
By
\cite[Theorem~1.1 and Section~4.1]{PM}, connected sums of copies
of $E$ give infinitely many pairwise nondiffeomorphic homotopy
four-spheres $\Sigma_j$ with $\Yam(\Sigma_j)\leq\csp$.
Theorem~\ref{main} gives the required smoothings $H_g\#\Sigma_j$
and the equality $\Yam(H_g\#E)=\csp$.

Let $L=L(n,1)$. The exterior $L^\circ\times S^1$ of
$\{p\}\times S^1$ in $L\times S^1$ has fundamental group
$(\Z/n)\times\Z$. Attaching $S^2\times D^2$ kills the $\Z$
factor, so $\pi_1(B_n)\cong\Z/n$ by the Seifert--van Kampen theorem.
The surgery increases the Euler characteristic by two, so
$\chi(B_n)=2$. The product of the round quotient metric on $L$
and the standard metric on $S^1$ has positive scalar curvature.
By \cite[Theorem~A]{GL}, the circle surgery and connected sum
with $H_g$ preserve positive scalar curvature. Thus
$\Yam(B_n)>0$ and $\Yam(B_n\#H_g)>0$.

By \cite[Theorem~1.1 and Section~4.1]{PM}, connected sums of
$B_n$ with copies of $E$ give infinitely many pairwise
nondiffeomorphic smoothings $B_{n,j}$ of $B_n$ with
$\Yam(B_{n,j})\leq\csp$. Lemma~\ref{yamabe} gives
\[
  \Yam(B_{n,j}\#H_g)=\Yam(B_{n,j})\leq\csp.
\]
Hence the sums $B_{n,j}\#H_g$ are exotic smoothings of
$B_n\#H_g$. Since $\pi_1(B_{n,j})\cong\Z/n$, Proposition~\ref{cancel}
shows that the sums are pairwise nondiffeomorphic for each fixed $g$.

As observed in \cite[Section~4.1]{PM}, the upper bound
$\Yam(B_n\#E)\leq\csp$ is sharp. Indeed, $\Yam(B_n)>0$ and
Kobayashi's connected-sum inequality \cite{Ko} give
$\Yam(B_n\#E)\geq\Yam(E)=\csp$. Thus Lemma~\ref{yamabe} gives
\[
  \Yam((B_n\#E)\#H_g)=\Yam(B_n\#E)=\csp.
\]

Both $H_g$ and $B_n\#H_g$ have Euler characteristic $2-2g$.
For an Einstein metric on a smoothing with negative Yamabe
invariant, the Chern--Gauss--Bonnet formula \cite[Section~3]{P} would give
\[
  8\pi^2(2-2g)=\int\left(|W|^2+\frac{s^2}{24}\right)\,d\mathrm{vol},
\]
where $W$ is the Weyl curvature operator on two-forms and $s$
is the scalar curvature.
For $g>1$ the left-hand side is negative. For $g=1$ the integral
vanishes, so $s\equiv0$. The conformal class of a scalar-flat
metric has Yamabe constant zero, contradicting the negative
Yamabe invariant.
\end{proof}

\section{Circle surgery on the real Cartwright--Steger quotient}

Let $Y$ be the quotient of the Cartwright--Steger surface by the
real involution. Stipsicz and Szab\'o \cite[Theorem~1.1]{SS}
proved that $Y$ is homeomorphic to $\CP\#H_1$ and that the
descended Albanese map from $Y$ to the M\"obius band induces
an isomorphism on fundamental groups. Fix a homeomorphism
$h:Y\to\CP\#H_1$ and orient $Y$ so that $h$ preserves orientation.
Let $\gamma:S^1\hookrightarrow Y$ represent an Albanese generator
of $\pi_1(Y)\cong\Z$.

Let $f_0,f_1:S^1\times D^3\hookrightarrow Y$ be tubular embeddings
of $\gamma$ representing the two homotopy classes of oriented
normal framings. Both have the same core
$f_0(s,0)=f_1(s,0)=\gamma(s)$. For example, let $f_1(s,v)=f_0(s,R_s v)$,
where $R_s$ rotates $D^3$ about a fixed axis through angle $2\pi s$
for $s\in\mathbb R/\Z$. The loop $s\mapsto R_s$ generates
$\pi_1(SO(3))\cong\Z/2$. For $i=0,1$, let
\[
  Z_i=\bigl(Y\setminus f_i(S^1\times\mathring D^3)\bigr)
       \cup_{f_i|_{S^1\times S^2}}(D^2\times S^2).
\]
Akhmedov and Yeung \cite[Propositions~6.4 and~6.6]{AY} proved
that both $Z_0$ and $Z_1$ are homeomorphic to $\CP$ and that
$Z_1$ is obtained from $Z_0$ by a Gluck twist along the belt
sphere $\{0\}\times S^2$.

Let $\ell$ be a projective line in $\CP$ disjoint from the
connected-sum ball. The inverse image $h^{-1}(\ell)$ represents
a spherical class $a\in H_2(Y;\Z)$ with $a^2=1$. Since surgery
on the belt sphere in $Z_0$ recovers $Y$, the theorem of
Akbulut and Yasui \cite[Theorem~1.1]{AkY} gives $Z_0\cong Z_1$.
An isotopy from $f_0$ to $f_1$ gives a diffeomorphism with
prescribed restriction to $D^2\times S^2$.

\begin{theorem}\label{framings}
There is an orientation-preserving diffeomorphism $Z_0\to Z_1$
that restricts to the identity on $D^2\times S^2$ in the given
parametrizations.
\end{theorem}

\begin{proof}
Since $a^2=1$, Wu's formula gives $\langle w_2(Y),a\rangle=1$.
The isotopy of $f_0$ and $f_1$ follows from Kosanovi\'c's
theorem \cite[Theorem~B(1)]{K} and can be constructed directly.

Let $T^2=S^1_s\times S^1_t$ and let $F_0(s,t)=\gamma(s)$.
Choose a disk $D\subset T^2$ disjoint from $S^1_s\times\{0\}$.
By a homotopy supported in a slightly larger disk, make $F_0$
constant on $D$ with value $y\in Y$. Replace the restriction
to $D$ by a representative $D/\partial D\cong S^2\to Y$ of $a$
mapping the collapsed boundary to $y$. Since the original map
factors through $S^1$, the resulting map $F:T^2\to Y$ satisfies
\[
  F_*[T^2]=a,\qquad F(s,t)=\gamma(s)\quad\text{for $t$ near $0$}.
\]
By smooth approximation and the general position argument
preceding Theorem~\ref{recover}, a homotopy fixed near $t=0$
makes $F$ smooth and each $F(\cdot,t)$ an embedding.

Let $\nu$ be the normal bundle of the family of circles, with
fiber $T_{F(s,t)}Y/\langle\partial_s F(s,t)\rangle$ at $(s,t)$.
Since $\partial_s F$ spans a trivial line subbundle of $F^*TY$,
\[
  \langle w_2(\nu),[T^2]\rangle
  =\langle w_2(Y),F_*[T^2]\rangle
  =\langle w_2(Y),a\rangle=1.
\]
Cut $T^2$ along $S^1_s\times\{0\}$ and extend the framing of
$f_0$ at $t=0$ over the cylinder $S^1_s\times[0,1]$. After
orthonormalization, the two end framings differ by a loop in
$SO(3)$. If the loop were nullhomotopic, a homotopy near $t=1$
would make the end framings agree and give a framing of $\nu$
over $T^2$, contrary to $w_2(\nu)\ne0$. Since
$\pi_1(SO(3))\cong\Z/2$, the framing at $t=1$ is homotopic
to the framing of $f_1$.

After adjusting the framing near $t=1$, use the normal exponential
map to obtain an isotopy of tubular embeddings with the prescribed
end framings. By compactness, a single sufficiently small radius
works for all $t\in[0,1]$. Radial shrinking
and uniqueness of tubular neighborhoods give an isotopy from
$f_0$ to $f_1$. By the isotopy extension theorem, there is an
ambient isotopy $\Phi_t$ of $Y$ with
\[
  \Phi_0=\operatorname{id}_Y,\qquad \Phi_1\circ f_0=f_1.
\]
Thus $\Phi_1$ identifies the two exteriors and restricts to the
identity in the boundary parametrizations. After straightening
on a collar relative to the boundary, the diffeomorphism of
exteriors extends by the identity on $D^2\times S^2$.
\end{proof}

Let $Z=Z_0\cong Z_1$. Since circle surgery preserves signature,
$\sigma(Z)=\sigma(Y)=1$.
Akhmedov and Yeung \cite[Question~9.3]{AY} ask whether $Z$ is
diffeomorphic to $\CP$. Stipsicz and Szab\'o \cite[Remark~1.3]{SS}
announce a diffeomorphism $Y\to\CP\#H_1$ and defer the proof to
subsequent work. Since $[\gamma]$ generates $\pi_1(Y)$,
the announced diffeomorphism would give $Z\cong\CP$ by
Proposition~\ref{cancel}, as in \cite[Corollary~6.5]{AY}.
The calculation for $\CPb$ in Appendix~\ref{app:skein-lasagna}
would then give
$V(-Z)=\Q e_{-Z}$ with $e_{-Z}\ne0$.

An independent computation of $V(-Z)$ is left for future work.
Suppose that $\dim V(-Z)\geq2$. For $1\leq r\leq k$, the connected-sum
formula in Appendix~\ref{app:skein-lasagna} gives an injection
\[
  V(-Z)^{\otimes r}\longrightarrow
  V\bigl(-((\#^r Z)\#C_{k-r})\bigr).
\]
For $r<k$, the injection is obtained by tensoring with the
nonzero empty filling $e_{-C_{k-r}}$ in the standard summand.
The target has dimension at least $2^r$, whereas $\dim V(-C_k)=1$.
Any diffeomorphism $(\#^r Z)\#C_{k-r}\to C_k$ would preserve
orientation since both signatures are $k>0$. Hence
$(\#^r Z)\#C_{k-r}$ is an exotic smoothing of $C_k$.

For the sums with $-X_i$, no assumption on $V(-Z)$ is needed.
Suppose that the empty filling $e_{X_i}$ and the paired torus
filling $[\mathcal F_i]$ of
Appendix~\ref{app:skein-lasagna} are linearly independent in
$V(X_i)$. Then $\dim V(X_i)\geq2$, so Theorem~\ref{definite}
with $W=Z$ and $\Sigma=X_i$ gives an exotic smoothing
$Z\#(-X_i)$ of $\CP$.

By the connected-sum argument in the introduction,
$Y\#(-X_i)$ is homeomorphic to $Y$ and hence to $\CP\#H_1$.
Choose the connected-sum ball in $Y$ disjoint from the tubular
neighborhood of $\gamma$. Surgery on $\gamma$ in $Y\#(-X_i)$
then gives $Z\#(-X_i)$. A diffeomorphism $Y\#(-X_i)\to\CP\#H_1$
would send $\gamma$ to a circle representing a generator of
$\pi_1(\CP\#H_1)$. By Proposition~\ref{cancel}, surgery on the
image circle would give $\CP$ for either framing, contradicting
the exoticity of $Z\#(-X_i)$. Hence $Y\#(-X_i)$ is an exotic
smoothing of $\CP\#H_1$.

\appendix
\section{Skein lasagna modules}
\label{app:skein-lasagna}

Sections~\ref{app:fillings}--\ref{app:ordinary-torus} of this appendix review the
ordinary rational $\mathfrak{gl}_2$ skein lasagna module
and the calculations used in the main text. The description
of fillings and gradings follows \cite[Lectures~5--6]{STOAT}.
The connected-sum formula and the class-zero calculation
for $\CPb$ are due to Manolescu and Neithalath \cite{MN},
with the grading correction in \cite{MNerr}. The finiteness
statement follows from Ren and Willis
\cite[Proposition~6.16]{RW}. In particular, the calculation
for $\CPb$ gives the nonzero empty-filling class used in
the proof of Theorem~\ref{definite}. The corresponding
calculation in the signed theory for
Corollary~\ref{cor:paired-tori} is given in
Appendix~\ref{app:signed}.

The ordinary skein lasagna calculation suffices to distinguish
the smoothings in Corollary~\ref{cor:exotic-definite} from
the standard smooth structure on $C_k$. Distinguishing these
smoothings from one another requires additional information.
The remaining subsections introduce the basic definitions
and constructions from \cite{O,OG,M} needed to follow the
separation argument in Appendix~\ref{app:unmarked}.
To illustrate the main ideas, we concentrate on the problem
of distinguishing $\CP\#(-X_i)$ and $\CP\#(-X_j)$ for
$i\ne j$.
The material in Sections~\ref{app:puncture-guide}--\ref{app:last-guide}
is needed only for the proof of Theorem~\ref{thm:unmarked}
in Appendix~\ref{app:unmarked}.

\subsection{Fillings}
\label{app:fillings}

Let $X$ be a compact oriented smooth four-manifold, and let
$L\subset\partial X$ be a framed oriented link, possibly empty.
The ordinary rational $\mathfrak{gl}_2$ skein lasagna module
$\Las(X;L)$ is defined from framed surfaces in $X$ and the
bigraded $\mathfrak{gl}_2$ link homology $\operatorname{KhR}_2$
\cite{MWW}, \cite[Lectures~5--6]{STOAT}.
A \emph{framing} of a link in a three-manifold or of a surface
in a four-manifold is a trivialization of its normal bundle.
A \emph{link cobordism} from $K$ to $L$ in $S^3\times[0,1]$
is a properly embedded surface with incoming link $K$ and
outgoing link $L$, product near the two ends. In the framed
oriented theory the boundary orientations give $-K$ and $L$,
and the framings agree with the given ones at the ends.
Such a cobordism induces a linear map from the homology of $K$
to that of $L$. A product cylinder induces the identity, and
stacking cobordisms composes their maps.

Choose pairwise disjoint four-balls $B_1,\ldots,B_m\subset\operatorname{int}X$.
A filling $\mathcal F=(F;(B_i,v_i)_{i=1}^m)$ consists of a properly
embedded framed oriented surface $F$ and vectors $v_i$ satisfying
\[
 \begin{gathered}
 F\subset X\setminus\bigcup_{i=1}^m\operatorname{int}B_i,
 \qquad F\cap\partial X=L,\qquad K_i=F\cap\partial B_i,\\
 v_i\in\operatorname{KhR}_2(K_i;\Q),\qquad
 \partial F=L-\sum_{i=1}^m K_i
 \quad\text{as oriented boundary chains}.
 \end{gathered}
\]
The framing of $F$ restricts to the prescribed framing of $L$
and induces the framing of each $K_i$.
The balls $B_i$ are called input balls, and the vectors $v_i$ are
called labels. A label can record the contribution of a surface
inside the ball. More generally, any vector in the link homology
of $K_i$ is allowed. The vector space $\Las(X;L)$ is generated over $\Q$ by fillings, subject to
isotopy, linearity in each $v_i$, and substitution inside an input ball.

To describe substitution, let $s$ be the number of new smaller
input balls in the interior of $B_i$.
Let $G$ be a framed oriented surface inside $B_i$ with these
smaller input balls removed, framed outer boundary $K_i$, and input links
$J_1,\ldots,J_s$. The link cobordism map of $G$ sends labels
$u_j\in\operatorname{KhR}_2(J_j;\Q)$ to a vector in
$\operatorname{KhR}_2(K_i;\Q)$. The relation allows replacement of
the ball labelled $v_i$ by $G$ with labels $u_j$ if
\[
 \operatorname{KhR}_2(G)(u_1\otimes\cdots\otimes u_s)=v_i.
\]
When $s=0$, no smaller balls are removed and $G$ has boundary
$K_i$ with no input links. The cobordism map then has domain
$\operatorname{KhR}_2(\varnothing;\Q)=\Q$, the link homology of
the empty link. Evaluating $G$ means applying the map to the
generator $1\in\Q$ to obtain the label
$\operatorname{KhR}_2(G)(1)\in\operatorname{KhR}_2(K_i;\Q)$.
In particular, the same rule
allows evaluation of an entire filling in a four-ball and gives
$\Las(B^4;L)\cong\operatorname{KhR}_2(L;\Q)$
\cite[Lemma~6.4.1]{STOAT}.

\subsection{Gradings}\label{app:ordinary-gradings}
The complex computing $\operatorname{KhR}_2(K_i;\Q)$ has two
integer gradings. The homological degree $h$ gives the position
in the complex. The quantum degree $q$ is an additional grading
on the generators of the complex. The differential raises $h$
by one and preserves $q$, so homology can be taken separately
in each quantum degree. For example, the zero-framed unknot has
two generators in homological degree zero, with quantum degrees
$-1$ and $1$ \cite[Section~2.1, equation~(2)]{MN}.

For the construction of the complex and the normalization for
framed links, see \cite[Lectures~1--2]{STOAT},
\cite[Section~2.3, equation~(9)]{RW}. 
A nonzero label $v_i$ is homogeneous of bidegree $(h,q)$ if
$v_i\in\operatorname{KhR}_2^{h,q}(K_i;\Q)$, in which case we write 
$h(v_i)=h$ and $q(v_i)=q$.
By linearity, it suffices to consider nonzero homogeneous labels
$v_i$ and, in the substitution relation, nonzero homogeneous
input labels $u_j$. For each $i$, choose a two-chain $C_i$
in $B_i$ with $\partial C_i=K_i$. The tridegree of the filling
$\mathcal F$ is given by
\[
 h=\sum_{i=1}^m h(v_i),\qquad
 q=\sum_{i=1}^m q(v_i)-\chi(F),\qquad
 \alpha=\Bigl[F+\sum_{i=1}^m C_i\Bigr]\in H_2(X,L;\Z).
\]
The equality $H_1(B_i;\Z)=0$ gives existence of $C_i$, and
$H_2(B_i;\Z)=0$ gives independence of $\alpha$ from the choice
of $C_i$. Substitution inside $B_i$ changes the capped cycle by
a two-cycle supported in $B_i$, so $\alpha$ is unchanged. 
Note that the chains $C_i$ are needed for the definition of $\alpha$ only.

The cobordism map for $G$ preserves $h$ and has quantum degree
$-\chi(G)$. For a nonzero homogeneous output $v_i$,
$q(v_i)=\sum_j q(u_j)-\chi(G)$. Gluing along the
components of $K_i$ adds Euler characteristics,
$\chi(F\cup_{K_i}G)=\chi(F)+\chi(G)$, and gives the same total
quantum degree. If the output is zero, the substitution relation
sets the expanded homogeneous filling equal to zero.

For $L=\varnothing$, set $\Las(X)=\Las(X;\varnothing)$. A closed
surface $F$ with no input balls has $(h,q,\alpha)=(0,-\chi(F),[F])$.
In particular, $F=\varnothing$ represents $e_X$ in
$V(X)=\Las^{0,0}(X;0)$. For example, a framed sphere in $B^4$ with no input balls has
$q=-2$ and represents zero because $\Las(B^4;\varnothing)\cong\Q$
is concentrated in bidegree $(0,0)$.

\smallskip
\noindent\emph{Circles and dots.}
The two basis vectors for the zero-framed unknot have a useful
description in the ordinary Khovanov calculation. In the
quantum convention above, write $1$ for the label of a disk
and $X$ for the label of a disk with one dot. Their quantum
degrees are $-1$ and $1$, respectively. In the circle algebra
$\Q[X]/(X^2)$, adding a dot acts by multiplication by $X$,
so the \emph{operation} of adding a dot raises degree by two.
A saddle merging two circles acts by multiplication, and the
reverse saddle acts by comultiplication. In ordinary circle
coordinates the splitting and capping maps are
\[
 \Delta(1)=X\otimes1+1\otimes X,\qquad
 \Delta(X)=X\otimes X,\qquad
 \epsilon(1)=0,\quad \epsilon(X)=1
\]
\cite[Definitions~2.4--2.5]{Sano}.
For example, composing a disk with a cap gives an undotted
sphere with value $\epsilon(1)=0$. Adding one dot gives
a sphere with value $\epsilon(X)=1$.

A \emph{resolution} of a link diagram replaces each crossing
by one of the two planar smoothings. For a diagram with $n$
crossings the $2^n$ choices are the vertices of a cube.
A resolution with $c$ circles contributes a tensor product of
$c$ copies of the circle algebra, with grading shifts.
Changing one smoothing gives a saddle. The signed sum of
the edge maps is the differential in the Khovanov complex.
A sequence of diagrams describing a cobordism by births,
deaths, saddles and Reidemeister moves is called a \emph{movie}.
Section~\ref{app:matching} compares the maps of several movies
with the same outgoing link in a single such complex.

\subsection{Connected sums}\label{app:ordinary-sums}
Let $X$ and $Y$ be closed connected oriented smooth four-manifolds.
The modules $\Las(X)$ and $\Las(Y)$ have empty boundary links.
Given a filling $\mathcal F_X$ in $X$ and a filling $\mathcal F_Y$
in $Y$, choose the connected-sum balls disjoint from the two
surfaces and all input balls. The disjoint union
$\mathcal F_X\sqcup\mathcal F_Y$ is then a filling in $X\#Y$,
with the same input balls and labels as in the two summands.
Manolescu and Neithalath prove that this construction gives an
isomorphism
\[
 \Psi:\Las(X)\otimes_{\Q}\Las(Y)\longrightarrow\Las(X\#Y),
 \qquad
 [\mathcal F_X]\otimes[\mathcal F_Y]
 \longmapsto[\mathcal F_X\sqcup\mathcal F_Y]
\]
\cite[Corollary~7.3]{MN}, \cite[Section~6.3]{STOAT}.

The inverse is obtained by cutting fillings through the
connected-sum region. In the boundary connected-sum model used
in the proof, a transverse cut across the neck meets the surface
in a link $K$. The cobordism in the neck gives a label for the
split union $K\sqcup\overline K$, where $\overline K$ is the
mirror of $K$ with the orientation induced at the other end
of the neck \cite[Lemma~7.2]{MN}. The tensor-product
formula for the homology of a split link expresses this label
as a sum of simple tensors. Each tensor supplies one label for
each side of the cut, giving a sum of pairs of fillings in the
two summands \cite[proof of Theorem~1.4]{MN}.

The homological degrees add under disjoint union. The quantum
degrees also add because the labels from the two fillings are
combined and the Euler characteristics of the two surfaces add.
Under the isomorphism
\[
 H_2(X\#Y;\Z)\cong H_2(X;\Z)\oplus H_2(Y;\Z),
\]
the homology class of the union is the ordered pair of classes
of the two fillings. Thus $\Psi$ sends a tensor of classes of
tridegrees $(h,q,\alpha)$ and $(h',q',\alpha')$ to a class of
tridegree $(h+h',q+q',(\alpha,\alpha'))$.

Let $e_Y\in V(Y)$ denote the class of the filling in $Y$ with
empty surface and no input balls. Define $e_X$ in the same way.
The union of the two empty fillings is the empty filling in
$X\#Y$, so $\Psi(e_X\otimes e_Y)=e_{X\#Y}$.

Suppose $e_Y\ne0$. Choose a linear functional
$\lambda:\Las(Y)\to\Q$ with $\lambda(e_Y)=1$. Then
\[
 (\operatorname{id}_{\Las(X)}\otimes\lambda)(a\otimes e_Y)=a
 \quad \mathrm{for\ } a\in\Las(X).
\]
Consequently $a\mapsto\Psi(a\otimes e_Y)$ is injective.
Since $e_Y$ has tridegree $(0,0,0)$, this map restricts to an
injection $V(X)\to V(X\#Y)$.

In Theorem~\ref{definite}, the connected-sum map followed by the
map induced by the assumed diffeomorphism
$(-W)\#\Sigma\to-C_k$ sends $e_{-W}\otimes e_\Sigma$ to
$e_{-C_k}\ne0$. Hence $e_{-W}\ne0$, and tensoring with $e_{-W}$
in the first factor gives the injection used in the proof.

\subsection{Cable presentation}\label{app:cable-presentation}
For $n\in\Z$, the $n$-framed unknot trace $D(n)$ is obtained
by attaching a two-handle $D^2\times D^2$ to $B^4$ along the
unknot with framing $n$. The core and cocore of the handle are
$D^2\times\{0\}$ and $\{0\}\times D^2$.
Consider a filling of $D(-1)$ with empty boundary link and
underlying surface $F$. An isotopy puts the input balls in $B^4$
and makes $F$ transverse to the cocore. Near each intersection point
$(0,p)$, transversality expresses $F$ as a graph over a small disk
in the first factor. An isotopy makes the graph constant at $p$
near the cocore. After shrinking the two-handle in the first factor
and absorbing the intervening collar into $B^4$, the part of $F$
in the two-handle consists of one disk parallel to the core for each
intersection point. At a positive intersection the disk has the
core orientation, and at a negative intersection the disk has the
opposite orientation.

Choose a slightly smaller ball $B\subset\operatorname{int}B^4$
containing all the original input balls. Arrange the part of $F$
between $\partial B$ and $\partial B^4$ to consist of 
annuli extending the core-parallel disks to $\partial B$.
The surface $F\cap B$ gives a cobordism from the original input
links to the link $F\cap\partial B$. Applying the cobordism map
to the tensor product of the original labels gives a single label
on $F\cap\partial B$. By the substitution relation, the portion of
the filling inside $B$ can be replaced by the single input ball $B$
with the resulting label
\cite[proof of Theorem~1.1]{MN}, \cite[Lecture~7]{STOAT}.

Cap the input links of $F$ by two-chains $C_i$ in the input balls.
The resulting cycle represents the homology class
\[
 \alpha=\Bigl[F+\sum_i C_i\Bigr]\in H_2(D(-1);\Z).
\]
Use the capped core disk as the generator of $H_2(D(-1);\Z)\cong\Z$
and orient the cocore so that the generator has intersection
number $+1$ with the cocore. Since the capping chains lie in
$B^4$, only $F$ contributes to the intersection number. If $k_+$
and $k_-$ count the positive and negative intersections of $F$
with the cocore, then $\alpha$ corresponds to $k_+-k_-$.

For a class-zero filling, the two counts agree. Let
$r=k_+=k_-$ be the number of core-parallel disks of each
orientation. Transport the boundary circles of the $2r$ disks
along the annuli to $\partial B$. Let $L_r$ be the resulting
framed cable of the attaching unknot, oriented as the input
link, so that $\partial(F\setminus\operatorname{int}B)=-L_r$.
There are $r$ copies in each orientation.
When $r=0$, there are no core disks, so $L_0=\varnothing$ and
$\operatorname{KhR}_2(L_0;\Q)=\Q$ in bidegree $(0,0)$.

\subsection{Grading shift, braid map, and two annulus maps}
After evaluation inside $B$, a filling is represented by one
label on $L_r$ and $2r$ disks outside $B$. Each disk has Euler
characteristic one, so the grading formula subtracts $2r$ from
the quantum degree of the label and leaves the homological
degree unchanged. Write
\[
 A_r=\operatorname{KhR}_2(L_r;\Q)\{-2r\},
 \qquad
 A_r^{h,q}=\operatorname{KhR}_2^{h,q+2r}(L_r;\Q),
\]
where the braces denote a shift of the quantum grading by $-2r$.

Represent a braid $b$ by a motion of the $2r$ intersection
points in the cocore, keeping the points distinct throughout.
At the end of the motion, the positive points occupy the
original positive positions and the negative points occupy
the original negative positions. As the core-parallel disks
follow the moving points, the boundary circles trace a framed
cobordism from $L_r$ to $L_r$. The induced map on the shifted
link homology is denoted by $b_*:A_r\to A_r$.

An additional positive intersection and an additional negative
intersection give two new cable components in $L_{r+1}$. The
cobordism from $L_r$ to $L_{r+1}$ consists of product cylinders
on the original components and an annulus with boundary on the
two new components. A dot on the annulus means removing a small
disk and inserting an input ball with the standard quantum-degree-one
label of the zero-framed unknot \cite[Remark~2.9]{RW}. Denote the
maps on the shifted spaces by
\[
 \psi_r^{(0)},\psi_r^{(1)}:A_r\longrightarrow A_{r+1},
\]
with superscripts $0$ and $1$ for the undotted and once-dotted
annuli, respectively.

The undotted annulus has Euler characteristic zero. Removing a
disk increases $-\chi$ by one, and the dot label adds one more
to the quantum degree. Thus, before the cable shifts, the two
maps change the quantum degree by $0$ and $2$, respectively.
The shift changes from $-2r$ to $-2(r+1)$, so $\psi_r^{(0)}$
lowers $q$ by two and $\psi_r^{(1)}$ preserves $q$.
Both maps preserve $h$.

The class-zero part of $\Las(D(-1))$ is the quotient of
$\bigoplus_{r\geq0}A_r$ by the following relations, imposed for
every $v\in A_r$ and every braid $b$ preserving the signs:
\[
 b_*v=v,\qquad
 \psi_r^{(0)}(v)=0,\qquad
 \psi_r^{(1)}(v)=v
\]
\cite[Theorem~1.1 and Definition~3.4]{MN}, \cite[Lecture~7]{STOAT}.
In the last relation, $\psi_r^{(1)}(v)$ lies in $A_{r+1}$ and
$v$ lies in $A_r$. The two classes agree in the quotient.
The proof of the two annulus relations compares adding the
annulus with capping an auxiliary unknot. The cap sends the
undotted unknot label to $0$ and the once-dotted label to $1$,
giving $0$ and $v$, respectively, on the right-hand sides
\cite[proof of Theorem~1.1]{MN}.

\subsection{Class-zero calculation for
\texorpdfstring{$\CPb$}{-CP2}}\label{app:ordinary-cable}

For $r\geq1$, the mirror $\overline{L}_r$ is the closure of one
positive full twist on $2r$ strands. The sign of the full twist
refers to the braid. The link orientations are obtained by
reversing $r$ of the $2r$ components of the braid closure. To compute the framed writhe, take the linking number
of $L_r$ with a framed push-off of $L_r$. Before reversing
orientations, every component links every push-off component by
$-1$. If $\varepsilon_j\in\{1,-1\}$ denotes the orientation sign of
component $j$, the signed sum is
\[
w(L_r)
=-\sum_{i,j=1}^{2r}\varepsilon_i\varepsilon_j
=-\bigg(\sum_{i=1}^{2r}\varepsilon_i\bigg)^2
=-(r-r)^2=0.
\]
The corrected comparison with ordinary Khovanov homology
\cite[equation~(6)]{MN}, \cite{MNerr} gives
\[
 A_r^{h,q}\cong\operatorname{Kh}^{h,-q-2r}(\overline{L}_r;\Q).
\]
For the indicated orientations, the full-twist calculation gives
$h\leq0$ and
\[
 \min\{j:\operatorname{Kh}^{0,j}(\overline{L}_r;\Q)\ne0\}=-2r,
 \qquad \dim_{\Q}\operatorname{Kh}^{0,-2r}(\overline{L}_r;\Q)=1
\]
\cite[Section~6.4]{MN}, \cite[Theorems~1 and~3 and equation~(7)]{Stosic}.
Thus $A_r^{0,q}=0$ for $q>0$ and $\dim_{\Q}A_r^{0,0}=1$.
For instance, $\overline{L}_1$ is a Hopf link with the previously described
orientations. In homological degree zero, the two Khovanov
quantum degrees $-2,0$ give the lines $A_1^{0,0}$ and
$A_1^{0,-2}$, respectively. The dotted annulus sends $1\in A_0$
to a generator of $A_1^{0,0}$, and the undotted annulus sends $1$
to a generator of $A_1^{0,-2}$. The quotient identifies the
first generator with the empty filling and sets the second
generator equal to zero \cite[Sections~6.4 and~6.6]{MN}.

In general, the undotted maps into bidegree $(0,0)$ have zero
source because $A_r^{0,2}=0$. The braid maps act trivially on
$A_r^{0,0}$, and the dotted maps
$\psi_r^{(1)}:A_r^{0,0}\to A_{r+1}^{0,0}$ are isomorphisms
\cite[Section~6.6]{MN}. 
Let $u_0=1\in A_0^{0,0}=\Q$. For $r\geq0$, define
$u_{r+1}=\psi_r^{(1)}(u_r)$. Since the once-dotted map
$\psi_r^{(1)}:A_r^{0,0}\to A_{r+1}^{0,0}$ is an isomorphism,
$u_r$ generates $A_r^{0,0}$ for every $r$. The quotient in
bidegree $(0,0)$ and homology class zero is therefore
\[
 \Las^{0,0}(D(-1);0)\cong
 \frac{\displaystyle\bigoplus_{r\geq0}\Q u_r}
      {\displaystyle\operatorname{span}_{\Q}
        \{u_{r+1}-u_r:r\geq0\}}.
\]
Every $u_r$ represents the same class as $u_0$ in the quotient.
The functional $\sum_r c_ru_r\mapsto\sum_r c_r$ vanishes on
every relation and takes $u_0$ to $1$. Thus $[u_0]$ is nonzero.
Since $u_0$ represents the empty filling, the quotient is the
one-dimensional space $\Q e_{D(-1)}$.

For a fixed $r$, the only negative quantum degrees in which
$A_r^{0,q}$ is nonzero are $q=-2,-4,\ldots,-2r$
\cite[Section~6.4]{MN}.
Generators of $A_r^{0,-2k}$
are indexed by choices of $k$ disjoint pairs of oppositely
oriented strands \cite[Section~6.6]{MN}. Up to sign, the undotted
map appends the last pair of strands to a choice of $k-1$
pairs. Braiding among strands of the same orientation can move
any selected pair to the last pair. Thus each generator in
negative quantum degree becomes an undotted image in the
quotient and vanishes.
Attaching a four-handle to $D(-1)$ gives $\CPb$ and preserves the
module \cite[Proposition~2.1]{MN}. Hence
\[
 \Las^{h,*}(\CPb;0)=0\quad(h>0),\qquad
 \Las^{0,*}(\CPb;0)=\Q e_{\CPb},\qquad e_{\CPb}\ne0.
\]
Moreover,
$\dim_{\Q}\bigl(\bigoplus_{h\geq h_0}\Las^{h,*}(\CPb;0)\bigr)<\infty$
for every $h_0\in\Z$ \cite[Proposition~6.16]{RW}.

\subsection{Paired torus filling}\label{app:ordinary-torus}

Let $X_i$ be the $i$th homotopy four-sphere in the sequence
described in Section~\ref{sec: connected sums}. The closed manifold $X_i$ is obtained by
attaching a copy of $T^2\times D^2$ to each of the four boundary
components of the corresponding exterior. Let
$T_i=T^2\times\{0\}$ denote the core torus of the cap attached
to the boundary component indexed by polygon~$0$.

Choose distinct points $p_+,p_-$ in the
interior of the normal disk $D^2$. Let $T_i^+$ be the copy
$T^2\times\{p_+\}$ with the orientation of $T_i$, and let $T_i^-$
be the copy $T^2\times\{p_-\}$ with the opposite orientation.
Use the product normal framing on $T_i^+$ and reverse one
vector of the product framing on $T_i^-$, as in Section~\ref{sec: connected sums}.
The paired torus filling $\mathcal F_i$ has surface
$F_i=T_i^+\sqcup T_i^-$ and no input balls.

To compute the homology class of $F_i$, let $I\subset D^2$ be an
arc oriented from $p_-$ to $p_+$. Taking the product with $T^2$
gives a three-chain with oriented boundary
\[
 \partial(T^2\times I)=T_i^+\sqcup T_i^-=F_i.
\]
Thus $[F_i]=0$ in $H_2(X_i;\Z)$.

There are no input labels, so the homological degree is zero
and the quantum degree is $-\chi(F_i)$. Each torus has Euler
characteristic zero. The tridegree of $\mathcal F_i$ is therefore
\[
 (h,q,\alpha)=(0,-\chi(F_i),[F_i])=(0,0,0).
\]
The paired torus class $[\mathcal F_i]$ and the empty-filling
class $e_{X_i}$ both belong to $V(X_i)$.

The proof of \cite[Theorem~1.1(1)]{O} uses the map from ordinary
fillings to cohomology constructed in \cite[Theorem~1.1(4)]{OG}.
The matching data include identifications along the cuts.
Following these identifications around polygon~$0$ gives a
projective transformation of the initial fiber, called the
\emph{projective holonomy}. Choose a basis at the starting
point, let $G$ be an invertible $2\times2$ matrix representing
this projective transformation, and let
\[
 t=\operatorname{tr}(G)\operatorname{tr}(G^{-1})
   =\frac{\operatorname{tr}(G)^2}{\det G}.
\]
Changing the starting basis conjugates $G$, and changing the
representative multiplies $G$ by a nonzero scalar. Both
operations preserve $t$. In terms of the eigenvalues $\lambda,\mu$ of $G$,
\[
 t=(\lambda+\mu)(\lambda^{-1}+\mu^{-1})=2+\lambda/\mu+\mu/\lambda.
\]
Thus only the ratio of the eigenvalues up to inversion enters
this trace function.
In the proof of \cite[Theorem~1.2]{O}, after extension of
scalars and localization, the filling with $j$ parallel pairs
and the function $t^j$ have the same image under two maps to a
common cohomology group. In particular, the empty filling and
the paired torus filling correspond to $1$ and $t$, respectively.
Corollary~\ref{cor:exotic-definite} uses the announced
closed-module calculation for fillings with any number of
parallel pairs, including the empty filling for zero pairs.

\subsection{Evaluations of punctured four-manifolds}
\label{app:puncture-guide}

Consider Theorem~\ref{thm:unmarked} for $k=1$ and the
one-term lists $I=(i)$ and $J=(j)$ with $i\ne j$.
Thus $X_I=X_i$, $X_J=X_j$ and $-C_1=\CPb$.
Under the closed-module hypothesis of
Corollary~\ref{cor:exotic-definite}, both $V(\CPb\#X_i)$ and
$V(\CPb\#X_j)$ contain infinitely many independent classes.
By Theorem~\ref{definite}, each smoothing is exotic, but
the dimension argument alone leaves open whether the two
smoothings are diffeomorphic to each other.
Suppose that $\CP\#(-X_i)$ and $\CP\#(-X_j)$ are
diffeomorphic. Since both have signature one, reversing
orientations gives an oriented diffeomorphism
\[
 \varphi\colon\CPb\#X_i\longrightarrow\CPb\#X_j.
\]
Blowing down the chosen projective lines would recover
$X_i$ and $X_j$. There is no assumption that $\varphi$
carries one line to the other.

For a closed oriented four-manifold $W$, let $W^\circ$ be the
complement of an open coordinate ball. In the case considered
here, the proof of Theorem~\ref{thm:unmarked} compares
$X_i^\circ$ and $X_j^\circ$. Section~\ref{app:puncture-splitting}
describes a map that transports a class on $X_i^\circ$ to a
class on $X_j^\circ$. The intervening calculations justify
two ways to compute the image after filling $X_j^\circ$ and
reducing at the prime $\ell$ of Section~\ref{sec: connected sums}.
In Section~\ref{app:separation} the trace calculation gives the
nonzero class of the empty filling, while a calculation on the
boundary gives zero.

The gluing theory of \cite{OG} assigns to a compact oriented
four-manifold with prescribed boundary data a bigraded
cochain complex, called the \emph{evaluation} of the
four-manifold with those boundary data. One of the main
features of the theory is that the evaluation of a
four-manifold can be computed by cutting the manifold
into simpler pieces and applying a gluing formula to
the evaluations of the pieces.

A complex $P$ here has a differential
$d:P^{h,q}\to P^{h+1,q}$ with $d^2=0$, and
\[
 H^{h,q}(P)=
 \frac{\ker(d:P^{h,q}\to P^{h+1,q})}
      {\operatorname{im}(d:P^{h-1,q}\to P^{h,q})}.
\]
A map inducing isomorphisms on all these groups is a
\emph{quasi-isomorphism}. 
Every quasi-isomorphism is invertible in the derived category
of complexes. In the gluing formulas, $P\simeq Q$ means that
$P$ and $Q$ are isomorphic in the derived category. In
particular, $H^{h,q}(P)\cong H^{h,q}(Q)$ for every $h$ and $q$.

\smallskip
\noindent\emph{Boundary data and lifts.}
In the gluing theory of \cite{OG}, the boundary data include
a framed oriented link and a choice of \emph{integral lift},
that is, a trivialization of the integral two-cocycle dual
to the link. 
In the present application, the surfaces under consideration
are closed and lie in the interior of $W^\circ$. Thus the
boundary link is empty. The integral two-cocycle dual to
the empty link can be taken to be zero, and we choose the
zero one-cochain on $\partial W^\circ$ as its trivialization.
This choice is called the \emph{constant boundary lift}.

Let $F$ be a closed oriented surface in the interior of
$W^\circ$, and let $\eta_F$ be an integral relative
two-cocycle representing the Poincar\'e dual of $[F]$.
An integral lift of $F$ extending the prescribed boundary
lift amounts to a choice of a relative one-cochain
$\xi\in C^1(W^\circ,\partial W^\circ;\Z)$ satisfying
\[
 d\xi=\eta_F.
\]
Such a cochain exists if and only if
$[\eta_F]=0$ in $H^2(W^\circ,\partial W^\circ;\Z)$ or,
equivalently, $[F]=0$ in $H_2(W^\circ;\Z)$ by
Poincar\'e--Lefschetz duality.

For example, the two tori in Section~\ref{app:ordinary-torus} together
bound $T^2\times[0,1]$. More generally, one lift for several
groups of surfaces requires the sum of their classes to
vanish. A separate lift for each group requires each class
to vanish. On a solid torus the analogous condition for
links is vanishing of the signed winding. Two oppositely
oriented cores have total winding zero, but their individual
windings are $1$ and $-1$.

With the empty boundary link and constant lift, the notation
of Section~\ref{app:puncture-splitting} is
\[
 \underbrace{P(W)}_{\text{evaluation of }W^\circ}
 \ \xrightarrow{\ F_W\ }\
 \underbrace{\Ev(W)}_{\text{evaluation of }W}.
\]
The \emph{filling map} $F_W$ glues back the ball with empty
surface. The empty filling gives a distinguished cycle of
bidegree $(0,0)$, called the \emph{vacuum} and denoted by
$\vac_W$, also on cohomology. The ordinary vector space
$V(W)=\Las^{0,0}(W;0)$ with empty-filling class $e_W$ is
distinct from the closed complex $\Ev(W)$.

\smallskip
\noindent\emph{Changing coefficients.}
The trace calculation takes place in characteristic zero
and the boundary calculation in characteristic $\ell$.
The valuation ring $\OO$ of
Section~\ref{app:hemispheres} has fraction field $K$ of
characteristic zero and residue field
$\kappa=\OO/\mathfrak m_{\OO}$ of characteristic $\ell$,
where $\mathfrak m_{\OO}$ is the maximal ideal.
The elementary model is $\Z_{(\ell)}\subset\Q$, consisting of
fractions with denominator prime to $\ell$. Such fractions
can also be reduced modulo $\ell$.

Let $P$ be a cochain complex of $R$-modules, and let
$S$ be an $R$-algebra. The \emph{derived tensor product}
$P\Lot_R S$ computes the change of coefficients from
$R$ to $S$.
For a bounded complex of free $R$-modules one tensors each
term with $S$ and uses the induced differentials. In general
one first replaces the complex by a suitable resolution.
For $R=\OO$ the choices $S=K,\kappa$ give the \emph{generic
fiber} and the \emph{residue fiber}, respectively.
For instance, the two-term free complex
\[
 \Z\xrightarrow{\ \ell\ }\Z\qquad (h=-1,0)
\]
has zero cohomology in degree $-1$. After tensoring with
$\Z/\ell$ the differential vanishes and degree $-1$ contributes
a copy of $\Z/\ell$. Thus a vanishing needed after reduction
requires a check. This is the reason for the freeness assertion
in Lemma~\ref{lem:gap}.

\subsection{Insertion, projection and the boundary action}
\label{app:projection-guide}

Section~\ref{app:ordinary-sums} used a functional taking the
empty filling to $1$. For the punctured projective plane
$(\CPb)^\circ$, the corresponding construction starts with
the vacuum map $R\to P(\CPb)$, $1\mapsto\vac_{\CPb}$.
A \emph{normalized projection} is a map
$\pi_{\CPb}\colon P(\CPb)\to R$ of bidegree zero whose
composite with the vacuum map is the identity.
Using the punctured connected-sum formula of
Lemma~\ref{lem:projective-split}, the resulting map
$\Phi\colon P(X_i)\to P(X_j)$ has the following effect
on classes over a field.
\[
 w\longmapsto \vac_{\CPb}\otimes w
 \longmapsto \varphi_*(\vac_{\CPb}\otimes w)
 \longmapsto (\pi_{\CPb}\otimes1)\varphi_*(\vac_{\CPb}\otimes w)=\Phi(w).
\]
Here $\varphi_*$ includes the choice of corresponding coordinate
balls. Only the middle map comes from $\varphi$. The argument
requires no inverse for $\Phi$.

To see what $\pi_{\CPb}$ must preserve, consider the boundary
$S^3$ of $W^\circ$. Gluing a collar to $W^\circ$ preserves
its diffeomorphism type. Operations from the lifted empty
link to itself in the collar therefore act on $P(W)$.
Composition gives the endomorphism algebra $B$ of
Section~\ref{app:puncture-splitting}. Write $P(W)_R$ for the
evaluation of $W^\circ$ with coefficients in $R$, empty
boundary link and constant boundary lift. Over $\kappa$
the distinguished boundary class $b$ of \cite[Section~6]{OG}
acts on the right by
\[
 H^{h,q}(P(W)_\kappa)\longrightarrow H^{h-1,q-2}(P(W)_\kappa),
 \qquad w\longmapsto wb.
\]
The condition $wb=0$ means that the result represents zero
in cohomology. The importance of this condition comes from
what happens on filling the puncture, as explained in
Section~\ref{app:last-guide}.

When specifying the coefficient ring $R$, we write
$\pi_{\CPb,R}\colon P(\CPb)_R\to R$ for the normalized
projection. For $R=\OO,K,\kappa$, Proposition~\ref{prop:onecolor}
gives
\[
 H^{h,*}(P(\CPb)_R)=0\quad(h>0\ \text{or}\ h=-1),\qquad
 H^{0,*}(P(\CPb)_R)=R\vac_{\CPb}.
\]
Each assertion has a separate use. Since positive cohomology
vanishes, one can truncate the complex by retaining the cycles
in degree zero, all lower terms and no higher terms. The
inclusion of this truncation is a quasi-isomorphism. Passing
from the cycles to their classes and sending $\vac_{\CPb}$ to
$1$ gives $\pi_{\CPb,R}$. Over $\kappa$ the gap at $-1$ gives
$\vac_{\CPb}b=0$. Also $\pi_{\CPb,\kappa}(cb)=0$ for every
$c\in H^{*,*}(P(\CPb)_\kappa)$, since
a product $cb$ of degree zero would require $h(c)=1$.

For homogeneous classes $c\in H^{*,*}(P(\CPb)_\kappa)$
and $y\in H^{*,*}(P(X_j)_\kappa)$, the action in
Lemma~\ref{lem:projective-split} is
\[
 (c\otimes y)b=(-1)^{h(y)}cb\otimes y+c\otimes yb .
\]
The sign arises because $b$ has odd homological degree and
passes across $y$ to act on $c$. The same formula holds
with $X_i$ in place of $X_j$. If $w\in H^{*,*}(P(X_i)_\kappa)$
satisfies $wb=0$, then $(\vac_{\CPb}\otimes w)b=0$ since both
terms vanish. Since $\varphi_*$ respects the boundary action,
$\varphi_*(\vac_{\CPb}\otimes w)b=0$.
Applying $\pi_{\CPb,\kappa}\otimes1$ to this equality kills
the terms in which $b$ acts on the first factor. The remaining terms
give $\Phi(w)b=0$. This explains the two requirements in
\eqref{eq:two-boundary-tests} in Section~\ref{app:puncture-splitting}. 
For $-C_k=\#^k\CPb$, the same calculation uses
$\pi_{-C_k}=(\pi_{\CPb})^{\otimes k}$ under the equivalence
$P(-C_k)\simeq P(\CPb)^{\otimes k}$.

\subsection{Gluing the two balls and the matching annuli}
\label{app:annulus-guide}

To compute $P(\CPb)$, identify $(\CPb)^\circ$ with the
disk bundle $D(-1)$. Over each hemisphere of the base $S^2$
the disk bundle is a four-ball. The two
balls meet in the solid torus $U=S^1\times D^2$ over the
equator. A link in $U$ has \emph{winding number} equal to
its signed intersection with a meridian disk
$\{*\}\times D^2$. The lift requires winding zero. In particular,
among parallel cores there must be $m$ with each orientation.
Let $U_m$ be the resulting $2m$ cores ordered alternately,
and let $e=U_0$.

\smallskip
\noindent\emph{Gluing over a category.}
The category $\cat$ of Section~\ref{app:hemispheres}
has objects $U_m$ and complexes $\cat(U_m,U_n)$ of
morphisms from $U_m$ to $U_n$. Stacking operations gives
composition. The two balls with boundary link $U_m$ give
complexes $N(U_m)$ and $T(U_m)$, respectively.
A morphism $a:U_m\to U_n$ acts in opposite directions on
the two sides. For a degree-zero operation the gluing relation is
\[
 N(a)x\otimes y\ \sim\ x\otimes T(a)y,\qquad
 x\in N(U_n),\quad y\in T(U_m).
\]
The operation can be performed on either side of the cut.

The ordinary tensor product imposes these gluing relations
with grading signs on the sum of the $N(U_m)\otimes T(U_m)$.
The \emph{bar complex} computing $N\Lot_{\cat}T$ also includes
strings of composable morphisms between the two factors.
For a string of length one the differential includes the
difference of the two sides above. For longer strings it
also composes adjacent morphisms. A string of length $s$
lowers the sum of the homological degrees by $s$.

\smallskip
\noindent\emph{Closing a matching.}
Cut the solid torus along a meridian disk. A \emph{planar
matching} pairs the $2m$ ends by disjoint arcs in a disk.
Each arc joins opposite signs in the alternating list.
Carrying an arc around $S^1$ gives an annulus with the
corresponding two cores as boundary. A dot on the arc gives
a dot on the annulus.

The \emph{arc algebra} $H^m$ is the direct sum of the morphism
spaces between planar matchings \cite{BHPW,KhArc}. Multiplication
is composition for composable morphisms and zero otherwise.
Here $m$ counts pairs of ends. Moving the cut around a closed
composite interchanges the order of the factors. In degree
zero this gives the
\emph{cocenter}, or zeroth Hochschild homology,
\[
 \HH_0(H^m)=H^m/[H^m,H^m],\qquad
 [H^m,H^m]=\operatorname{span}\{ab-ba:a,b\in H^m\}.
\]
In this quotient $ab$ and $ba$ have the same class.
The image of an endomorphism in the quotient is called its
trace. This trace takes values in a module, whereas the
matrix trace in Section~\ref{app:ordinary-torus} is a scalar.
Section~\ref{app:hemispheres} identifies this quotient with
$H^{0,*}\cat(e,U_m)$. The map $\eta_m$ of \eqref{eq:two-caps} in Section~\ref{app:hemispheres}
applies such a closed operation to the empty filling of the
second ball.

The case $m=1$ illustrates the relationship between the
ordinary cable calculation in Section~\ref{app:ordinary-cable}
and the calculation of the map $\eta_m$ in
Section~\ref{app:matching}. The Hopf link occurring in this
case also appears in the initial step of the induction in
Lemma~\ref{lem:gap}.

For $m=1$ there is a single matching. Write $X$ for the
dot in the circle algebra during this calculation. The identity
and dotted identity give the basis $1,X$ of the commutative algebra
$R[X]/(X^2)$, so both survive in the cocenter. 
To see how the Hopf link arises, choose distinct points
$p_+,p_-\in\operatorname{int}D^2$. In the product coordinates
of the first four-ball, the two cores
$S^1\times\{p_+\}$ and $S^1\times\{p_-\}$ are zero-framed
parallel copies of the unknot and hence form an unlink.
Since the disk bundle has Euler number $-1$, the transition
function along the equator introduces one negative full
twist in the fiber disk. More explicitly, in the coordinates
of Section~\ref{app:hemispheres}, the fiber coordinates
satisfy $u_T=t^{-1}u_N$. Thus, as $t=e^{i\theta}$ traverses
the equator, the two points in the fiber disk of the second
ball are $e^{-i\theta}p_+$ and $e^{-i\theta}p_-$. The two
cores therefore form the closure of the braid
$\sigma_1^{-2}$, which is the Hopf link underlying the
framed cable $L_1$.

The following table compares the two gradings of the annulus
classes in homological degree zero over $\Q$.
\[
\begin{array}{c|c|c|c}
 \text{matching class} & \text{image under }\eta_1
     & q\text{ in }H^{0,*}T(U_1) & q\text{ in }A_1\\ \hline
 1 & \text{undotted annulus} & 0 & -2\\
 X & \text{dotted annulus} & 2 & 0
\end{array}
\]
Attaching the two disks from the first ball subtracts two
from both degrees. The ordinary quotient of
Section~\ref{app:ordinary-cable} kills the first class and
identifies the second with the empty filling. The map
$\eta_1$ is computed before attaching the disks and needs
both classes.

For larger $m$, Lemma~\ref{lem:annuli} uses the Lee deformation
to prove that the annulus classes span. Replacing $X^2=0$
by $X^2=1$ gives two elements $e_\pm=(1\pm X)/2$ satisfying
$e_\pm^2=e_\pm$, $e_+e_-=0$ and $e_++e_-=1$.
These are complementary \emph{idempotents}. They separate
the two choices of orientation in the Lee calculation.
The deformed complex has a filtration, an increasing sequence
of subcomplexes indexed by the reversed quantum degree.
Passing to the successive quotients recovers the ordinary
complex. The count in the lemma checks that the independent
vectors occur at the required filtration levels.

\smallskip
\noindent\emph{From the annuli to the projection.}
The operations out of $e$ form the module $\cat(e,-)$.
Applying them to the vacuum gives a map $\cat(e,-)\to T$
whose degree-zero cohomology maps are the $\eta_m$.
The \emph{mapping cone} of a map of complexes $A\to B$
has terms $B^h\oplus A^{h+1}$ and fits into the exact sequence
\[
 H^h(A)\longrightarrow H^h(B)\longrightarrow
 H^h(\operatorname{Cone})\longrightarrow H^{h+1}(A)
 \longrightarrow H^{h+1}(B).
\]
For the map $\cat(e,U_m)\to T(U_m)$ induced by the vacuum,
both complexes have zero positive cohomology. At $h=-1$,
Lemma~\ref{lem:gap} gives the initial zero in
\[
 0\longrightarrow H^{-1,*}(\operatorname{Cone})
 \longrightarrow H^{0,*}\cat(e,U_m)
 \xrightarrow{\ \eta_m\ } H^{0,*}T(U_m).
\]
Since $\eta_m$ is injective, $H^{-1,*}(\operatorname{Cone})=0$.
Since $\eta_m$ is surjective and
$H^{1,*}\cat(e,U_m)=0$, exactness also gives
$H^{0,*}(\operatorname{Cone})=0$.
Thus the cohomology of the cone lies in $h\leq-2$.

In the first ball $U_m$ is an unlink, so $N(U_m)$ has
cohomology only in $h=0$. Since the morphism complexes
have no positive cohomology, the bar calculation preserves
the bound $-2$ upon gluing to $N$.
Moreover $N\Lot_{\cat}\cat(e,-)\simeq N(e)=R$. This is the
derived Yoneda formula. On ordinary tensors it sends
$x\otimes a$ to $N(a)x$ for $a:e\to U_m$, with inverse
$y\mapsto y\otimes\operatorname{id}_e$. Thus after gluing,
the map with cone in degrees at most $-2$ is precisely
the vacuum map $R\to P(\CPb)_R$. Its exact sequence gives the degree-zero
line and the gap at $-1$ used in Section~\ref{app:projection-guide}.

\subsection{Trace functions and two ways of varying the colors}
\label{app:color-guide}

Recall the normalized projection
$\pi_{\CPb}\colon P(\CPb)\to R$ of Section~\ref{app:projection-guide}.
In the construction of $\Phi\colon P(X_i)\to P(X_j)$, the map
$\pi_{\CPb}\otimes1$ removes the factor $P(\CPb)$.
To apply the separation argument of \cite[Section~5]{M},
we must also construct versions of $\pi_{\CPb}$ compatible
with the collision and separation of colors. We explain
these two operations and their effect on the trace
classes below.

Following the direction of $\Phi$, we call $X_i$ the
\emph{donor} and $X_j$ the \emph{recipient}.
A knot bar of $X_i$ with
parameter $p$ contributes the finite set
\[
 \{4\}\ \cup\
 \{2+\zeta_p^s+\zeta_p^{-s}:1\le s\le (p-1)/2\},
\]
where $\zeta_p$ is a primitive $p$th root of unity.
The form of these numbers follows from the trace calculation
in Section~\ref{app:ordinary-torus} with eigenvalue ratio $1$
or $\zeta_p^s$. The allowed ratios for the knot bars are
part of the input from \cite{O,M}. The value $4$ is called
\emph{inactive}. The two knot bars of $X_i$ give a product
$\mathcal D$ of two such sets, with all-inactive point
$a_0=(4,4)$.

For $a\in\mathcal D$, the \emph{indicator} $1_a$ is the
function equal to $1$ at $a$ and zero elsewhere. Every
function $f$ on $\mathcal D$ is a sum $\sum_a f(a)1_a$.
Input~I of \cite[Section~5.1]{M} associates a trace class
$w(f)$ to $f$, with coefficients extended to an algebraic closure $K^{\mathrm{alg}}$
as needed. In particular,
\[
 w(1)=\sum_{a\in\mathcal D}w(1_a)=\vac_{X_i}.
\]
The proof uses the single term $w(1_{a_0})$, integral by
input~III of \cite[Section~5.1]{M}.

In the $\mathfrak{gl}_2$ theory, blue strands carry the
fundamental representation and red strands carry the
determinant representation. The construction of
\cite[Section~3]{OG} uses disks whose boundary endpoints
are all blue. Red edges may occur in the interior of
these disks.

Let $\mathcal I$ be a finite set of additional labels, called
\emph{colors}, and associate to each color $c\in\mathcal I$
a parameter $z_c$, called its \emph{weight}. Each blue
strand is assigned a color $c$ and carries the
corresponding weight $z_c$. No independent weights
are assigned to red edges.

To study the simultaneous insertion of two functions
$f,g$ on $\mathcal D$, take $\mathcal I=\{1,2\}$ and use
color $1$ for the insertion of $f$ and color $2$ for the
insertion of $g$. Denote the
resulting class by $w(f,g)$. We consider two ways of
varying the weights $z_1,z_2$. Bringing the weights together
gives the class $w(fg)$ associated with the pointwise
product of the two functions, whereas separating the weights
gives the tensor product $w(f)\otimes w(g)$.

\smallskip
\noindent\emph{Collision.}
Bringing the two weights together gives $w(fg)$, where
$(fg)(a)=f(a)g(a)$. For example, $1_a1_{a'}=0$ for
$a\ne a'$. 
After inverting $z_1-z_2$, the coefficient ring contains
the fraction $1/(z_1-z_2)$. Consequently, the substitution
$z_1=z_2$ cannot be defined on the entire localized ring,
since the denominator of this fraction would vanish.
Section~\ref{app:affine} constructs the projection
$\rho_{\mathcal I}\colon P(\CPb)_{\mathcal I,*}\to S_{\mathcal I}$
over $S_{\mathcal I}=K[z_1,z_2]$ before localization.
The subscript $*$ indicates a common lift for both colors.

\smallskip
\noindent\emph{Separation.}
To describe the separation of the two weights, introduce
an indeterminate $r$ of bidegree $(-2,2)$ and let $A=K[r]$.
Choose distinct slopes $\alpha_1,\alpha_2\in K$, extending
$K$ if necessary. After inverting $r$, consider the
one-parameter family of weights
\[
 (z_1,z_2)=r^{-1}(\alpha_1,\alpha_2),
\]
called a \emph{separated ray}. The slopes $\alpha_1,\alpha_2$
are held fixed while $r$ varies. Since
\[
 (z_1-z_2)^{-1}=\frac{r}{\alpha_1-\alpha_2},
\]
the reciprocal of the difference of the two weights
extends to $r=0$ and vanishes there.

To study what happens at $r=0$, we use a complex of
$A$-modules, called the \emph{lattice}, in which each
color has its own integral lift. For the punctured projective
plane, Section~\ref{app:ray} denotes this lattice by
$P(\CPb)_{\mathrm{lat}}$.
After extending coefficients from $A$ to $K[r,r^{-1}]$,
the lattice is quasi-isomorphic to the evaluation with
weights $z_1=\alpha_1/r$ and $z_2=\alpha_2/r$.

The advantage of working over $A$ is that we can
specialize the lattice at $r=0$, even though the
individual weights may be undefined there. The resulting
complex, called the \emph{fiber at $r=0$}, is obtained
by taking the derived tensor product of the lattice
with $A/(r)\cong K$. In this fiber the two colors are
independent. For the donor $X_i$, the class $w(f,g)$
specializes to $w(f)\otimes w(g)$.

For example, the function $1_a\otimes1_{a'}$ on
$\mathcal D^2$ is the indicator function of the point
$(a,a')$, even when $a\ne a'$. Restricting this function
to the diagonal of $\mathcal D^2$ gives the pointwise
product $1_a1_{a'}$, which vanishes when $a\ne a'$.

\smallskip
\noindent\emph{Why the projection extends.}
The derived mapping complex $\Rh_S(P,Q)$ has as its
$H^{0,0}$ the maps $P\to Q$ of bidegree zero in the derived
category. To lift a map through a quotient, apply $\Rh_S(P,-)$
to the exact sequence of the quotient. For maps into the
kernel, degree one contains the obstruction to lifting and
degree zero measures the ambiguity.

For the affine projection $\rho_{\mathcal I}$ each weight
has homological degree $2$. Terms of order $a\geq1$ in the
weights therefore have degree $2a$. The fiber $P(\CPb)_K$
at the origin has cohomology in
$h\leq0$, so neither degree zero nor degree one can contribute
to the lifting problem for these terms
(Lemma~\ref{lem:positive}). On the ray $r$ has degree $-2$.
The possible poles $r^{-j}$, $j\geq1$, again have degree
at least two. The bound on $P(\CPb)_{\mathrm{lat}}$ in
Proposition~\ref{prop:lattice} rules out a polar part of the
projection (Lemma~\ref{lem:ray}).

Finally, a change in weight changes the complex in which
a class lies. To differentiate a class, first transport the
class at $z_i+t_i$ back to the complex at $z_i$, then take
the coefficient of $t_i$ modulo $t_i^2$. This is the
\emph{covariant derivative} $\nabla_i$. An affine class is
\emph{horizontal} if it is invariant under simultaneous
translation of the weights and all its $\nabla_i$ vanish.
On the ray the operator $\partial$ compares simultaneous
first-order transport with uniform translation. A horizontal
lattice lift is killed by $\partial$. Commutation with these
comparisons allows the profile results of \cite{O} to be used
after projection.

\needspace{12\baselineskip}
\subsection{Profiles and the last filling}\label{app:last-guide}

Let $z$ be the image of the integral class $w(1_{a_0})$
under the composition over $\OO$
\begin{equation}\label{eq:composite}
 P(X_i)\xrightarrow{\ \Phi\ }P(X_j)
       \xrightarrow{\ F_{X_j}\ }\Ev(X_j)
       \longrightarrow W_{\OO},
\end{equation}
where $W_{\OO}$ is the final integral recipient complex
for $X_j$ and the last arrow is the final evaluation of
Section~\ref{app:separation}.
To rule out the assumed diffeomorphism
\[
 \varphi\colon\CPb\#X_i\longrightarrow\CPb\#X_j,
 \qquad i\ne j,
\]
of Section~\ref{app:puncture-guide}, we shall compute
the reduction of $z$ in $H^{0,0}(W_\kappa)$ in two
different ways. The first calculation gives the nonzero
vacuum, while the second gives zero.

\smallskip
\noindent\emph{The two profile coordinates.}
Each point of $\mathcal D$ records a pair of trace values,
one for each of the two knot bars of the donor $X_i$.
The cable bar of the recipient $X_j$ gives two choices.
We label these choices by $+1$ and $-1$ and let
$\Omega=\{+1,-1\}$.

In the final evaluation of $X_j$, each horizontal class
of bidegree $(0,0)$ determines a function on $\Omega$,
called its \emph{profile}. We represent this function
by an ordered pair consisting of its values at $+1$
and $-1$, respectively. For example, the profile of
the vacuum is the constant function $1$, represented
by the pair $(1,1)$.

Let $f$ be a function on $\mathcal D$ with values in
$K^{\mathrm{alg}}$. After extending coefficients to
$K^{\mathrm{alg}}$, apply the composite above to the trace
class $w(f)$. The resulting class has a profile on
$\Omega$. Fix $\omega\in\Omega$ and, following
Section~\ref{app:separation}, denote the value of this
profile at $\omega$ by $M_1(f;0)$.
The subscript $1$ in $M_1(f;0)$ indicates that only
one color is used. The zero refers to an additional
grading, called the \emph{charge}, which we now describe.

At each of the specified cuts, the two holonomy eigenvalues
are the roots of a quadratic polynomial. Choosing a square
root of its discriminant determines an ordering of the two
eigenvalues. The intermediate evaluation obtained by making
these choices is called the \emph{rooted evaluation}.
The choices of square roots are independent of the
cable-bar choices recorded by $\Omega$.

In the rooted evaluation, the space of classes decomposes
as a direct sum indexed by elements of a finitely generated
abelian group $\Gamma$ for each color. With $n$ colors,
each summand is therefore indexed by a tuple
\[
 (c_1,\ldots,c_n)\in\Gamma^n,
\]
where $c_i$ is called the \emph{charge} in color $i$.
When two colors collide, their charges add. In particular,
two colors with charges $c$ and $-c$ give a single color
of charge zero.

To compute $M_1(f;0)$, consider the image of $w(f)$
in the rooted evaluation after applying $\Phi$ and
$F_{X_j}$. Decompose this image according to
charge and retain only the component of charge zero.
Average over the auxiliary choices of square roots
and evaluate the resulting profile at the fixed point
$\omega\in\Omega$.

To keep track of the charges algebraically, choose a
group homomorphism
\[
 t_i:\Gamma\longrightarrow (K^{\mathrm{alg}})^\times
\]
for each color $i$. We use the notation
$t_i^{c_i}=t_i(c_i)$. Since $t_i$ is a homomorphism,
\[
 t_i^{c+c'}=t_i^c t_i^{c'},\qquad t_i^0=1.
\]
Thus addition of charges corresponds to multiplication
of the associated factors.

In two colors there are two distinct ways to obtain charge
zero. Keeping charge zero in each color before collision
selects only $(0,0)$. The independent-color formula gives
the product of the two profile coordinates. Keeping charge
zero after collision selects all pairs $(c,-c)$ and gives
the coordinate for $fg$. In the notation of
Section~\ref{app:separation} these statements read
\[
 \begin{aligned}
 M_2(f,g;0,0)&=M_1(f;0)M_1(g;0),\\
 \sum_{c\in\Gamma}M_2(f,g;c,-c)&=M_1(fg;0).
 \end{aligned}
\]
For $f=g=1_a$, the second expression is $M_1(1_a;0)$ and
the first is its square. The terms with $c\ne0$ account for
the difference.

\smallskip
\noindent\emph{Reduction of the profile.}
The finite multiplicities lemma of \cite[Section~5.2]{M}
uses the identities for varying numbers of colors.
For one recipient the subgroup of elements of finite order
in $\Gamma$ has order $32$. At each sign the lemma gives
integers $m_a\geq0$, possibly depending on the sign, with
\[
 M_1(f;0)=\frac1{32}\sum_{a\in\mathcal D}m_a f(a),
 \qquad \sum_{a\in\mathcal D}m_a=32 .
\]
The orbit $\operatorname{Orb}(a)$ consists of the conjugates
of $a$ over $K$. Since the composition (\ref{eq:composite}) is defined over $K$,
conjugation preserves the integers $m_a$. Each $a\ne a_0$
has an active coordinate, so its orbit has size divisible
by $\ell$ by the prime choices and disjointness of the indices.
Summing over one representative per such orbit gives
\[
 32-m_{a_0}
 =\sum_{\text{orbits other than }\{a_0\}}
       |\operatorname{Orb}(a)|\,m_a
 \equiv0\pmod\ell .
\]
The preceding argument applies separately to each
$\omega\in\Omega$. Let $m_{a_0}^+$ and $m_{a_0}^-$
denote the multiplicities corresponding to the two
signs. Taking $f=1_{a_0}$, we obtain the two profile
coordinates of $z$,
\[
 \lambda_+=\frac{m_{a_0}^+}{32},\qquad
 \lambda_-=\frac{m_{a_0}^-}{32}.
\]
Since $m_{a_0}^\pm\equiv32\pmod\ell$ and $\ell$ is odd,
the denominator $32$ is invertible modulo $\ell$.
Hence both $\lambda_+$ and $\lambda_-$ reduce to $1$
in the residue field $\kappa$. 
Recall that $z$ is the image of $w(1_{a_0})$ under
the composition (\ref{eq:composite}).
The profile of $z$ therefore reduces to $(1,1)$,
which is the profile of the vacuum.

To pass from the two values to the class, let
$v(\omega)=\omega$. The function with values $\lambda_+$
and $\lambda_-$ is
\[
 \frac{\lambda_++\lambda_-}{2}\,1+
 \frac{\lambda_+-\lambda_-}{2}\,v .
\]
The functions $1,v$ have integral representatives, the first
being the vacuum. Section~\ref{app:separation} uses injectivity
on horizontal classes over $K$ and torsion-freeness over
$\OO$ to obtain the same equality for $z$ in cohomology.
The two coefficients reduce to $1$ and $0$, respectively.
Hence $z$ reduces to the nonzero vacuum.

\smallskip
\noindent\emph{Reduction before filling.}
Input~III of \cite[Section~5.1]{M} gives
$w(1_{a_0})b=0$ over $\kappa$. By
Section~\ref{app:projection-guide} the image
$y=\Phi(w(1_{a_0}))\in H^{0,0}(P(X_j)_\kappa)$ satisfies
$yb=0$. The filling result
\cite[Proposition~6.8]{OG} now gives
\[
 F_{X_j}(y)=\beta x,\qquad
 (h(\beta),q(\beta))=(2,2).
\]
The operator $\beta$ raises $\delta=h+q$ by four.
Since $y$ has bidegree $(0,0)$ and filling preserves
bidegree, $\delta(x)=0-(2+2)=-4$. The final evaluation over
$\kappa$ vanishes in negative $\delta$ and commutes with
$\beta$ by \cite[Theorem~15.2(4)]{O}. Consequently the
reduction of $z$ is zero, contradicting the first calculation.

For $J=(j_1,\ldots,j_r)$ with $r\geq1$, the recipient is
$X_J=X_{j_1}\#\cdots\#X_{j_r}$. The profile has $2^r$
coordinates and the denominator is $32^r$. After filling
and evaluating the first $r-1$ factors over $\kappa$,
each class $y_a\in H^{*,*}(P(X_{j_r})_\kappa)$ in the
decomposition of Section~\ref{app:separation} satisfies
$y_a b=0$ and $\delta(y_a)\leq0$. The same argument gives
$F_{X_{j_r}}(y_a)=\beta x_a$ with
$\delta(x_a)=\delta(y_a)-4<0$.

\needspace{12\baselineskip}

\section{The signed skein lasagna calculation for
Corollary~\ref{cor:paired-tori}}\label{app:signed}

The proof of Corollary~\ref{cor:paired-tori} requires a nonzero
empty class in $\mathcal L(\CPb)$ and the exact coefficient $4$
for two disjoint framed tori. We use the geometry of
Sections~\ref{app:fillings}--\ref{app:ordinary-cable} with the
signed operations of \cite{OL}. The proof is independent of
Sections~\ref{app:puncture-guide}--\ref{app:last-guide} and
Appendix~\ref{app:unmarked}.

\subsection{Signed fillings and connected sums}\label{app:lean}

We orient the capped manifold $\Sigma$ of \cite{OL} as in
\emph{MarkedPair}, lines~\leanlines{ExoticSphere/MarkedPair}{19}{25}.
For the homeomorphism with $S^4$ see \emph{Recognition},
lines~\leanlines{ExoticSphere/Recognition}{120}{122}.
The pair $\mathcal F$ consists of copies of the marked torus
at two distinct points of the normal disk. Their normal frames
induce opposite orientations. The class $[\mathcal F]$ is
denoted by \texttt{marked} in \emph{ClosedSkein}
\cite[\emph{MarkedPair}, lines~\leanlines{ExoticSphere/MarkedPair}{33}{67},
and \emph{ClosedSkein}, lines~\leanlines{ExoticSphere/ClosedSkein}{22}{31}]{OL}.

For an oriented smooth four-manifold $W$ let $\mathcal L(W)$
be the complex vector space generated by fillings with compact
support in the interior of $W$. As in Section~\ref{app:fillings},
the surface may have boundary on input balls. Here the input
balls are parametrized and ordered. We impose linearity in
each label, ambient isotopy, reparametrization of the balls
with the corresponding maps on labels, and substitution using
the signed ball operations of \cite{OL}. Interchanging adjacent
labels of homological degrees $h_1,h_2$ introduces the sign
$(-1)^{h_1h_2}$ \cite[\emph{LasagnaModule},
lines~\leanlines{Skein/LasagnaModule}{49}{146}]{OL}.
For a surface $F$ with homogeneous labels $v_i$ the degrees are
\[
 h=\sum_i h(v_i),\qquad q=\sum_i q(v_i)-\chi(F),\qquad
 \alpha=\Bigl[F+\sum_i C_i\Bigr]\in H_2(W;\Z),
\]
where $C_i$ caps the input link in the $i$th ball.
A ball operation for a surface $S$ has bidegree $(0,-\chi(S))$
\cite[\emph{EulerShift}, lines~\leanlines{Skein/EulerShift}{79}{84},
and \emph{EvaluationTransport},
lines~\leanlines{Skein/EvaluationTransport}{352}{353}]{OL}.
Thus the argument of Section~\ref{app:ordinary-gradings} gives
a well-defined summand $\mathcal L^{h,q}(W;\alpha)$.
An orientation-preserving diffeomorphism transports the framed
surface and the ball parametrizations. The input links and labels
in these coordinates are unchanged, so the map respects the
relations and preserves the empty class $e_W^{\mathrm s}$.

\begin{applemma}\label{lem:signed-sum}
For closed connected oriented smooth four-manifolds $W_1,W_2$,
disjoint union gives an isomorphism
\[
 \Psi^{\mathrm s}:\mathcal L(W_1)\otimes_{\mathbb C}\mathcal L(W_2)
       \longrightarrow\mathcal L(W_1\#W_2).
\]
If $e_{W_1}^{\mathrm s}\ne0$, the map
$v\mapsto\Psi^{\mathrm s}(e_{W_1}^{\mathrm s}\otimes v)$
is injective and sends $e_{W_2}^{\mathrm s}$ to
$e_{W_1\#W_2}^{\mathrm s}$.
\end{applemma}

\begin{proof}
We explain why the cutting argument of \cite[Section~7]{MN}
applies to these operations. See also
\cite[Propositions~2.3.1--2.3.2 and Lemma~2.3.7]{RenThesis}.
The signed ball operations respect isotopy, reparametrization,
permutation with the indicated signs, and substitution.
A product cylinder acts by the identity
\cite[\emph{DiskReading}, lines~\leanlines{Skein/DiskReading}{316}{323},
and \emph{EvaluationTransport},
lines~\leanlines{Skein/EvaluationTransport}{294}{300}]{OL}.
For a split link the operation placing the two links in disjoint
balls gives the graded tensor product isomorphism
\cite[\emph{Kunneth}, lines~\leanlines{Skein/BallOperations/Kunneth}{395}{416}
and~\leanlines{Skein/BallOperations/Kunneth}{466}{484},
and \emph{EvaluationTransport},
lines~\leanlines{Skein/EvaluationTransport}{559}{628}]{OL}.

Deleting an open coordinate ball does not change the module.
For surjectivity consider a single filling, and for injectivity
the finitely many relations witnessing equality of two fillings
supported outside the closed ball. Shrink input balls, extending
surfaces by radial collars, and shrink each substitution ball
with its contents. The surfaces, the collars extended to the
centers and their traces during isotopies have dimension at most
three. Choose a point in the deleted ball outside these sets and
the paths of the centers. After sufficient shrinking all data
avoid a neighborhood of this point. An isotopy expands a small
ball there to the prescribed ball while fixing the two exterior
fillings in the injectivity argument.

The boundary connected sum of the punctured summands is a
punctured $W_1\#W_2$. In the neck $B^3\times[-1,1]$ choose a
level transverse to the surface and disjoint from the shrunken
input balls. By compactness a smaller ball in $\operatorname{int}B^3$
contains the projection of the support in the neck. Its product
with a short interval about the level, with corners rounded,
is an interior four-ball. Evaluate it to obtain a label for
$K\sqcup\overline K$ as in Section~\ref{app:ordinary-sums}.

Order the inputs by side, retaining their order on each side.
Each pair $i,j$ whose order changes contributes
$(-1)^{h(v_i)h(v_j)}$. Apply the inverse split isomorphism to
the new label and expand the result in homogeneous simple
tensors. For each tensor append the first label to the list on
the left and prepend the second to the list on the right.
Linearity gives independence of the expansion.

For two levels, order the inputs from left to right in three
groups and evaluate the region between the levels with its
inputs. Cutting first at either end and evaluating the remainder
with the adjacent new label gives this same evaluation by
substitution. The split map is injective, so both cuts give
the same tensor. The signs agree because a group of inputs has
homological degree equal to the sum of their degrees.

A fixed level remains admissible for a short time during an
isotopy. Substitution absorbs the cylinders traced by the moving
end links, so independence of the level gives isotopy invariance.
For substitution shrink the outer ball with its contents to
one side. The other relations follow from the evaluation laws.
An empty cut gives the tensor of the empty-link units. Thus
cutting inverts disjoint union, and substituting the split label
recovers the filling. For injectivity with $e_{W_1}^{\mathrm s}$
fixed, apply a linear functional taking $e_{W_1}^{\mathrm s}$
to $1$ on the first factor as in Section~\ref{app:ordinary-sums}.
\end{proof}

\subsection{The Lee filtration and the signed maps}
\label{app:signed-lee}

We fix generators using Lee cohomology to determine the signs
of the maps on one-dimensional label spaces.

\smallskip
\noindent\emph{The filtration.}
For a framed oriented link $K$, let $C(K)$ be the Lee complex
over $\mathbb C$ in the convention of \cite{OL}. In the cube of
Section~\ref{app:ordinary-gradings}, replace $X^2=0$ by $X^2=1$.
The additional terms in the differential lower the quantum degree.
Thus the terms of quantum degree at most $d$ form a subcomplex
$F_d C(K)$. Write
\[
 \operatorname{gr}_q C(K)=F_q C(K)/F_{q-1}C(K),\qquad
 H^{h,q}(K)=H^h(\operatorname{gr}_q C(K)).
\]
The differential on the associated graded complex is the
Khovanov differential
\cite[\emph{LeeDeformation},
lines~\leanlines{Skein/Khovanov/LeeDeformation}{338}{386}]{OL}.
A nonzero class in $H^0(C(K))$ has filtration degree $d$ if
$d$ is the least index for which it lies in
$F_d H^0(C(K))=\operatorname{im}(H^0(F_d C(K))\to H^0(C(K)))$.

\smallskip
\noindent\emph{Coordinates on the label spaces.}
For a framed cobordism $S:K\to K'$, let $C(S)$ be the filtered
chain map called \texttt{movieMap} in \cite{OL}. It sends
$F_q C(K)$ into $F_{q-\chi(S)}C(K')$.
Write $H_{\mathrm{proj}}(S):H^{h,q}(K)\to H^{h,q-\chi(S)}(K')$
for the map induced on the cohomology of the associated graded
complexes. These projected operations are defined in
\cite[\emph{EvaluationTransport},
lines~\leanlines{Skein/EvaluationTransport}{340}{353}
and~\leanlines{Skein/EvaluationTransport}{391}{411},
and \emph{Homology}, lines~\leanlines{Skein/SignedMovie/Homology}{185}{201}]{OL}.
Let $G_{K,h,q}$ be the isomorphism called \texttt{gradedEquiv}
from $H^{h,q}(K)$ to the signed label space in this bidegree.
The signed map satisfies
\[
 H_{\mathrm{signed}}(S)=G_{K',h,q-\chi(S)}\,
 H_{\mathrm{proj}}(S)\,G_{K,h,q}^{-1}.
\]
For several input balls there is one inverse on each input.
With no inputs only the output isomorphism occurs.
The same formula holds for reparametrizations with shift zero
\cite[\emph{EvaluationTransport},
lines~\leanlines{Skein/EvaluationTransport}{137}{187},
\leanlines{Skein/EvaluationTransport}{224}{292}
and~\leanlines{Skein/EvaluationTransport}{727}{756}]{OL}.
Applying $G$ to each label therefore identifies the two
presentations of $\mathcal L(W)$ and leaves fillings without
input balls unchanged. We use projected coordinates below.
For a surface $S$ with no inputs, the projected label is the
class of the degree-$(-\chi(S))$ part of $C(S)(1)$.

\smallskip
\noindent\emph{Orientation classes.}
In the Lee basis an isolated state is a basis vector with no
nonzero incoming or outgoing differential. The isolated states
are indexed by choices of orientations on the components of
$K$. The remaining states form a contractible complex
\cite[\emph{BoundaryColorings},
lines~\leanlines{Skein/Projection/BoundaryColorings}{42}{62},
\emph{MatchedDifferential},
lines~\leanlines{Skein/Lee/MatchedDifferential}{279}{322},
and \emph{SimpleMaps}, lines~\leanlines{Skein/Lee/SimpleMaps}{259}{260}]{OL}.
We use this decomposition only in Lee cohomology, without
assuming that the contraction preserves the filtration.
Let $\epsilon$ assign $0$ or $1$ to each component of $K$,
with $1$ indicating reversal of its given orientation. Write
$x_K(\epsilon)$ for the class of the corresponding isolated
basis vector in the movie coordinates of \cite{OL}, and let
$x_K=x_K(0)$. This specifies a vector, including its scalar.
In particular, $x_K$ has homological degree zero
\cite[\emph{OrientedDiagrams},
lines~\leanlines{Skein/Lee/OrientedDiagrams}{422}{437}]{OL}.

For a circle the columns of the change of basis for $1,X$
have entries $1/r_\sigma,\sigma/r_\sigma$ in row
$\sigma\in\{1,-1\}$, where $r_1=\sqrt{2}$ and
$r_{-1}=\mathrm i\sqrt{2}$, with $\mathrm i^2=-1$.
The inverse sends the basis vector for $\sigma$ to
$(r_\sigma/2)(1+\sigma X)$. The oriented resolution uses
the checkerboard assignment of these signs. The additional
factor at a cube vertex is a nonzero scalar. Thus the isolated
states span the canonical Lee orientation lines
\cite[\emph{ColoringFiltration},
lines~\leanlines{Skein/Lee/ColoringFiltration}{17}{65},
\emph{OrientedDiagrams}, lines~\leanlines{Skein/Lee/OrientedDiagrams}{16}{44},
\emph{CubeComparison},
lines~\leanlines{Skein/SignedMovie/CubeComparison}{198}{302},
and \emph{ArcDiagram},
lines~\leanlines{Skein/SignedMovie/ArcDiagram}{749}{764}]{OL}.

\smallskip
\noindent\emph{Coefficients of the surface maps.}
We compute in the projected coordinates, before applying $G$.
For each isolated state the state sum in \cite{OL} uses a
fourth root of unity $\theta_K(\epsilon)$, called its phase,
with $\theta_K(0)=1$
\cite[\emph{RelativePhase},
lines~\leanlines{Skein/LeePhase/RelativePhase}{103}{121}]{OL}.
For a cobordism $S$ between closed links $K,K'$, extend the
assignments $\epsilon,\epsilon'$ at the ends to an assignment of
$0$ or $1$ constant on each connected component of $S$.
Let $S_1$ be the union of the components assigned $1$.
Each extension contributes
\[
 \frac{\theta_K(\epsilon)}{\theta_{K'}(\epsilon')}\,
       \mathrm i^{-\chi(S_1)}
\]
to the coefficient of $x_{K'}(\epsilon')$ in the image of
$x_K(\epsilon)$. One sums over all extensions. The exponent
has no contribution from tangle endpoints for closed links
\cite[\emph{QuarterTurn}, lines~\leanlines{Skein/Lee/QuarterTurn}{169}{171},
\emph{CoefficientFormula},
lines~\leanlines{Skein/LeePhase/CoefficientFormula}{408}{413},
and \emph{MovieStateSum}, lines~\leanlines{Skein/Lee/MovieStateSum}{501}{509},
\leanlines{Skein/Lee/MovieStateSum}{808}{811},
\leanlines{Skein/Lee/MovieStateSum}{878}{887}
and~\leanlines{Skein/Lee/MovieStateSum}{928}{942}]{OL}.

For a ball operation, straightening the conical collars and
perturbing the movie relative to its ends preserve the components
and their Euler characteristics. Hence the formula applies to
the resulting generic movie \cite[\emph{EvaluationLaws},
lines~\leanlines{Skein/Projection/EvaluationLaws}{352}{363},
\emph{ConeCharts}, lines~\leanlines{Skein/Projection/ConeCharts}{297}{321},
\emph{ConicalMovies}, lines~\leanlines{Skein/Projection/ConicalMovies}{496}{504},
and \emph{ClosedMovieMap},
lines~\leanlines{Skein/Projection/ClosedMovieMap}{377}{395}]{OL}.

If every component of $S$ meets the input, the zero assignment
at the input extends uniquely to the zero assignment on $S$.
Both phases equal $1$ and $S_1=\varnothing$
\cite[\emph{BoundaryColorings}, lines~\leanlines{Skein/Projection/BoundaryColorings}{372}{377}]{OL}.
Thus $H^0(C(S))(x_K)=x_{K'}$, in particular for motions of
framed links. With no inputs the unit is the
unique empty state with coefficient $1$
\cite[\emph{DiagramExchange},
lines~\leanlines{Skein/Lee/DiagramExchange}{38}{57}]{OL}.
Each choice of $S_1$ then contributes
$\mathrm i^{-\chi(S_1)}x_{K'}(\epsilon')/\theta_{K'}(\epsilon')$.
Distinct choices can induce the same assignment on $K'$ when
$S$ has closed components.

\begin{applemma}\label{lem:signed-leading}
Suppose $x_K$ has filtration degree $d$ and
$\dim_{\mathbb C}H^{0,d}(K)=1$. The degree-$d$ part of any
cocycle in $F_d C(K)$ representing $x_K$ determines the same
nonzero class $u_K\in H^{0,d}(K)$. More generally, if a cocycle
$y\in F_d C^0(K)$ satisfies
\[
 [y]\equiv a x_K\pmod{F_{d-1}H^0(C(K))},
\]
its degree-$d$ part represents $a u_K$.
\end{applemma}

\begin{proof}
Choose a representative $x\in F_d C^0(K)$ of $x_K$.
If its image in $\operatorname{gr}_d C(K)$ were a boundary,
subtracting the differential of a lift of a primitive would give
a representative in $F_{d-1}C(K)$. This contradicts the
filtration degree of $x_K$. Let $u_K$ be the resulting nonzero
class. By one-dimensionality the degree-$d$ part of $y$ represents
$b u_K$ for some $b\in\mathbb C$. The degree-$d$ part of $y-bx$
is a boundary, so the same subtraction gives
$[y]-b x_K\in F_{d-1}H^0(C(K))$. Thus
$(a-b)x_K\in F_{d-1}H^0(C(K))$, whence $a=b$.
Taking $a=1$ gives independence of the representative.
\end{proof}

Suppose the hypotheses of Lemma~\ref{lem:signed-leading} hold for
$K$ and $K'$ in degrees $d$ and $d'=d-\chi(S)$, respectively.
If every component of $S$ meets the input, applying $C(S)$ to
$x$ in the proof and taking its degree-$d'$ part gives
\[
 H_{\mathrm{proj}}(S)u_K=u_{K'}.
\]

\subsection{The extreme quantum degree of the cables}
\label{app:signed-cables}

As in Section~\ref{app:cable-presentation}, $L_r$ consists of
$r$ parallels in each orientation of the $(-1)$-framed unknot
in the handle description of $D(-1)$, with $L_0=\varnothing$.
For a split zero-framed unknot $U$, let $D_r:L_r\sqcup U\to L_r$
cap $U$ and act by cylinders on $L_r$.

\begin{applemma}\label{lem:signed-cables}
Let $d=2r$ for $K=L_r$ and $d=2r+1$ for $K=L_r\sqcup U$.
Then
\[
 H^{0,q}(K)=0\quad(q>d),\qquad
 \dim_{\mathbb C} H^{0,d}(K)=1,
\]
and $x_K$ has filtration degree $d$.
\end{applemma}

\begin{proof}
For $r>0$, the total framing of $L_r$ is $-(r-r)^2=0$ as
in Section~\ref{app:ordinary-cable}. The cube in \cite{OL}
uses the mirror diagram and reverses the quantum grading
\cite[\emph{Resolution}, lines~\leanlines{Skein/Khovanov/Resolution}{52}{69}
and~\leanlines{Skein/Khovanov/Resolution}{631}{642},
\emph{Cube}, lines~\leanlines{Skein/Khovanov/Cube}{188}{203},
and \emph{Framing}, lines~\leanlines{Skein/SignedMovie/Framing}{489}{501}]{OL}.
To check the sign, first orient all strands in the braid direction.
In positive coordinates $(x,y,z)$ with $x$ along the braid and
$z$ the height, let $a(x)+\mathrm i b(x)$ be the difference of
the normal coordinates of two strands, the upper strand first
at a crossing. There $a=0$, $b>0$, and the determinant of the
projected tangents is $-a'$. Its sign is that of
$(\arg(a+\mathrm i b))'=-a'/b$. Thus the negative full twist
becomes positive in the mirror convention
\cite[\emph{StrandChart}, lines~\leanlines{Skein/StrandChart}{288}{301}
and~\leanlines{Skein/StrandChart}{357}{363},
\emph{Resolution}, lines~\leanlines{Skein/Khovanov/Resolution}{23}{56}
and~\leanlines{Skein/Khovanov/Resolution}{702}{707}]{OL}.
With the prescribed orientations we obtain
\[
 H^{h,q}(L_r)\cong
 \Kh^{h,-q}(T(2r,2r)_{r,r};\mathbb C),
\]
where $T(2r,2r)_{r,r}$ is the closure of a positive full twist
with $r$ of the $2r$ components reversed. Since the framing correction vanishes, $F_d C(L_r)$ consists
of the terms of classical quantum degree at least $-d$ in the
Lee complex of the mirror. This comparison concerns the groups
and filtration, with the maps fixed by Section~\ref{app:signed-lee}.

Reversing $r$ components changes $2r^2$ positive crossings to
negative ones, two for each pair with one component reversed.
Each change shifts the normalized bidegree by $(-1,-3)$, for
a total shift of $(-2r^2,-6r^2)$. In the braid orientation the
least quantum degree at $h=2r^2$ is $6r^2-2r$, with rank one
\cite[Theorem~2.1(1) and Corollary~2.2]{RenLee}.
The shift gives $-2r$ at $h=0$. Reversing the quantum grading
proves the assertions about $H^{0,q}(L_r)$.

A Lee orientation class obtained by reversing $k$ components
of the positive braid closure has shifted homological degree
$2k(2r-k)-2r^2=-2(k-r)^2$ \cite[Section~2.2]{RenLee}.
Thus $x_{L_r}$, of homological degree zero, corresponds to
$k=r$. Every such class has classical filtration degree
\[
 s(T(2r,2r)_{r,r})-1=(1-2r)-1=-2r
\]
by \cite[Theorem~1.1 and Section~2.2]{RenLee}.
Extending scalars from $\Q$ to $\mathbb C$ preserves the
images defining the filtration. Reversing the quantum grading
gives filtration degree $2r$. For $r=0$ the complex of the
empty link is $\mathbb C$ in bidegree $(0,0)$, with $x_\varnothing=1$.

For $L_r\sqcup U$, the split isomorphism and the two unknot
degrees $-1,1$ give the assertions about $H^{0,q}$.
The vanishing for $q>2r+1$ implies that every Lee class in
homological degree zero has a representative in $F_{2r+1}$.
Indeed, any higher term of maximal quantum degree is a boundary
in that associated graded complex and can be removed as in
Lemma~\ref{lem:signed-leading}. On the other hand, $C(D_r)$ has
shift $-1$ and sends $x_{L_r\sqcup U}$ to $x_{L_r}$ in Lee
cohomology. A representative in $F_{2r}$ would give a representative
of $x_{L_r}$ in $F_{2r-1}$, a contradiction.
\end{proof}

\subsection{The empty filling of \texorpdfstring{$\CPb$}{-CP2}}
\label{app:signed-vacuum}

\begin{appprop}\label{prop:signed-vacuum}
In the signed theory,
\[
 \mathcal L^{0,0}(\CPb;0)=\mathbb C e_{\CPb}^{\mathrm s},
 \qquad e_{\CPb}^{\mathrm s}\ne0.
\]
\end{appprop}

\begin{proof}
Deleting a ball as in Lemma~\ref{lem:signed-sum} reduces the
calculation to $D(-1)$. For a filling of tridegree $(0,0,0)$,
shrink the input balls away from the cocore and make the surface
transverse to it. The zero homology class gives $r$ intersections
of each sign. Straighten the surface near the cocore to $2r$
parallel core disks, making the normal frames constant there
by an adjustment in the collars. Evaluate the rest in the
zero-handle as in Section~\ref{app:cable-presentation}.
The disks contribute $-2r$ to the quantum degree, so the
label lies in $H^{0,2r}(L_r)$. By Lemmas~\ref{lem:signed-leading}
and~\ref{lem:signed-cables} the label is uniquely of the form
$a u_{L_r}$ for $a\in\mathbb C$.

We show that $a$ defines a linear functional on the quotient.
Fix the handle coordinates. Shrinking the cocore neighborhood
adds product collars. Two choices of straightening and of paths
to the prescribed configuration of signed points differ by a
motion of the framed cable. Its cylinders preserve $u_{L_r}$
by Section~\ref{app:signed-lee} and Lemma~\ref{lem:signed-cables}.

During an isotopy the paths of the input centers avoid the
cocore by general position. Shrink the balls accordingly.
For a generic isotopy the trace of the surface meets the product
of the cocore with $[0,1]$ in a compact one-manifold on which
time is Morse with distinct critical values. Between critical
values the points trace a braid preserving the signs. By
substitution the label changes by the corresponding cylinder
map, preserving $a$.

At a local extremum consider the direction that creates two
intersections of opposite signs. As in \cite[Section~4, Figure~2
and proof of Theorem~1.1]{MN}, choose zero-handle balls
$B_0\subset\operatorname{int}B$ so that the fillings agree in
$B_0$, which contains all original inputs. Before the move the
surface outside $B_0$ consists of $2r$ core disks and one disk
bounded by a split zero-framed unknot $U$. Thus evaluation in
$B_0$ gives a common label $w\in H^{0,2r+1}(L_r\sqcup U)$.
In $B\setminus\operatorname{int}B_0$ the cobordism before the
move is $D_r$. After the move it is $Z_r:L_r\sqcup U\to L_{r+1}$,
the cylinders on $L_r$ together with a ribbon between the new
parallels punctured at $U$. Each component meets the input.
The disk and the punctured ribbon have shifts $-1$ and $+1$,
so $2r+1$ maps to $2r$ and $2r+2$, respectively.
Section~\ref{app:signed-lee} and Lemma~\ref{lem:signed-cables} give
\[
 \begin{aligned}
 H_{\mathrm{proj}}(D_r)u_{L_r\sqcup U}&=u_{L_r},\\
 H_{\mathrm{proj}}(Z_r)u_{L_r\sqcup U}&=u_{L_{r+1}}.
 \end{aligned}
\]
Writing $w=a u_{L_r\sqcup U}$, we obtain $a u_{L_r}$ and
$a u_{L_{r+1}}$, respectively, with the same coefficient even
when $r=0$.

This proves isotopy invariance. For reparametrization or
substitution move the common ball with its contents off the
cocore. All remaining relations, including the permutation
signs, now follow from the zero-handle evaluation laws.
The functional takes value $1$ on the empty filling since
$u_\varnothing=1$.

Conversely, join the two new points in the cocore by an arc
avoiding all old points. Its product with the core disk is a
three-ball bounded by the two new disks and the ribbon.
Pushing the disk across this ball realizes the move for every
$r$. Framings of the disk agreeing on its collar are homotopic
relative to the collar since $\pi_2(SO(2))=0$, and a tubular
neighborhood realizes the homotopy by isotopy. Taking
$w=u_{L_r\sqcup U}$ identifies the fillings labelled $u_{L_r}$
and $u_{L_{r+1}}$. By induction all represent the empty class.
\end{proof}

\needspace{10\baselineskip}
\subsection{The class of two disjoint framed tori}
\label{app:signed-tori}

\begin{appprop}\label{prop:signed-tori}
Let $T_1,T_2$ be disjoint smoothly embedded framed tori in
$\CPb$. With no input balls, the corresponding filling satisfies
\[
 [T_1\sqcup T_2]=4e_{\CPb}^{\mathrm s}
       \qquad\text{in }\mathcal L(\CPb).
\]
\end{appprop}

\begin{proof}
Each torus has square zero because its normal bundle is trivial.
Since the intersection form of $\CPb$ is $(-1)$, each torus
represents zero in $H_2(\CPb;\Z)$. Delete a ball disjoint
from both tori and straighten the surface near the cocore as in
Proposition~\ref{prop:signed-vacuum}. Let $T_j$ meet the cocore
in $r_j$ positive and $r_j$ negative points, and let $r=r_1+r_2$.
Pair the positive and negative points separately on each torus.
Number all pairs from $1$ to $r$ and let $I_j$ be the set of
indices belonging to $T_j$.

The portions of $T_1,T_2$ in the zero-handle give a surface
with outgoing link $L_r$. To calculate its label we first
compare the Lee orientation classes obtained by reversing
both circles in any collection of pairs. For
$J\subseteq\{1,\ldots,r\}$ let $\epsilon_J$ reverse exactly
the pairs indexed by $J$ and write
\[
 v_J=\frac{x_{L_r}(\epsilon_J)}{\theta_{L_r}(\epsilon_J)},
 \qquad v_\varnothing=x_{L_r}.
\]
We use the same outgoing diagram of $L_r$ throughout, so the
phases in this definition are fixed. Each reversal preserves the
number of components of each orientation, giving homological
degree zero by the calculation in Lemma~\ref{lem:signed-cables}.

\smallskip
\noindent\emph{Auxiliary annuli.}
In the normal disk of the attaching unknot, join the paired
points by disjoint embedded arcs. The endpoints are all interior
points, and a finite disjoint union of interior arcs does not
separate the disk. We can therefore choose the arcs successively,
avoiding all unused points. The products of the attaching circle
with these arcs give ribbons which we push into the zero-handle
to obtain disjoint annuli with boundary $L_r$.

For $S\subseteq\{1,\ldots,r\}$, add a trivial handle in a small
ball to each annulus indexed by $S$, using disjoint balls.
The prescribed boundary framing extends over each component.
Indeed, the relative normal Euler number in the four-ball is
the linking number of the oriented boundary with its prescribed
push-off. For each of these two-component boundaries this is
$-(1-1)^2=0$, both before and after adding the handle.

Let $g_S\in H^0(C(L_r))$ be the Lee class obtained by evaluating
this surface on the empty input. Its Euler characteristic is
$-2|S|$, so $g_S\in F_{2|S|}H^0(C(L_r))$. Assigning $1$ to
the components indexed by $J$ gives a subsurface of Euler
characteristic $-2|S\cap J|$. By the state sum in
Section~\ref{app:signed-lee},
\[
 g_S=\sum_J(-1)^{|S\cap J|}v_J,\qquad
 2^r v_J=\sum_S(-1)^{|S\cap J|}g_S,
\]
where both sums are over all subsets of $\{1,\ldots,r\}$.
Substituting the first formula into the second gives the
coefficient $\sum_S(-1)^{|S\cap J|+|S\cap J'|}$ of $v_{J'}$.
For $J=J'$ the sum is $2^r$. Otherwise, choose an index in the
symmetric difference of $J$ and $J'$. Pairing each subset
omitting this index with the subset obtained by adjoining it
cancels the terms.

If $|S|<r$, then $2|S|\leq2r-2$. Thus modulo
$F_{2r-1}H^0(C(L_r))$ only $S=\{1,\ldots,r\}$ can contribute
to the formula for $2^r v_J$. Comparing with $J=\varnothing$
and dividing by $2^r$ gives
\[
 v_J\equiv(-1)^{|J|}x_{L_r}
          \pmod{F_{2r-1}H^0(C(L_r))}.
\]

\smallskip
\noindent\emph{The two tori.}
The portion of $T_j$ in the zero-handle is a torus with
$2r_j$ disks removed and has Euler characteristic $-2r_j$.
For each subset of $\{T_1,T_2\}$ assign $1$ to the corresponding
components in the zero-handle and $0$ to the others. Let $J$
be the union of the sets $I_j$ for the selected tori.
The subsurface assigned $1$ has Euler characteristic $-2|J|$.
Its contribution to the Lee class is therefore
\[
 \mathrm i^{2|J|}v_J=(-1)^{|J|}v_J
   \equiv x_{L_r}\pmod{F_{2r-1}H^0(C(L_r))}.
\]
The four assignments are counted separately. If $r_j=0$,
then $I_j=\varnothing$ and $T_j$ is a closed component in the
zero-handle. Changing its assignment leaves both $J$ and the
contribution unchanged. In particular, when $r=0$ all four
assignments contribute $x_\varnothing=1$.

The Euler characteristic in the zero-handle is
$-2r_1-2r_2=-2r$, so the output cocycle belongs to
$F_{2r}C^0(L_r)$. Its class is congruent to $4x_{L_r}$ modulo
$F_{2r-1}H^0(C(L_r))$.
By Lemma~\ref{lem:signed-leading}, the degree-$2r$ part gives
the label $4u_{L_r}$. Restoring the $2r$ core disks gives
$4e_{\CPb}^{\mathrm s}$ by Proposition~\ref{prop:signed-vacuum}.
\end{proof}

\needspace{12\baselineskip}

\section{Proof of Theorem~\ref{thm:unmarked}}\label{app:unmarked}

We follow the outline in Sections~\ref{app:puncture-guide}--\ref{app:last-guide}.
The main step is to construct a normalized projection for
one punctured projective plane. Sections~\ref{app:hemispheres}
and~\ref{app:matching} give the integral calculation, and
Sections~\ref{app:affine} and~\ref{app:ray} establish compatibility
with collision and separation of colors. Section~\ref{app:separation}
then treats arbitrary lists with disjoint supports.

\subsection{Comparison of punctured four-manifolds}
\label{app:puncture-splitting}

Use the notation $P(W)$, $\vac_W$ and $F_W:P(W)\to\Ev(W)$
of Section~\ref{app:puncture-guide}, with empty boundary link
and constant lift \cite[Theorem~1.1 and Proposition~3.5]{OG},
\cite[Section~6.1]{M}. Tensor products of complexes are derived,
and $\delta=h+q$. The endomorphism algebra $B$ of the lifted
empty link on $S^3$ acts on the right of $P(W)$, with boundary
class $b\in H^{-1,-2}(B)$ over $\kappa$ \cite[Section~6]{OG}.

Let $I,J$ be the lists in Theorem~\ref{thm:unmarked},
interchanging them if necessary so that $J$ is nonempty.
The donor is $X_I$ and the recipient is $X_J$, in the
terminology of Section~\ref{app:color-guide}. Recall that
$-C_k=\#^k\CPb$.

Suppose that there exists an oriented diffeomorphism
\[
 \varphi\colon (-C_k)\#X_I\longrightarrow(-C_k)\#X_J.
\]
Our goal is to construct a map $\Phi\colon P(X_I)\to P(X_J)$
of the form
\begin{equation}\label{eq:unmarked-comparison}
 P(X_I)\xrightarrow{\vac_{-C_k}\otimes 1} P(-C_k)\Lot P(X_I)
 \xrightarrow{\ \varphi_*\ }P(-C_k)\Lot P(X_J)
 \xrightarrow{\pi_{-C_k}\otimes1}P(X_J).
\end{equation}
The first arrow inserts the vacuum $\vac_{-C_k}$, and the
middle arrow is induced by $\varphi$ using the
connected-sum formula of Lemma~\ref{lem:projective-split}
below. The main task is to construct the normalized
projection $\pi_{-C_k}\colon P(-C_k)\to R$ over the coefficient
ring $R$, with the compatibility properties needed
for the separation argument.

To define $\varphi_*$, an isotopy matches the parametrized
balls and collars by shrinking and straightening the charts
and joining the centers and oriented frames by paths
\cite[Section~6.1]{M}. The induced equivalence respects the
boundary action. Use the same isotopy and decomposition
changes for all coefficients and colors. The diffeomorphism
need not preserve the summands.

We require $\pi_{-C_k}(\vac_{-C_k})=1$ and, over $\kappa$,
\begin{equation}\label{eq:two-boundary-tests}
 \vac_{-C_k} b=0,\qquad \pi_{-C_k}(c b)=0
 \quad\text{for all }c\in H^{*,*}(P(-C_k)_\kappa).
\end{equation}
By the following lemma it suffices to construct a normalized
projection $\pi_{\CPb}\colon P(\CPb)\to R$ with the required
properties. We will then take $\pi_{-C_k}=(\pi_{\CPb})^{\otimes k}$.

\begin{applemma}\label{lem:projective-split}
For the punctured four-manifolds $\bigl((-C_k)\#X_I\bigr)^\circ$
and $(-C_k)^\circ$, the chosen connected-sum presentations
give vacuum-preserving equivalences
\[
 P\bigl((-C_k)\#X_I\bigr)\simeq P(-C_k)\Lot P(X_I),\qquad
 P(-C_k)\simeq P(\CPb)^{\otimes k},
\]
compatible with the coefficient and color comparisons.
The same formula holds with $X_J$ in place of $X_I$.
Over the residue field the boundary class $b$ acts on each
tensor product by the signed sum of its actions on the factors.
\end{applemma}

\begin{proof}
Let $W$ be a compact four-manifold with boundary, and
suppose that
\[
 W=W_1\cup_U W_2,\qquad W_1\cap W_2=U,
\]
where $U$ is a properly embedded three-manifold with
$\partial U=U\cap\partial W$. Assume that $U$ has a
product neighborhood $U\times(-\varepsilon,\varepsilon)$
in $W$, with $W_1$ and $W_2$ lying on opposite sides
of $U$.
For $V=W,W_1,W_2$ or $U$, let
\[
 H^j_\partial(V)=H^j(V,\partial V;\Z)
\]
denote the relative cohomology of $V$ with respect to
its entire boundary. In particular, the boundary of
each $W_i$ includes a copy of $U$.

The long exact cohomology sequence of the triple
$(W,\partial W\cup U,\partial W)$, together with
excision, gives
\[
 H^1_\partial(U)\longrightarrow
 \bigoplus_i H^2_\partial(W_i)\longrightarrow H^2_\partial(W)
 \longrightarrow H^2_\partial(U)\longrightarrow
 \bigoplus_i H^3_\partial(W_i).
\]
For $U=B^3$, we have
$H^1_\partial(U)=H^2_\partial(U)=0$.
Consequently, the second arrow is an isomorphism
\[
 H^2_\partial(W_1)\oplus H^2_\partial(W_2)
 \xrightarrow{\;\cong\;} H^2_\partial(W).
\]

Let $F\subset\operatorname{int}W$ be a closed oriented
surface transverse to $U$, and let $\eta_F$ be an
integral relative two-cocycle representing its
Poincar\'e dual, as in Section~\ref{app:puncture-guide}.
The restriction $\eta_F|_U$ represents the Poincar\'e
dual of the intersection link $L=F\cap U$.
Since $H^2_\partial(U)=0$, there exists a relative
one-cochain $\xi_U\in C^1(U,\partial U;\Z)$ satisfying
\[
 d\xi_U=\eta_F|_U.
\]
We use the integral lift $\xi_U$ of $L$ as the
prescribed boundary lift on $U$ for both $W_1$ and $W_2$.

Under the above isomorphism, the pair of obstruction classes to
extending the prescribed lifts over $W_1$ and $W_2$
maps to the obstruction class for $W$.
Thus a lift exists over $W$ if and only if a lift
exists over each piece.
In particular, for each summand $\CPb$ of $-C_k$ the
obstruction class in $H^2_\partial\bigl((\CPb)^\circ\bigr)=\Z$
must vanish separately.
Since $H^0_\partial(U)=H^1_\partial(U)=0$, the relative lift
on the cut is unique up to contractible choice for each group
of colors. The closed outer sphere retains the full algebra $B$.

As in \cite[Section~6.1]{M}, cut a four-ball with two interior
balls removed along a separating three-ball meeting only the
outer sphere. The pieces are collars on the inner spheres.
Since the outer boundary link is empty, the tangles
in $U=B^3$ have no endpoints. Every object of the
cut category can be obtained, up to equivalence,
from the empty tangle $\varnothing$ by taking finite
direct sums, grading shifts, mapping cones and direct
summands. Moreover,
\[
 \operatorname{End}(\varnothing)\simeq R,
\]
where $R$ is the coefficient ring. Consequently,
gluing along $U$ reduces to taking the derived
tensor product over $R$.

Attaching $(-C_k)^\circ$ and $X_I^\circ$ to the two inner
boundary spheres and applying the gluing formula along
$U=B^3$ gives
\[
 P\bigl((-C_k)\#X_I\bigr)\simeq P(-C_k)\Lot P(X_I).
\]
Applying the same gluing formula repeatedly to $-C_k=\#^k\CPb$
gives
\[
 P(-C_k)\simeq P(\CPb)^{\otimes k}.
\]
Both equivalences preserve the vacuum and are
compatible with the coefficient and color comparisons
by \cite[Theorem~1.1, Section~2 on integral coefficients,
and Proposition~3.5]{OG}.

Before attachment, the lifted empty link represents each
collar module with variable inner link. By derived Yoneda the
outer action of $b$ is determined by its value on the two
identities, a class in $H^{-1,-2}(B\otimes B)$. By \cite[Section~6]{OG},
$H^{h,*}(B)=0$ for $h>0$ and $H^{0,*}(B)=\kappa\cdot1$.
By the K\"unneth formula the class has the form
$b_1\otimes1+1\otimes b_2$. Filling either inner ball applies
the augmentation to that factor and recovers $b$ on the other.
Thus $b_1=b_2=b$. 

After gluing $(-C_k)^\circ$ and $X_I^\circ$ to the two inner
boundary spheres, the boundary class $b$ acts on the tensor
product of homogeneous classes $c\in H^{*,*}(P(-C_k)_\kappa)$
and $x\in H^{*,*}(P(X_I)_\kappa)$ by
\[
 (c\otimes x)b
 =(-1)^{h(x)}cb\otimes x+c\otimes xb.
\]
As explained in Section~\ref{app:projection-guide},
the Koszul sign $(-1)^{h(x)}$ arises from interchanging
$b$ and $x$ in the graded tensor product, since
$h(b)=-1$. The same argument applies to $X_J^\circ$.
\end{proof}

\subsection{Cutting the disk bundle}
\label{app:hemispheres}

Choose generic active knot characters and matching data
as in \cite[Propositions~3.3 and~14.2]{O} independently for
each occurrence of a summand of $X_J$, even for repetitions.
Use the same data for every color of that occurrence.
Use the common field of constants $K$ of
\cite[Section~5.1]{M} before completion or algebraic closure,
the valuation ring $\OO$ of \cite[Proposition~3.3(2)]{O}
and its residue field $\kappa$ of characteristic $\ell$.
Keep the remaining matching parameters generic after reduction.
The exclusions of \cite[Section~5.1]{M} give
$\Lambda=\Z[1/b_0]\to\OO$ for the fixed even integer $b_0$
of \cite[Section~2]{OG}.

Identify the punctured projective plane $(\CPb)^\circ$ with
the disk bundle $D(-1)$ and cut along $U=S^1\times D^2$ as
in Section~\ref{app:annulus-guide}. Since both pieces are
four-balls, the two direct sums in the proof of
Lemma~\ref{lem:projective-split} vanish, giving
$H^2_\partial(D(-1))\cong H^2_\partial(U)$.
Restriction sends the obstruction to the signed winding of
the intersection link. The constant exterior lift therefore
selects winding zero. 
Since $H^0_\partial(U)=H^1_\partial(U)=0$, the space
of integral lifts of a link $L\subset U$ of winding
number zero, with the prescribed lift on $\partial U$,
is contractible. In particular, the only possible
change of lift represents the zero class in
$H^1_\partial(U)$. Thus the decomposition of the
morphism complex in \cite[Section~1, Integral lifts]{OG}
has a single summand.

Use the product framing of the first ball and the full
subcategory $\cat$ on the alternating blue cores $U_m$ of
Section~\ref{app:annulus-guide}, with $e=U_0$. For the two
ball evaluations $N$ (contravariant) and $T$ (covariant),
gluing and the vacuum give
\begin{equation}\label{eq:two-caps}
 P(\CPb)=N\Lot_{\cat}T,\qquad
 \eta_m:H^{0,*}\cat(e,U_m)\longrightarrow H^{0,*}T(U_m),
 \quad a\longmapsto T(a)\vac .
\end{equation}

\smallskip
\noindent\emph{The solid torus.}
The generation argument of \cite[Section~4, pp.~37--38]{O}
and \cite[Section~6]{OG} restricts to winding zero.
Count a blue fundamental strand once and a red determinant
strand twice, with signs. Resolving annular crossings and
removing contractible circles preserve winding. A red core
is a retract of two like-oriented blue cores since splitting
followed by merging is twice the identity and $2$ is a unit.
The remaining cores occur equally often in both orientations.
Isotopy in the normal disk orders them alternately, and framing
changes give shifts. Thus the $U_m$ generate under shifts,
cones and retracts.

Cut $U_m,U_n$ along a meridian disk, using the same initial
sign for every nonempty list. Both diagrams are identities.
Self-gluing \cite[Theorem~1.1(3)]{OG} therefore computes
$\cat(U_m,U_n)$ by the Hochschild bar complex of the disk
category between the two end configurations.
Reversing the order and signs of one list makes the combined
cyclic list alternating. Planar matchings therefore generate,
with morphisms concentrated in $h=0$ \cite[Lemma~2.2]{OG}.
Bar length $s$ contributes $-s$, so $H^{h,*}\cat(U_m,U_n)=0$
for $h>0$. For $e,U_m$ the all-blue cups give the arc algebra
\cite[paragraph following Corollary~6.3]{BHPW}, whence
\[
 H^{0,*}\cat(e,U_m)=\HH_0(H^m)=H^m/[H^m,H^m].
\]
Dotted identities close to the dotted matching annuli of
Section~\ref{app:annulus-guide}. This uses only the integral
disk bases and the inversion of $2$ \cite[Section~6]{OG}.

\smallskip
\noindent\emph{The two ball evaluations.}
Orient $U$ by the boundary of the second ball and reflect
for the first. Taking a small complementary three-ball
disjoint from $U$ places the link in the outgoing face of
$[0,1]\times B^3$. The product-cap formula
\cite[Theorem~1.1(4)]{OG} gives the morphism complex from the
empty tangle to the link without endpoint shifts. In the
first ball the zero-framed unlink gives $N(U_m)$ concentrated
in $h=0$ up to equivalence, with $N(e)$ the coefficient ring.

In the tautological frames $(1,z)$ and $(t,1)$, $t=z^{-1}$,
the fiber coordinates satisfy $u_T=t^{-1}u_N$. As $t$ runs
positively around the equator, the points with fixed $u_N$
make one negative full twist and each frame turns once
negatively. The resulting cable $L_m$ has framed writhe zero
by Section~\ref{app:ordinary-cable}. In the conventions of
\cite[equation~(9)]{RW} its classical mirror is a
positive full twist with $m$ orientations reversed. This
changes $2m^2$ positive crossings to negative ones, lowering
the normalized gradings by $2m^2$ and $6m^2$. Reversing the
quantum grading gives
\begin{equation}\label{eq:shift}
 H^{h,q}T(U_m)\cong
 \Kh^{h+2m^2,\,6m^2-q}\bigl(T(2m,2m)\bigr),
\end{equation}
with coherent orientation on the right and $T(0,0)$ empty.
Lemma~\ref{lem:integral} verifies the integral comparison
for the annulus maps. Over $\Q$ the left side is
$A_m^{h,q-2m}$ since the $2m$ disks of the first ball have
yet to be attached.

\begin{applemma}\label{lem:gap}
The shifted classical Khovanov group on the right of
\eqref{eq:shift} vanishes for $h>0$ and for $h=-1$ over
$\Z$ and over every field. The integral group
at $h=0$ is free, with quantum rank polynomial
\begin{equation}\label{eq:rank}
 \sum_{d=0}^m\left(\binom{2m}{m-d}
          -\binom{2m}{m-d-1}\right)q^{2d},
\end{equation}
where a binomial coefficient with negative lower index is zero.
\end{applemma}

\begin{proof}
For $m=0$ use the empty link. For $m\ge1$,
\cite[Theorems~1 and~3 and equation~(7)]{Stosic} gives the
top ranks, with classical degree $6m^2-2d$ contributing
$q^{2d}$ by \eqref{eq:shift}. For the integral gap and
freeness use the resolutions of \cite[Section~5]{RenLee}.
Let $n=2m$, $M_m=2m^2$ and let $D_i$ be the closure of
\[
 (\sigma_1\cdots\sigma_{n-1})^{n-1}\sigma_1\cdots\sigma_i,
 \qquad 0\le i\le n-1.
\]
We prove over $\Z$ that $\Kh^{h,*}(D_i)$ vanishes for
$h>M_m$ and $h=M_m-1$ and is free for $h=M_m$.

For $m=1$, $D_0$ is an unknot and $D_1$ the positive Hopf
link. In the Hopf cube, injective comultiplication and
surjective multiplication identify both the middle kernel
and the preceding image with the diagonal up to edge signs.
The counit splits comultiplication, so the top cokernel is free.

For $m\ge2$, the bound of \cite[Section~2.1 and Theorem~2.1(2)]{RenLee}
for $D_0=T(n,n-1)$ is
$\lfloor(n-1)^2/2\rfloor+\lfloor(n-1)/2\rfloor=2m^2-m-1$.
For $i>0$, resolving the last crossing gives, up to quantum
shifts, the exact sequence \cite[Lemma~5.1 and equation~(11)]{RenLee}
\[
 \Kh^{h-2n+2,*}(E_{i-1})
 \longrightarrow \Kh^{h,*}(D_i)
 \longrightarrow \Kh^{h,*}(D_{i-1}).
\]
Here $E_{i-1}=D'_{i-1}$ for $i\le n-2$ and
$E_{n-2}=D'_{n-3}\sqcup\text{(unknot)}$, where $D'_j$
uses $n-2$ strands. The unknot adds only quantum shifts.
Since $M_m-2n+2=M_{m-1}$, induction on $m$ for the left
term and on $i$ for the right gives both vanishings.
At $h=M_m$ the preceding and following terms vanish by
the gap for $D_{i-1}$ and the upper bound for $E_{i-1}$.
The resulting short exact sequence has free outer terms.
This completes the induction. For $D_{n-1}=T(n,n)$,
freeness at the top eliminates the $\operatorname{Tor}$ term
one degree below it, so both vanishings hold over every field.
\end{proof}

\subsection{The action of the matching annuli}
\label{app:matching}

We compute $\eta_m$ in \eqref{eq:two-caps} using a common
integral model for all the annulus maps at each $m$.

\begin{applemma}[Integral comparison]\label{lem:integral}
For each $m$ there is a common identification of $H^{0,*}T(U_m)$
with the shifted classical group in \eqref{eq:shift} over
$\Lambda$ under which $\eta_m$ sends each dotted matching
identity to the mirrored dotted annulus class up to sign.
The identification commutes with extension to
$\OO$, $K$ and $\kappa$.
\end{applemma}

\begin{proof}
For $m=0$ use the empty link. Otherwise let $K_m$ be the disk
complex from the empty tangle to the diagram of $L_m$ given
by the closed negative full twist with one negative curl per
strand. Fix a crossing order.
The framed convention of \cite[Section~2]{OG} and
\cite[equation~(2.3) and Definition~2.5]{MWW} already mirrors
that of \cite{ETW}. Thus \cite[equation~(9)]{RW} gives the
single mirror in \eqref{eq:shift}, with curls removed by
classical normalization.

First fix the output cube over $\Lambda$. At a resolution
with $c$ bare blue circles, use the cup foams of
\cite[Lemma~2.2]{OG} with arbitrary subsets of the $c$
disks dotted. Pair these with reflected
caps dotted on complementary subsets, using the same blue
segments. The pairing is diagonal with entries $\pm1$ by
the unit evaluation in that lemma, since repeated dots vanish
and fewer than $c$ dots give negative degree. The cups thus form a basis over $\Lambda$ in both the disk
and framed link complexes. Indeed, they span over $\Q$, the
dual caps recover integral coefficients, and the planar Hom
is torsion-free. Each zip or unzip has the same
matrix in both bases by closed-foam evaluation, with signs
fixed by the crossing order. Comparing with the ordinary cube
by \cite[Theorem~4.6]{BHPW}, fix the vertex signs once for
all matchings. By Lemma~\ref{lem:gap}, $H^{0,*}(K_m)$ is
then free over $\Lambda$ and embeds into its rationalization.

Closing a framed cup $\gamma$ perpendicular to the outgoing
disk gives the product-framed annulus $S^1\times\gamma$.
Cutting at the meridian recovers the cup with its end frames
and dots. Thus the seam representative and the movie in the
fixed outgoing three-ball use the same surface. The seam lift
and its extensions over the balls are unique up to contractible
choice by \cite[Section~1, Integral lifts]{OG}.
Over $\Q$ the transverse-arrow and product-cap formulas of
\cite[Theorem~1.1]{OG} identify the action on the vacuum
with the signed movie. The specified marking on ordinary
fillings fixes the scalar. Both classes lie in $H^{0,*}(K_m)$ over $\Lambda$.
For the trace use the evaluation functor, and for the movie
use the local moves of \cite[Section~2, Integral coefficients]{OG}
and \cite[Lemma~3.22]{ETW} in their exteriors. The same $b_0$
works for every $m$ and every number of moves. Injectivity
therefore gives equality over $\Lambda$.

Functoriality for dotted framed movies
\cite[Section~2.3, following equation~(9)]{RW} gives the stated
classical classes up to sign. Since $K_m$ is termwise finite
free and $H^{1,*}(K_m)=0$, the universal coefficient sequence
gives the claimed base changes, under which the length-zero
representatives also specialize.
\end{proof}

\begin{applemma}[A bound on the source]\label{lem:source}
Over $\Lambda$ and its indicated scalar extensions,
$H^{0,*}\cat(e,U_m)$ is generated by at most $\binom{2m}{m}$
elements.
\end{applemma}

\begin{proof}
In the cocenter of Section~\ref{app:hemispheres} off-diagonal
terms vanish as commutators with matching idempotents, leaving
matchings with at most one dot per arc. Compare the remark
following Proposition~4 and Lemma~6 of \cite{KhArc}.
Order the endpoints along a line. For a dotted arc $(b,c)$
with immediate parent $(a,d)$, switch the pair to $(a,b),(c,d)$.
Write $x_{ij}$ for a dot on $(i,j)$ and keep all other arcs
and dots fixed. The two composites of the saddle and its
reverse have equal trace. Write $X$ for the dot in the circle
algebra. Cutting the neck with the connecting band plain or
dotted gives, using $X^2=0$,
\[
 [x_{ad}+x_{bc}]_{\rm nested}
   =[x_{ab}+x_{cd}]_{\rm separate},\qquad
 [x_{ad}x_{bc}]_{\rm nested}
   =[x_{ab}x_{cd}]_{\rm separate}.
\]
Switching lowers total arc length by $2(c-b)$. For a plain
parent the first relation moves the dot up one level modulo
shorter terms, and for a dotted parent the second gives only
shorter terms. Induction on length and then total dot depth
leaves dots only on outermost arcs. These arcs correspond
to the excursions of the Dyck path of the matching.
Reflecting the dotted excursions below zero gives a bijection
with the $\binom{2m}{m}$ walks of $2m$ unit up or down steps
returning to zero.
\end{proof}

\begin{applemma}\label{lem:annuli}
For every $m\geq0$, the map $\eta_m$ in
\eqref{eq:two-caps} is an isomorphism over $K$, $\kappa$ and $\OO$.
\end{applemma}

\begin{proof}
Work over either field. Apply the Lee deformation
\cite{Lee,Sano} of Section~\ref{app:annulus-guide} only to
the classical movies of Lemma~\ref{lem:integral}. Use the
same formal cobordisms throughout
\cite[Definition~2.14 and Section~3]{Sano}. In reversed
quantum grading give $X$ degree two and $t$ degree four.
For $X^2=t$ the comultiplication is
\[
 \Delta(1)=X\otimes1+1\otimes X,\qquad
 \Delta(X)=X\otimes X+t(1\otimes1).
\]
At $t=1$ filter by reversed quantum degree shifted as in
\eqref{eq:shift}. Each positive power of $t$ lowers the
filtration index by at least four relative to the prescribed
degree.
Thus the associated graded movie maps are the ordinary maps
up to sign, and multiplication by $e_\pm$ has leading term
$\pm X/2$ of degree two.

Record orientations along the cores by words in $+,-$.
Reversing $j$ coherent orientations gives shifted homological
degree $2j(2m-j)-2m^2$, so the balanced words index the Lee
basis in degree zero. Its size $\binom{2m}{m}$ equals the
ordinary dimension by \eqref{eq:rank}. No differential of
the finite Lee spectral sequence can therefore enter or leave
degree zero, and its graded dimensions persist to the limit.

For each balanced word, match each $-$ from left to right
to the nearest unpaired $+$ on its left when possible.
If $d$ minus signs remain unpaired, the remaining word is
$(-)^d(+)^d$, with no endpoint under a matched arc. Pair its extremes successively. The resulting
noncrossing matching pairs opposite parities, hence opposite
reference orientations on $U_m$. Use plain annuli for the
original pairs. On one output segment of each added annulus
apply the idempotent selecting the prescribed orientation.
This gives a vector of filtration at most $2d$.

To determine its coefficients, use the orientation basis of
\cite[Algorithm~2.8, Proposition~2.10 and Section~3]{Sano}.
Births give both idempotents, merges require equal idempotents,
splits duplicate them, and all surviving coefficients, including
deaths, are units since $2$ is invertible. The idempotent
records the checkerboard color on the left of a directed
segment. At a saddle the intervening strip lies on the same
side of both segments precisely for opposite directions,
so equality of idempotents expresses extension of orientation
across the saddle. Segments on one resolution circle already
have equal idempotents. At a fixed segment the coloring depends
only on intersection parity from infinity. Thus dots marked
on each component outside a Reidemeister disk distinguish
orientation lines by their joint eigenvalues, and the local
equivalence commutes with these dots, carrying each line by
a unit. Consequently each output orientation compatible with
the chosen idempotents contributes a unit exactly when the
directions on every pair are opposite. It then extends uniquely
over the annuli, so only one sequence of choices contributes.

The prescribed word occurs with a unit coefficient.
Every other surviving word reverses some original $+,-$
pairs and is lexicographically smaller for $+>-$.
This proves independence. With $+$ an up-step,
the minimum partial sum is $-d$. Reflection up to the first
visit to $-d$ counts $\binom{2m}{m-d}$ words reaching that
level. Subtracting the count for $-d-1$ gives exactly the
coefficient of $q^{2d}$ in \eqref{eq:rank}. Hence vectors
with at most $d$ added pairs form a basis of filtration
level $2d$. Those with exactly $d$ added pairs therefore
give a basis of the associated graded in degree $2d$.
By naturality of the spectral sequence these are ordinary
annulus images dotted on the added pairs, multiplied by
$\pm2^{-d}$. Lemma~\ref{lem:integral} gives
surjectivity of $\eta_m$ over both fields, hence bijectivity
by Lemma~\ref{lem:source}.

Over $\OO$ precompose $\eta_m$ with the surjection from a
free module of rank $\binom{2m}{m}$ given by that lemma.
The cocenter commutes with base change as a cokernel, so the
resulting square matrix is invertible modulo the maximal
ideal. Its determinant is a unit, and since the first map
is surjective both maps are isomorphisms.
\end{proof}

\begin{appprop}\label{prop:onecolor}
For $R=K,\kappa,\OO$, the evaluation $P(\CPb)_R$ satisfies
\[
 H^{h,*}(P(\CPb)_R)=0\quad(h>0\text{ or }h=-1),\qquad
 H^{0,*}(P(\CPb)_R)=R\vac_{\CPb},
\]
where $\vac_{\CPb}$ has quantum degree zero.
\end{appprop}

\begin{proof}
Section~\ref{app:hemispheres} and Lemmas~\ref{lem:gap}
and \ref{lem:annuli} supply the hypotheses of the cone
argument at the end of Section~\ref{app:annulus-guide}.
The cone of the vacuum map $\cat(e,-)\to T$ has cohomology
in $h\le-2$ on each generator. Gluing to $N$ preserves this
bound on each finite bar skeleton and hence on their filtered
colimit. By derived Yoneda the resulting cone is that of
the map $R\to P(\CPb)_R$ sending $1$ to $\vac_{\CPb}$,
which gives the assertion by exactness.
\end{proof}

As in Section~\ref{app:projection-guide}, truncation gives
the normalized projection
\[
 \pi_{\CPb,\OO}\colon P(\CPb)_{\OO}\longrightarrow\OO.
\]
Its scalar extensions $\pi_{\CPb,K}$ and $\pi_{\CPb,\kappa}$
remain normalized since the vacuum specializes. Over a field
the action on $H^0$ determines the functional. Over $\kappa$,
vanishing in degrees $-1$ and $1$ gives
\eqref{eq:two-boundary-tests} for $-C_1=\CPb$.

\subsection{A normalized projection before inverting differences}
\label{app:affine}

For collisions (Section~\ref{app:color-guide}), first use a
common lift over the polynomial weight ring of~\cite{OG}.

\begin{applemma}\label{lem:positive}
Let $S$ be a polynomial ring over $K$ on finitely many variables
of bidegree $(2,-2)$, possibly modulo homogeneous relations of
positive degree. Let $\mathfrak n$ be its augmentation ideal.
Let $P$ be a derived $S$-module with a vacuum $S\to P$. Suppose
$P_0=P\Lot_S K$ has $H^{h,*}=0$ for $h>0$ and the
vacuum induces an isomorphism $K\to H^{0,*}(P_0)$.
Then a derived map $P\to S$ of bidegree zero taking $\vac$ to
$1$ exists and is unique up to contractible choice. These maps
commute with vacuum-preserving arrows and augmented graded
changes of scalars between such rings.
\end{applemma}

\begin{proof}
For $a\ge0$, $J_a=\mathfrak n^a/\mathfrak n^{a+1}$ lies in
$h=2a$, so $\Rh_S(P,J_a)\simeq\Rh_K(P_0,J_a)$ has cohomology
in $h\ge2a$. For $a=0$ this gives a contractible space of
normalized maps to $K$, represented by projection to $H^0(P_0)$.
For $a\ge1$ the vanishing in degree one removes the obstruction
to lifting a normalized map $P\to S/\mathfrak n^a$ to
$S/\mathfrak n^{a+1}$, and the vanishing in nonpositive degrees
makes the space of lifts contractible. These stay normalized since
$S^{0,0}=K$. The tower stabilizes in each bidegree, so its
derived limit is $S$. Since $\Rh_S(P,-)$ preserves limits,
no lower bound on $P$ is needed. Both maps in each comparison
are normalized, giving coherent compatibility by uniqueness.
\end{proof}

In this section and Section~\ref{app:ray}, let $\mathcal I$
and $\mathcal J$ denote finite nonempty sets of colors.
For $S_{\mathcal I}=K[z_i:i\in\mathcal I]$ with $|z_i|=(2,-2)$,
let $P(\CPb)_{\mathcal I,*}$ denote the evaluation of
$(\CPb)^\circ$ over $S_{\mathcal I}$ with a common lift for
all colors. Coalescence at the origin preserves the total
class condition, giving derived fiber $P(\CPb)_K$ by
\cite[Section~3]{OG}. Proposition~\ref{prop:onecolor} and
Lemma~\ref{lem:positive} give the normalized projection
$\rho_{\mathcal I}\colon P(\CPb)_{\mathcal I,*}\to S_{\mathcal I}$.

For a partition $\mathcal P$ of $\mathcal I$, invert only
differences between blocks to obtain $S_{\mathcal I,\mathcal P}$.
For the evaluation $P(\CPb)_{\mathcal I,\mathcal P}$ with one
lift per block, take the composite
\[
 P(\CPb)_{\mathcal I,\mathcal P}\longrightarrow
 P(\CPb)_{\mathcal I,*}\Lot_{S_{\mathcal I}} S_{\mathcal I,\mathcal P}
 \xrightarrow{\rho_{\mathcal I}} S_{\mathcal I,\mathcal P}.
\]
The first arrow adds lifts \cite[Proposition~3.5]{OG}. Addition
in stages gives compatibility with refinements, including the
discrete partition at distinct weights. At weight zero the
one-color projection is $\pi_{\CPb,K}$, the generic fiber of
$\pi_{\CPb,\OO}$, by normalization.

\smallskip
\noindent\emph{Partial collisions.}
For a surjection $f\colon\mathcal I\to\mathcal J$ let
$z_i=y_{f(i)}+t_i$. For $a\ge1$ compare the evaluations for
$\mathcal I$, $\mathcal J$ and $\mathcal I\sqcup\mathcal J$
with a common lift over
\[
 S=K[y_j,t_i:j\in\mathcal J,\,i\in\mathcal I]/(t_i:i\in\mathcal I)^a.
\]
Both inclusions into the union preserve the vacuum and all
three fibers at the origin are $P(\CPb)_K$. Lemma~\ref{lem:positive}
therefore identifies the projections along both inclusions
before localization.

Now invert differences of distinct centers $y_j$. Differences
between fibers of $f$ become units since they differ from
units by nilpotents. With one lift per fiber the inclusions
are now equivalences by
\cite[Section~3, Expansion at a collision of weights]{OG}.
They commute with addition to a common lift, so the projections
agree under this comparison at every order.

For classes with poles, first add lifts within fibers. Flat
localization expresses the result, even after tensoring with
the recipient, as a class over the partition ring divided by
a product of internal differences. Compare the numerator at
every finite order, tensoring the projection identities with
the recipient. The center side splits by monomials in $t$,
giving coefficientwise agreement. Only then divide by the
corresponding $t_i-t_{i'}$. Indeed, after clearing denominators
any two representatives differ by a class killed by a product
of internal differences. Its expansion vanishes upon inverting
the corresponding differences of increments. This procedure of
\cite[Proposition~3.6]{OG} and \cite[Section~5.6]{O} avoids
interchanging completion with an infinite tensor calculation.

Uniqueness before localization also gives the unit and
permutation identities and compatibility with uniform
translation by $u$ of bidegree $(2,-2)$, since these operations
preserve the vacuum. For $f=\mathrm{id}_{\mathcal I}$ and $a=2$, the
$t_i$-coefficient of the comparison gives compatibility with
$\nabla_i$ of \cite[Section~3]{OG}. Hence the projection commutes
with the difference $\partial$ between the total covariant
derivative and the uniform-translation derivative. On scalars
$\partial=0$.

\subsection{Extension on a separated ray}
\label{app:ray}

Take $z_i=\alpha_i/r$ for $i\in\mathcal I$ with pairwise
distinct slopes $\alpha_i$, adjoining
independent slope variables to $K$ as needed in this subsection
only. Let $A=K[r]$, $|r|=(-2,2)$, $L=A[r^{-1}]$, and let
$P(\CPb)_{\mathrm{lat}}$ denote the lattice evaluation of
$(\CPb)^\circ$ over $A$ with a separate lift for each color
\cite[Proposition~3.5]{OG}.

\begin{appprop}[The bound on the separated lattice]\label{prop:lattice}
With the empty boundary link and constant boundary lift,
\begin{equation}\label{eq:lat}
 H^{h>0}(P(\CPb)_{\mathrm{lat}})=0,\qquad
 P(\CPb)_{\mathrm{lat}}\Lot_A K
 \simeq \bigl(P(\CPb)_K\bigr)^{\otimes|\mathcal I|}.
\end{equation}
\end{appprop}

\begin{proof}
The fiber is given by \cite[Proposition~3.5]{OG}. For the
bound over $A$, use the hemisphere cut of
Section~\ref{app:hemispheres}.

\smallskip
\noindent\emph{The solid torus.}
In the vertical disk description of \cite[Section~4]{O},
use the generators in the proof of \cite[Lemma~6.7, pp.~75--76]{O}
and the list before \cite[Proposition~8.1, pp.~102--103]{O}.
Cut along a meridian disk, sort the ends by color and undo the
transport on closing. Mixed passages are invertible without
shift, even with a coupon in a separate disk
\cite[Lemma~3.2]{OG}, \cite[pp.~50--51]{O}. Products of
single-color planar matchings generate the sorted disk
category under perfect closure by \cite[Lemma~3.3]{OG}.
Closing is exact. Resolving in each pure solid subtorus as
in Section~\ref{app:hemispheres} gives disjoint parallel blue
core lists $U_{\mathbf m}$, with $2m_i$ cores balanced in
each color by the separate lifts.

Cutting two such lists gives sorted identity diagrams.
The self-gluing formula computes their Homs by the Hochschild
bar of the sorted disk category. Planar Homs are sums of
quantum shifts of $A$, and each bar letter lowers the upper
bound in $h$ by one. The calculation of
$H^1(U,\partial U;\Z)$ in Section~\ref{app:hemispheres}
applies to each lift, so seam Homs on these generators
have $h\le0$.

\smallskip
\noindent\emph{The ball coefficients.}
For fixed $\mathbf m$, present either ball as $[0,1]\times B^3$
with the link in one open face and the other empty. The
product-cap formula identifies its coefficient $G$ with a Hom
in the disk system with empty ends. By the separated disk
comparison the empty matching generates this category under
perfect closure and has endomorphism ring $A$. Thus the
fixed link and the empty input lie in $\operatorname{Perf}(A)$,
so $G$ is perfect, also for the reflected presentation.

At $r=0$ deletion preserves the individual framings, leaving
in each color the unlink in the first ball and the balanced
full twist in the second. Hence $G\Lot_A K$ has $h\le0$ by
Lemma~\ref{lem:gap} and the field tensor formula. Perfection
over the nonpositive ring $A$ bounds $G$ above. If $j>0$
were its highest nonvanishing degree, multiplication by $r$
would give the exact sequence
\[
 0=H^{j+2,*}(G)\xrightarrow{\,r\,} H^{j,*}(G)
            \longrightarrow H^{j,*}(G\Lot_A K)=0 ,
\]
suppressing the quantum shift, a contradiction.

Derived tensors of nonpositive modules over $A$ are
nonpositive by the two-sided bar over $K$. Thus length $s$
in the hemisphere bar contributes only in $h\le-s$. Passing
through finite skeleta to their filtered colimit proves
\eqref{eq:lat}, using perfection only for fixed links.
\end{proof}

\begin{applemma}\label{lem:ray}
The affine projection on the ray extends
uniquely in the derived category to an arrow
$P(\CPb)_{\mathrm{lat}}\to A$ of bidegree zero. It preserves the
vacuum, specializes to the tensor of the one-color maps and
commutes with the simultaneous derivative.
\end{applemma}

\begin{proof}
For any $A$-module $Q$ supported in $h\ge2$,
\[
 H^{d,*}\Rh_A(P(\CPb)_{\mathrm{lat}},Q)=0\qquad(d\le1).
\]
Indeed, since $A$ is nonpositive, canonical truncation in
$h\le0$ preserves $A$-modules and quasi-isomorphisms. The
truncation map is an equivalence for $P(\CPb)_{\mathrm{lat}}$ by
Proposition~\ref{prop:lattice}, whereas the truncation of $Q[d]$
is zero for $d\le1$, even with a quantum shift. Naturality
gives the vanishing.

Since $|r|=(-2,2)$, the quotient $Q=L/A$ has $h\ge2$.
Thus the triangle $A\to L\to L/A$ and adjunction
identify degree-zero maps to $A$ with those from
$P(\CPb)_{\mathrm{lat}}\Lot_A L$ to $L$. The overlap comparison
of \cite[Section~3]{OG} identifies the latter source with the
affine evaluation on the ray. The unique extension preserves
the vacuum by injectivity of $A\to L$. At $r=0$ the tensor of
the one-color projections is the unique normalized functional
by \eqref{eq:lat}, Proposition~\ref{prop:onecolor} and the
field K\"unneth formula.

Write $A_\varepsilon=A[\varepsilon]/(\varepsilon^2)$ with
$|\varepsilon|=(2,-2)$, and similarly for $L_\varepsilon$.
Simultaneous first-order transport
\cite[Lemma~3.4 and end of Section~3]{OG} preserves differences
and, followed by inverse uniform translation, is linear at
fixed slopes. Precomposing the projection with this composite
leaves it unchanged over $L_\varepsilon$ by
Section~\ref{app:affine}. The equality descends to
$A_\varepsilon$ by the same vanishing, since adjunction
identifies the cone of localization on mapping complexes with
\[
 \Rh_A(P(\CPb)_{\mathrm{lat}},(L/A)\oplus\varepsilon(L/A)).
\]
Transport respects tensor products \cite[Section~3]{OG}.
After derived tensor product with the recipient, the linear
coefficient gives compatibility with $\partial$ without
any flatness assumption on cohomology.
\end{proof}

\subsection{Separation for disjoint index sets}
\label{app:separation}

\begin{proof}[Proof of Theorem~{\rm \ref{thm:unmarked}}]
As in Section~\ref{app:puncture-splitting}, assume $J\ne\varnothing$.
Write $J=(j_1,\ldots,j_r)$, so that
$X_J=X_{j_1}\#\cdots\#X_{j_r}$ with $r\geq1$, counting repetitions.
Suppose there is a diffeomorphism
$C_k\#(-X_I)\to C_k\#(-X_J)$. It preserves orientation
since both signatures are $k>0$. Reversing both orientations
gives $\varphi\colon(-C_k)\#X_I\to(-C_k)\#X_J$.

\smallskip
\noindent\emph{Insertion and projection.}
Let $\Phi\colon P(X_I)\to P(X_J)$ be the composite
in \eqref{eq:unmarked-comparison} with
$\pi_{-C_k}=(\pi_{\CPb})^{\otimes k}$ under the equivalence
$P(-C_k)\simeq P(\CPb)^{\otimes k}$ of
Lemma~\ref{lem:projective-split}. For $\pi_{\CPb}$ use the
one-color projection constructed after Proposition~\ref{prop:onecolor}
and its extensions in Section~\ref{app:affine} and
Lemma~\ref{lem:ray}. Since only the middle arrow comes from
$\varphi$, we must verify that the separation argument of
\cite[Section~5]{M} applies after projection.

Over $\kappa$, each term of the signed action on
$\bigl(P(\CPb)_\kappa\bigr)^{\otimes k}$ contributes
a factor $\vac_{\CPb}b$ on the vacuum or $\pi_{\CPb,\kappa}(cb)$
after projection. Both vanish, giving \eqref{eq:two-boundary-tests}
for $-C_k$. Since $\varphi_*$ respects the boundary action, the
calculation in Section~\ref{app:projection-guide} gives
\begin{equation}\label{eq:annihilation}
 w\in H^{0,0}(P(X_I)_\kappa),\quad wb=0
 \quad\Longrightarrow\quad \Phi(w)b=0 .
\end{equation}

Use the central punctures of \cite[Section~5]{M} and follow
$\Phi$ by
\begin{equation}\label{eq:separate-filling}
 P(X_J)\simeq \bigotimes_{\nu=1}^r P(X_{j_\nu})
 \xrightarrow{\ \bigotimes_{\nu=1}^r F_{X_{j_\nu}}\ }
 \bigotimes_{\nu=1}^r \Ev(X_{j_\nu}).
\end{equation}
The composite preserves the vacuum and in one color is
defined over $\OO$. It respects color inclusions, permutations,
uniform translation, first-order transport and expansions
at partial collisions. Thus it preserves affine horizontality.
On a separated ray it preserves horizontal lattice lifts and
specializes at independent colors to the tensor of its
one-color maps. For the splittings, diffeomorphism and fillings
these properties follow from \cite[Proposition~3.5]{OG} and
\cite[Sections~5.1 and~6.1]{M}. Insertion uses vacuum
compatibility and projection uses
Sections~\ref{app:affine} and~\ref{app:ray}.

\smallskip
\noindent\emph{Trace functions and profiles.}
We verify the hypotheses of the finite multiplicities lemma
for this composite using inputs~I and~II of \cite[Section~5.1]{M}.
Take the product $\mathcal D$ of the trace sets in
Section~\ref{app:color-guide} over all occurrences of knot
bars in $X_I$, with all-inactive point $a_0$. For functions $f_i$
on $\mathcal D$ over $K^{\mathrm{alg}}$, input~I gives multilinear
horizontal classes $w(f_1,\ldots,f_n)$ of bidegree $(0,0)$
in $P(X_I)$ with compatible horizontal lattice lifts. A unit input
omits its color and all units give the vacuum. Collision
multiplies inputs and independent colors give $\bigotimes_i w(f_i)$.
For $I=\varnothing$, we have $X_I=S^4$ and $\mathcal D=\{a_0\}$.
The classes in this case are the vacuum times the product
of the input scalars. These rules
pass through the composite by the compatibilities above.
In particular, collision requires no multiplicativity of $\pi_{-C_k}$.

Use the rooted evaluation and profiles of
Section~\ref{app:last-guide} for the disjoint union
$\bigsqcup_{\nu=1}^r X_{j_\nu}$ (input~II and
\cite[Proposition~5.3]{O}).
The profiles are functions on $\Omega=\{-1,1\}^r$, with one
cable-bar choice per summand. In each color the finitely
generated abelian charge group $\Gamma$ is the direct sum of
the $r$ recipient groups, with
$d=|\Gamma_{\mathrm{tors}}|=32^r$ by
\cite[Proposition~5.2 and Section~5.7]{O}.

Fix $\omega\in\Omega$. To define $M_n(f_1,\ldots,f_n;c_1,\ldots,c_n)$,
first apply the composite to $w(f_1,\ldots,f_n)$ and retain
charge $c_i$ in each color of the rooted evaluation.
Collide all colors with roots agreeing at coincidence, average
over root signs, project to charge zero and evaluate at $\omega$.
Only tuples with $\sum_i c_i=0$ contribute since charges add and root
changes preserve zero and its complement.
By \cite[Theorem~15.2(3)]{O}, the charge-zero term $M_1(f;0)$
is the profile coordinate at weight zero. In $n$ colors, the same theorem
applies by horizontality and the compatible lattice lift.
Selecting charge zero in \emph{each} color before collision gives the
lattice profile at $(\omega,\ldots,\omega)$. Independent colors
determine this profile by \cite[Theorem~15.2(2)]{O}, so
\[
 M_n(f_1,\ldots,f_n;0,\ldots,0)=\prod_i M_1(f_i;0).
\]

Let $G$ be the diagonalizable group over $K^{\mathrm{alg}}$
with character group $\Gamma$. For $t_i\in G(K^{\mathrm{alg}})$
write $t_i^{c_i}=t_i(c_i)$ as in Section~\ref{app:last-guide}.
Define on $G^n$
\[
 \mathcal M_n(f_1,\ldots,f_n)(t_1,\ldots,t_n)
 =\sum_{c\in\Gamma^n} M_n(f_1,\ldots,f_n;c_1,\ldots,c_n)
       \prod_i t_i^{c_i},\qquad \mathcal M_0=1.
\]
These are finite sums of characters by the direct-sum grading.
On setting $t_i=t_j$, the coefficient of a merged charge $c$
is the sum over $c_i+c_j=c$. With common roots this equals
the coefficient obtained by colliding the two colors first.
Thus restriction to the diagonal replaces $f_i,f_j$ by $f_if_j$.
Simultaneous permutations preserve the formula, and a unit
input omits its variable since unused colors have charge zero.
Together with the constant coefficient formula these identities
hold for all $n$, in particular through $d+3$. The finite
multiplicities lemma of \cite[Section~5.2]{M} gives
\[
 m_a=dM_1(1_a;0)\in\{0,\ldots,d\},\qquad
 \sum_{a\in\mathcal D}m_a=d.
\]

\smallskip
\noindent\emph{Reduction and the last ball.}
As in \cite[Section~5.3]{M}, each
$\sigma\in\operatorname{Gal}(K^{\mathrm{alg}}/K)$ permutes the
indicator polynomials. The composite is defined over $K$ and
the profile is Galois-equivariant with $\omega$ fixed
\cite[Theorem~15.2(2)]{O}. Since $m_a$ is an integer,
$m_{\sigma a}=\sigma(m_a)=m_a$.
For $a\ne a_0$, an active coordinate generates the real
cyclotomic field of a donor prime $p$, of degree $(p-1)/2$.
Disjoint supports exclude $p$ from the recipient conductors.
By the choices of \cite[Section~5.1]{M}, the $\ell$-part
of this degree survives adjoining the recipient roots of
unity, the fixed ground number field, independent parameters and
a tower of quadratic extensions \cite[Proposition~3.3(3)]{O}.
Thus $\ell$ divides the size of the coordinate orbit, which
divides the size of the orbit of $a$.
Summing over orbits and using $d=32^r\in\OO^\times$ gives,
for every $\omega$, including the case $I=\varnothing$,
\[
 m_{a_0}\equiv d\pmod\ell,\qquad
 \lambda_\omega=M_1(1_{a_0};0)=m_{a_0}/d
          \equiv1\pmod{\mathfrak m_{\OO}} .
\]

Let $W_{\OO}$ be the final integral recipient complex of
input~III of \cite[Section~5.1]{M}. Let $z\in H^{0,0}(W_{\OO})$
be the image of the integral class $w(1_{a_0})$ under $\Phi$,
\eqref{eq:separate-filling} and the final evaluation of
\cite[Theorem~15.2]{O}. Its generic profile
has coordinates $\lambda_\omega$. For $v_\nu(\eta)=\eta_\nu$,
expand the indicators
$e_\omega=2^{-r}\prod_{\nu=1}^r(1+\omega_\nu v_\nu)$
in squarefree products. Taking the same linear combinations
of their integral representatives gives classes $e_\omega$
summing to the vacuum. Over $K$ these classes and $z$ are
horizontal. Equality of localized profiles and injectivity
on horizontal classes therefore give
\[
 z=\sum_\omega\lambda_\omega e_\omega
\]
over $K$ by input~III and
\cite[Proposition~14.2 and Corollary~15.1]{O}. Since
$H^{-1}_\delta(W_\kappa)=0$ by \cite[Theorem~15.2(4)]{O},
the uniformizer exact sequence makes $H^0_\delta(W_{\OO})$
torsion-free, including its $(0,0)$ summand since the
differential preserves $q$. The equality therefore holds over
$\OO$, so $z$ reduces to the nonzero vacuum.

Now compute the same reduction before filling. We have
$w(1_{a_0})b=0$ over $\kappa$ by input~III
(for $I=\varnothing$ use $P(S^4)_\kappa=\kappa$ and $h(b)=-1$).
By \eqref{eq:annihilation} its image under $\Phi$ is also
killed by $b$. Fill and evaluate the first $r-1$ factors as
in \cite[Section~6.1]{M}. Since $b$ kills the filling vacuum,
$F_{X_{j_\nu}}(yb)=0$ for $1\leq\nu<r$, leaving only the
boundary action on $P(X_{j_r})_\kappa$.
Over $\kappa$ write the resulting class as $\sum_a u_a\otimes y_a$
with independent homogeneous $u_a$ in the first evaluations
(the ground field for $r=1$) and $y_a\in H^{*,*}(P(X_{j_r})_\kappa)$.
Then
\[
 0=\sum_a u_a\otimes(y_a b),\qquad
 \delta(y_a)=-\delta(u_a)\leq0
\]
by \cite[Theorem~15.2(4)]{O}. Thus each $y_a b=0$.
By \cite[Proposition~6.8]{OG} for $X_{j_r}^\circ$,
$F_{X_{j_r}}(y_a)=\beta x_a$ with
$\delta(x_a)=\delta(y_a)-4<0$ since $\beta$ has bidegree $(2,2)$.
The last evaluation kills $x_a$ and commutes with $\beta$
\cite[Theorem~15.2(4)]{O}. Thus $z$ reduces to zero,
contradicting the preceding calculation.

The homeomorphisms follow from the introduction. Comparing
with the empty list proves exoticity, and comparing two
constant lists of length $s$ with different indices proves pairwise
distinction.
\end{proof}

\subsection*{Acknowledgment}
The second author was partially supported by an NSERC Discovery
grant~RGPIN--2024--04401.

\bigskip
\noindent\textbf{AI Disclosure.}
ChatGPT (OpenAI) contributed greatly to the mathematical work and drafted substantial portion of the manuscript using the authors' ideas.  
The authors have very carefully reviewed the overall strategy 
of the proofs but have not yet checked every step that involves OpenAI's works \cite{O}--\cite{OL}.

\end{document}